\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,newpxtext,newpxmath}
\usepackage{xcolor,microtype,fancyhdr,titlesec,enumitem}
\usepackage[unicode,colorlinks=true,allcolors=teal]{hyperref}
\definecolor{ink}{HTML}{162F49}
\definecolor{sea}{HTML}{006864}
\definecolor{grey}{HTML}{505F70}

\hypersetup{pdftitle={Optimal Null-Control Costs for Nonlinear Partial Differential Equations},pdfauthor={Kaiwen Jin},pdfsubject={Minimum norm, small data and short time},bookmarksnumbered=true}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt}{6pt}
\numberwithin{equation}{section}
\newcommand{\lead}[1]{\textbf{\color{sea}#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\cost}{\mathcal C}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dt}{\partial_t}

\newcommand{\E}{\mathcal E}
\newcommand{\ot}{\otimes}

\newcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\FL}{\mathcal F}

\newcommand{\D}{\mathcal D}

\newcommand{\I}{\mathcal I}
\newcommand{\ind}{\mathbf 1}

\newcommand{\T}{\mathbb T}

\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\newcommand{\av}{\operatorname{av}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\half}{\tfrac12}

\newcommand{\dd}{\,d}

\usepackage{needspace}
\newcommand{\statement}[1]{\par\Needspace{5\baselineskip}\lead{#1}}
\newcommand{\stephead}[1]{\par\Needspace{3\baselineskip}\lead{#1}}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\makeatletter\newcommand{\paperdate}{\@date}\makeatother
\title{Optimal Null-Control Costs for Nonlinear Partial Differential Equations}
\author{Kaiwen Jin}
\date{December 29, 2026}
\begin{document}
\thispagestyle{first}
\begin{center}
{\color{ink}\fontsize{21}{24}\selectfont\bfseries
Optimal Null-Control Costs for\\Nonlinear Partial Differential Equations\par}
\vspace{6pt}
{\large Kaiwen Jin\par}
{\small\href{mailto:yui.ui.siki@gmail.com}{\texttt{yui.ui.siki@gmail.com}}\par}
{\small\paperdate\par}
\end{center}
\begin{abstract}
How does the least norm of a control that drives a state exactly to zero depend on the size of the initial perturbation? For a class of nonlinear evolution equations we characterize a local upper bound of order $a^{1/k}$ by a uniform cancellation estimate on finite projections of the endpoint expansion through degree $k$. The power is optimal on a ray $aw$ if a continuous linear functional detects its free evolution and annihilates every lower-order response to the control.

We apply a spectral construction to two questions about small controls. In a Neumann heat equation whose linearization misses infinitely many modes, each initial state admits a single smooth scalar null control. For small data the same control satisfies a square-root bound in every positive integer Sobolev norm in time. Given $p\ge1$, we can choose the coupling and a unit vector $w$ so that the cost in each of these norms satisfies $\log(\cost_T(aw)/\sqrt a)\asymp T^{-p}$ as $T\downarrow0$ for all $a>0$.

In three-dimensional no-slip Navier--Stokes and Boussinesq flow, a single localized input gives the upper bound $e^{C/T}\sqrt a$ for $a\le e^{-B/T}$. We prove a matching exponential order in a ball under a separation condition.

Heat cascades realize every integer $k\ge3$. We also determine directional costs for wave, Schr\"odinger, KdV and dissipative transport equations and obtain three different powers in a single magnetic control problem. An analytic example shows that the exponent can change if the bounds deteriorate with the projection dimension.
\end{abstract}

\section{Introduction}
Fix a time $T>0$ and a nonzero initial direction $w$. How small a control can bring $aw$ exactly to rest as $a\downarrow0$? Write $\cost_T(aw)$ for the infimum of the norms of all such controls. If a control of size $\eps$ first acts on a missing component at order $\eps^k$, one expects
\[
                 \cost_T(aw)\asymp a^{1/k}.
\]
Here $\asymp$ denotes two inequalities with positive constants independent of $a$. Even for a single equation the exponent can depend on $w$.

There are two distinct issues. A nonzero response of even order may have the wrong sign. And the cost of correcting the first $n$ modes may grow too fast with $n$. In Section~15 we give an analytic example in which every finite collection of missing coordinates can be corrected at second order with either sign. Along one fixed ray the true cost is of order $a^{2/5}$ at time $1/2$ and $\sqrt{a\log(1/a)}$ at time $1$.

Our first result characterizes the uniform upper bound of order $a^{1/k}$ by a calculation with the first $k$ terms of the endpoint expansion. One can do the calculation on finite projections, provided the bounds are independent of their dimension. A separate test detects the directions in which no smaller order is possible. The distinction matters when solutions need not be unique. A construction uses one trajectory, whereas a lower bound must hold for every successful control and trajectory.

\subsection*{The optimal power}
Let $X,U$ be separable real Hilbert spaces. Use the input norm in $\U_t=L^2(0,t;U)$. Write $\FL_t(x,h)\subset X$ for the set of terminal states attainable from $x$ under the input $h$ in time $t$. Thus
\[
 \cost_t(x)=\inf\{\|h\|_{\U_t}:0\in\FL_t(x,h)\},\qquad \inf\varnothing=+\infty .
\]
We allow rest at zero with zero input, time translation and concatenation at equal states. Consecutive pieces with summable lengths, initial norms and input norms and with endpoints tending to zero must admit a join ending at zero at the accumulation time. It suffices to check this property for the pieces used in the construction.

Fix an integer $k\ge1$ and a real $p>0$. Put $E_A(t)=\exp(A/t^p)$ for $0<t\le1$. For some $A>0$, suppose that $\|x\|+\|h\|\le E_A(t)^{-1}$ guarantees at least one endpoint and that every such endpoint $y$ satisfies
\begin{equation}\label{eq:exp}
 \left\|y-S_tx-\sum_{j=1}^k P_{j,t}(h)\right\|
 \le E_A(t)\big(\|x\|^2+\|x\|\|h\|+\|h\|^{k+1}\big).
\end{equation}
Here $S_t$ is linear and uniformly bounded. The pure input term $P_{j,t}$ is the diagonal of a $j$-linear map of norm at most $E_A(t)$. All terms mixing data and controls may be included in the error.

\statement{Theorem 1.1 (optimal null-control cost)}
Suppose each $P_{j,t}$ is weakly sequentially continuous on bounded sets. Let $\Pi_n$ be nested finite-rank orthogonal projections on $X$ increasing strongly to the identity. The following two assertions are equivalent, with possibly different constants $B>0$.

\smallskip
\textbf{(i)} For every $0<t\le1$,
\[
  \cost_t(x)\le E_B(t)\|x\|^{1/k}\qquad\big(\|x\|\le E_B(t)^{-1}\big).
\]
\textbf{(ii)} For every $0<t\le1$, $\eps>0$ with $\eps^k\le E_B(t)^{-1}$, $\|z\|\le1$ and $n$, there is a $u\in\U_t$ with
\begin{equation}\label{eq:root}
 \|u\|\le E_B(t),\qquad
 \left\|\Pi_n\left(\eps^k S_tz+\sum_{j=1}^k \eps^j P_{j,t}(u)\right)\right\|
 \le E_B(t)\eps^{k+1}.
\end{equation}

Under either condition, fix $0<T\le1$ and $w\in X$. If some continuous linear functional $\ell$ on $X$ satisfies
\begin{equation}\label{eq:detect}
 \ell(S_Tw)\ne0,\qquad \ell(P_{j,T}(h))=0
       \quad(h\in\U_T,\ 1\le j<k),
\end{equation}
then
\[
               \boxed{\quad\cost_T(aw)\asymp_{T,w}a^{1/k}\qquad(a\downarrow0).\quad}
\]

In \eqref{eq:root} the trial input is $\eps u$ and the datum is $\eps^k z$. A different $u$ may be used for each projection. Weak compactness gives a single input with the same error bound in $X$. The error gains one power of $\eps$, so that corrections on successively shorter intervals can drive the state exactly to zero. Condition \eqref{eq:detect} forces every successful input to have norm at least $c_{T,w}a^{1/k}$. It is a sufficient test for sharpness. The equivalence concerns the upper estimate.

Theorem~2.1 gives the argument for any power $0<\gamma\le1$, using the expansion through degree $\lfloor1/\gamma\rfloor$. For a different question, the leading constant along a fixed ray, Theorem~2.2 gives a variational formula at continuity times under additional hypotheses. Theorem~2.3 relates intermediate powers to approximation by the linearized system.

\subsection*{Two questions about small controls}
The amplitude exponent and the short-time cost measure different effects. Both of the following problems have a quadratic response. In the first, the price of using it can grow at any of a family of exponential rates. In the second, the rate follows from a spatial spectral estimate.

\lead{One scalar function of time}
Beauchard and Marbach \cite[Theorems 5--6 and Remark 1.18]{BM} showed that a quadratic term can recover infinitely many missing modes of a heat equation. For their infinite family the estimate uses a negative Sobolev norm of the control. They asked whether this recovery can occur with smooth controls at square-root cost.

For each $p\ge1$, Theorem~3.1 constructs a Neumann heat equation
$z_t-z_{xx}=u(t)\Gamma[z]$ on $(0,\pi)$ with a fixed nonlocal affine map $\Gamma$. Its linearization misses every odd-index cosine mode. Given the datum in $L^2$ and the time $T>0$, one real signal in $C_c^\infty(0,T)$ brings the state to zero and satisfies the estimates for all $H^m_0$ norms at once, with constants depending on $m$. At fixed time a nonzero ray costs order $a$ if it has only even indices, and order $\sqrt a$ otherwise. For the same odd unit vector $w$ throughout the family, the cost in each $H^m_0$, $m\ge1$, satisfies
\[
 e^{c/T^p}\sqrt a\le\cost_T(aw)\le e^{C_m/T^p}\sqrt a
 \qquad (a>0,\ T\text{ sufficiently small}).
\]
The freedom to choose the coupling is essential to this answer. We vary the frequencies that transfer energy to the missing modes.

\lead{One component of a distributed force}
Coron and Lissy \cite[Theorem 1]{CorLis} proved local null controllability of the three-dimensional no-slip Navier--Stokes equations with a single force component. Chaves-Silva, Ferreira-Silva and Souza \cite[p.~20]{CFS} asked about an upper bound exponential in $1/T$. They left the normalization in the size of the initial velocity unspecified. We quantify the local theorem, in which one prescribes a tolerance on both the control and the trajectory before choosing the size of the data.

In any smooth bounded connected vessel and any nonempty open control region, Theorem~5.1 gives a vertical force $he_3$ supported in that region with
\[
 \|h\|_{L^2}+\|v\|_{L^\infty H^1_0\cap L^2 H^2}
      \le e^{C/T}\sqrt a
 \qquad \big(\|\nabla v(0)\|_2\le a\le e^{-B/T},\ 0<T\le1\big).
\]
Here $v(0)$ is solenoidal, $v(T)=0$, and the viscosity is fixed and positive. The worst cost on the initial ball has the matching lower bound $e^{c/T}\sqrt a$ for small $T$ and $0<a\le e^{-B/T}$, after increasing $B$, if the vessel is a ball and contains a horizontal circle centered on its vertical axis at positive distance from the control region. For small $T$ and $r$, require that $\|h\|_2$ and $\|v\|_{L^\infty V}+\|v\|_{L^2H^2}$ each be at most $r$, where $V$ is the solenoidal subspace of $H^1_0$ with gradient norm. In this geometry the supremum of guaranteed initial radii in $V$ satisfies
\[
          r^2 e^{-C/T}\le\mathcal R(T,r)\le r^2 e^{-c/T}
\]
by Corollary~5.2. The left inequality holds in every vessel considered here. We do not obtain a uniform estimate on a fixed positive initial radius as $T\downarrow0$. Global steering to free trajectories by a single localized force is studied by Liao, L\"u, Wang and Zhang \cite[Theorem 1.3]{L}.

\lead{From a force to a heat source}
For the three-dimensional Boussinesq equations, Hern\'andez-Santamar\'ia \cite[Theorem 1.1]{HS} gives a bound linear in the size of small $H^1_0$ data using a heat source and one component of the force. With heat alone, buoyancy cannot act linearly on a horizontal Stokes eigenfield. In this setting Jin \cite[Proposition~7]{Jin} obtained a square-root lower bound in a ball and upper powers arbitrarily close to $1/2$. Theorem~4.1 attains the exponent $1/2$ for energy data on every admissible domain. At fixed time the exact order is $\sqrt a$ precisely when the initial velocity pairs nontrivially with a horizontal Stokes eigenfield. The cost on every other ray is $o(\sqrt a)$.

\subsection*{Directions and higher orders}
Le Balc'h and Takahashi \cite{LT} treated odd couplings in reaction--diffusion systems. Section~6 gives a localized example for every integer $k\ge3$, including even $k$. Write $L=\partial_t-\partial_{xx}$ on $(0,\pi)$ with Dirichlet boundary conditions. For
\[
 Lu=\ind_\omega h,\qquad Lw=u,\qquad Lv=w u^{k-1},
\]
the intermediate variable $w$ allows a choice of sign in the last component. If $f$ is a smooth unit $L^2$ function supported at distance $d>0$ from the control region, then
\[
 e^{c/T}a^{1/k}\le\cost_T((0,0,af))\le e^{C/T}a^{1/k}
 \qquad(a>0,\ T\text{ sufficiently small})
\]
for any $0<c<d^2/(4k)$.

Different powers can occur within one equation. In the viscous resistive magnetohydrodynamic system of Section~14, a localized magnetic input can act directly on some magnetic modes. The resulting magnetic field generates velocity at order two. The velocity in turn acts on the magnetic field at order three. For the operators specified there, Theorem~14.1 gives the respective optimal orders $a$, $\sqrt a$ and $a^{1/3}$ when the corresponding classes of directions are present.

Two further comparisons show what can change the cost.
\begin{itemize}[leftmargin=16pt,topsep=2pt,itemsep=3pt]
\item \emph{Sign and propagation.} For a cascade of unit-speed waves on $(0,\pi)$ with an interior control interval of length $d$, the sharp time threshold is $2\pi-d$ for even powers and twice the longer uncontrolled end segment for odd powers. The inequalities are strict. Above threshold the cost on rays with a nonzero second component has order $a^{1/k}$ (Section~8).
\item \emph{Dispersion and dissipation.} For periodic KdV, omitting any finite nonempty set of nonzero harmonic pairs gives square-root costs in the missing directions for the times in Theorem~11.1. Section~12 computes the leading coefficient by a minimum problem. An infinite set of omissions can prevent exact null control even for arbitrarily small data. For example, if only odd harmonics are allowed, some KdV data cannot be controlled. Adding viscosity restores a square-root estimate for this forcing. Theorem~13.1 also covers viscous Burgers and Kuramoto--Sivashinsky.
\end{itemize}
Sections~9--10 treat a different infinite family of missing modes. A localized input of zero vertical average controls the scalar cubic Schr\"odinger equation on $\T^2$ locally in $H^2$ in every positive time. On rays with nonzero initial vertical average the cost has order $a^{1/3}$. Bournissou \cite{Bou} exploits a cubic effect for a bilinearly controlled Schr\"odinger equation. Here the cubic term belongs to the evolution itself.

\subsection*{Constructing controls from the expansion}
Theorem~1.1 requires a bound independent of the projection dimension. How can one obtain such a bound when the cost of correcting low frequencies grows exponentially with the cutoff? We make a correction on the first half of a time interval and let the remaining frequencies decay on the second half. The balance gives an admissible short-time exponent $p$. For time iteration, including the Lebeau--Robbiano method and higher-order tangent motions, see Marbach \cite[Sections 2--4]{Mar}. In the absence of dissipation we instead use a right inverse for the scaled endpoint at a single time (Section~7). Sections~15 and 16 illustrate the roles of uniform bounds and of the time available for a final correction.

For the next two theorems retain the joining assumptions and the estimate \eqref{eq:exp}. We also allow $\U_t=H^s_0(0,t;U)$ for a positive integer $s$, the closure of smooth compactly supported inputs in the square-sum norm of derivatives through order $s$. Extension by zero from a subinterval is isometric by approximation. For the upper bounds it suffices that \eqref{eq:exp} hold for one admissible endpoint for each small datum and input. Weak sequential continuity is unnecessary here. Fix $0<\alpha<\beta$ and $p\ge\alpha/(\beta-\alpha)$.

\statement{Theorem 1.2 (a spectral sufficient condition)}

For \(0<t\le1\), write \(l=t/2\). Suppose there is a closed subspace \(Y\subset X\) with finite-rank orthogonal projections \(D_N\) on \(Y\), for integers \(N\ge N_0\), such that
\begin{equation}\label{eq:damp}
 \|S_l(I-D_N)z\|\le C\ee^{-c lN^\beta}\|z\|,\qquad z\in Y.
\end{equation}
For every \(\|x\|\le1\) and \(N\ge\max(N_0,t^{-p/\alpha})\), suppose there are inputs \(h_1,\ldots,h_k\in\U_l\) of norm at most \(\ee^{C N^\alpha}\). Define \(z_i\) as the coefficient of \(\eps^i\) in
\begin{equation}\label{eq:formal}
 \eps^k S_lx+\sum_{j=1}^k P_{j,l}\left(\sum_{d=1}^k\eps^d h_d\right).
\end{equation}
Require
\[
 z_1=\cdots=z_{k-1}=0,\quad z_k\in Y,\quad
 \|z_k\|\le \ee^{C N^\alpha},\qquad \|D_N z_k\|\le \ee^{-c N^\alpha}.
\]
Then there is $B>0$ such that
\[
 \cost_T(x_0)\le E_B(T)\|x_0\|^{1/k}
 \qquad(0<T\le1,\ \|x_0\|\le E_B(T)^{-1}).
\] The constructed input satisfies this bound. The assertion still holds if the input and coefficient conditions are checked only at \(N=\lceil K t^{-p/\alpha}\rceil\) for one sufficiently large \(K\), with \(C,c\) fixed before \(K\).

If at a fixed $T\in(0,1]$ the expansion holds for every admissible endpoint from data and inputs in the indicated small ball, there is also the following lower test. Suppose some continuous linear functional $\ell$ annihilates $P_{j,T}(h)$ for every input and $j<k$, and $\ell(S_Tw)\ne0$. Then
\[
             \cost_T(aw)\asymp_{T,w} a^{1/k} \quad(a\downarrow0).
\]
The lower estimate uses only the expansion on all paths and the observation \eqref{eq:detect}.

\lead{How to read the test}
The parameter $\eps$ is the intended input size. The datum starts at order $\eps^k$. All earlier coefficients must vanish in the entire space. This requirement is empty for $k=1$. At order $k$ the error in the retained modes may be exponentially small, while the omitted modes may be exponentially large. During the free half-interval the latter decay by \eqref{eq:damp}. Balancing $N^\alpha$ with $tN^\beta$ gives the smallest time exponent allowed by the test. The proof in Section~2 turns the resulting contraction into an exact endpoint.

The difficult step is often to choose the inputs in \eqref{eq:formal} simultaneously for all retained modes. Under the next hypotheses it suffices to test one scalar pairing at a time. The remaining task is to realize a convex combination of responses from separate intervals with one input, controlling the mixed terms.

\statement{Theorem 1.3 (scalar tests and short-time costs)}
In Theorem~1.2 one can replace the conditions on the inputs and coefficients by the following test for each $t,N,x$ in the stated range. Take a real Euclidean space $F$ of dimension $d\ge1$, a vector $y_*\in F$, a linear map $J:F\to D_NY$, and $d+1$ nonempty families $A_i\subset F$. They may all depend on $t,N,x$. Suppose
\begin{equation}\label{eq:sign}
 \sup_{v\in A_i}(g,v)\ \ge\ (g,y_*)\qquad
       (\|g\|=1,\ 1\le i\le d+1).
\end{equation}
For any one choice $v_i\in A_i$ per family and any $\lambda_i\ge0$ with $\sum_i\lambda_i=1$, require inputs $h_1,\ldots,h_k$ of norms at most $e^{CN^\alpha}$ such that in \eqref{eq:formal}
\begin{equation}\label{eq:mix}
 \begin{gathered}
 z_i=0\quad (1\le i<k),\qquad z_k\in Y,\quad \|z_k\|\le e^{CN^\alpha},\\
 \left\|D_N z_k-J\left(\sum_i\lambda_i v_i-y_*\right)\right\|
        \le e^{-cN^\alpha}.
 \end{gathered}
\end{equation}
The constants are uniform in all choices. Then the upper conclusion of Theorem~1.2 holds.

For a fixed unit direction $w$, assume also that \eqref{eq:exp} holds for every admissible endpoint for small data and inputs in the indicated ball. Suppose for every sufficiently small $T>0$ there is a bounded real linear functional $\ell_T$ on $X$ and there are fixed $D,\delta>0$ such that
\begin{equation}\label{eq:obstruction}
 \begin{gathered}
 \ell_T S_Tw=1,\qquad \|\ell_T\|\le E_D(T),\qquad
 \ell_T P_{j,T}(h)=0\quad(1\le j<k),\\
 \sup_{\|h\|\le1}[-\ell_T P_{k,T}(h)]\le e^{-\delta/T^p}.
 \end{gathered}
\end{equation}
Then there are $B,C,c>0$ such that for all sufficiently small $T$,
\begin{equation}\label{eq:joint}
 e^{c/T^p}a^{1/k}\le\cost_T(aw)\le e^{C/T^p}a^{1/k}
                 \qquad (0<a\le e^{-B/T^p}).
\end{equation}
The lower conclusion uses only the expansion for all paths and \eqref{eq:obstruction}.

A useful choice for $F$ consists of the missing low modes at a time just before the end of the active interval. Then $y_*$ is the negative free response there and $J$ propagates the discrepancy to the midpoint. Each family uses one short time interval. One may verify \eqref{eq:sign} by finding a single pulse for each scalar test. The selection argument is a form of B\'ar\'any's colorful Carath\'eodory theorem \cite{Bar}. If the lower-order fields return to zero within their own intervals, one can often realize \eqref{eq:mix} by scaling the pulses by $\lambda_i^{1/k}$. Approximate additivity needs a quantitative error bound. A spanning calculation alone does not give \eqref{eq:mix}.

The construction in Section~3 controls interactions between different pulses by separating their time scales. For the fluid equations the first-order motions return to rest before the next pulse starts. In both cases the crucial estimate is the cost of producing a response with a prescribed sign in a single direction.
\Needspace{9\baselineskip}
\section{From a finite expansion to the optimal cost}
\subsection*{A necessary and sufficient test with uniform constants}
We first prove the equivalence in Theorem~1.1 for a general exponent $\gamma\in(0,1]$. A term of degree $j$ has size $r^{j\gamma}$ on the proposed input scale $r^\gamma$. We keep every term for which $j\gamma\le1$, since the free state has size at most a constant times $r$.

Fix a power \(0<\gamma\le1\) and set \(m=\lfloor1/\gamma\rfloor\). This choice gives \((m+1)\gamma>1\). Fix \(p>0\) and write \(E_A(t)=\exp(A/t^p)\) for \(0<t\le1\). A constant in a subscript can increase when an estimate is weakened. In particular we may shrink an admissible radius at the same time as we enlarge a cost bound.

Use the Hilbert state and $L^2$ input setting of Section~1, including the joining assumption at an accumulation time. Assume that $S_t$ is bounded linear, that the continuous homogeneous polynomials $P_{j,t}$ are weakly sequentially continuous on bounded sets, and that \eqref{eq:exp}, with $k$ replaced by $m$, holds for every admissible endpoint in the small ball, with existence there. In this test $p>0$ is arbitrary and no spectral decay hypothesis is imposed.

Let \(\Pi_n\) be nested orthogonal projections of finite rank increasing strongly to the identity. Put \(\eta=\min\{\gamma,(m+1)\gamma-1\}>0\).

\statement{Theorem 2.1} Under the preceding assumptions the following assertions are equivalent.

\textbf{(i)} For some \(B>0\), every \(0<t\le1\), \(0<r\le E_B(t)^{-1}\) and \(\|x\|\le r\) satisfy
\(\cost_t(x)\le E_B(t)r^\gamma\).

\textbf{(ii)} For some \(B>0\), every \(t,r,x\) in that range and every \(n\) admit \(u_n\in\U_t\) with
\begin{equation}\label{eq:jet}
 \|u_n\|\le E_B(t),\qquad
 \left\|\Pi_n\left(S_t(x/r)+\sum_{j=1}^m r^{j\gamma-1}P_{j,t}(u_n)\right)\right\|
 \le E_B(t)r^\eta .
\end{equation}

The constants in (i) and (ii) may differ. The same equivalence holds if the error power in (ii) is replaced by any fixed \(\eta'\in(0,\eta]\).

In particular at \(\gamma=1/k\) only the first \(k\) input variations enter. The factors \(r^{j/k-1}\) require quantitative cancellation of earlier terms. The control in (ii) may depend on all four arguments. Both its bound and the allowed error are independent of \(n\). One can even require each \(u_n\) to be a finite sum in a fixed orthonormal basis of \(\U_t\) with no uniform bound on its length. Norm continuity allows that replacement after enlarging \(B\).

\lead{Proof} For (i) choose an actual null control with norm at most \(2E_B(t)r^\gamma\), using the infimum. After restricting \(r\le E_{B'}(t)^{-1}\) for a larger \(B'\), the expansion applies. Set \(u_n=h/r^\gamma\). Divide \eqref{eq:exp} by \(r\), use \(r\le1\) and the definition of \(\eta\), and project. This proves (ii) after increasing \(B'\) once more.

Conversely, for fixed \(t,r,x\) extract a weakly convergent subsequence of the \(u_n\) in the common Hilbert ball. Project first onto any fixed \(\Pi_j\). For \(n\ge j\) its error is bounded by the right side in \eqref{eq:jet}. Weak sequential continuity gives convergence in this finite-dimensional projection. Let \(j\to\infty\) to get the same estimate in \(X\) for the single weak limit \(u\). Its norm obeys the same bound.

With \(h=r^\gamma u\), equation \eqref{eq:exp} now gives one admissible step from every \(\|x\|\le r\) such that
\begin{equation}\label{eq:one}
 r\le E_D(t)^{-1}\quad\Longrightarrow\quad
 \|h\|\le E_D(t)r^\gamma,\qquad \|y\|\le E_D(t)r^{1+\eta'}
\end{equation}
for some \(D>0\). Increasing \(D\) makes \(r+E_B(t)r^\gamma\le E_A(t)^{-1}\). This handles the domain of the expansion before it is used.

\lead{Time and radius} Given \(0<T\le1\), choose \(1<q<1+\eta'\), \(b=q^{-1/p}\) and \(t_i=(1-b)Tb^i\), \(i\ge0\). Let \(d=D/(1-b)^p\). Start with \(r=e^{-L}\) and prescribe \(r_i=e^{-L q^i}\). If
\[
 L\ge T^{-p}\max\{d,\ d/(1+\eta'-q),\ 2d/\gamma\},
\]
then \eqref{eq:one} applies at each step and its terminal state has norm at most \(r_{i+1}\). The cost sum is at most
\[
 \sum_{i\ge0}\ee^{-(\gamma L-d/T^p)q^i}
 \le r^\gamma\ee^{d/T^p}\sum_{i\ge0}\ee^{-d(q^i-1)}.
\]
Since \(q>1\), the sum is finite. Joining the steps at \(\sum t_i=T\) gives (i) after enlarging \(B\). \hfill\(\square\)

\lead{Proof of Theorem 1.1}
In Theorem~2.1 take $\gamma=1/k$, so $m=k$ and $\eta=1/k$. In its first condition take $r=\|x\|$ for $x\ne0$, and use rest at zero. Conversely $\|x\|\le r$ gives the ball estimate from the pointwise bound. In the second condition put $r=\eps^k$, $x=r z$ and multiply by $r$. The coefficient of $P_{j,t}$ is then $\eps^j$ and the allowed error is $E_B(t)\eps^{k+1}$. The substitution is reversible for $\eps>0$.

To see sharpness, let $h$ be any successful small input from $aw$ at time $T$. Apply $\ell$ to \eqref{eq:exp} with $y=0$. By \eqref{eq:detect} the terms of degree below $k$ in the pure input vanish. Writing $b=\|h\|$, we obtain
\[
 a|\ell(S_Tw)|\le C_{T,w,\ell}\big(b^k+a^2+ab+b^{k+1}\big).
\]
Absorb the terms containing $a$ on the right for $a,b$ small. Inputs outside the small ball already exceed a fixed positive multiple of $a^{1/k}$. Taking the infimum and using the upper bound proves the claim. \hfill$\square$

\lead{Consequences} The power estimate, including its class of short-time constants, is unchanged by replacing the dynamics by any other admissible dynamics with the same \(S_t,P_{1,t},\ldots,P_{m,t}\) and estimates \eqref{eq:exp}. At \(\gamma=1\), letting \(r\downarrow0\) at \(x=r z\) in the full-space version of \eqref{eq:jet} gives \(S_tz+P_{1,t}(u)=0\) by weak compactness for every unit \(z\). This recovers the ordinary linear null test. The converse follows by substitution if the linear inputs for unit data have a uniform bound $E_B(t)$ for $0<t\le1$. When $m>1$ one must solve polynomial inequalities. Merely knowing the rank of each finite-dimensional restriction is insufficient.

\lead{Moving endpoints} For deviations from a reference, use the state difference and the control increment in the definitions. If \eqref{eq:exp} and \eqref{eq:jet} hold on each subinterval with uniform constants and the joining property holds for deviations, the same iteration gives exact agreement at \(T\). Time translation is then replaced by evaluation at the actual left endpoint. The converse for that version requires the corresponding estimates on every such interval. This observation by itself gives no bound around a general Boussinesq trajectory.

\subsection*{Proof of Theorem 1.2}

Write $x_0=rx$, $\|x\|\le1$, $r>0$, $l=t/2$ and $\eps=r^{1/k}$. For $x_0=0$ take the zero input. During the first half use the polynomial input $h$ in \eqref{eq:formal}, and on the second half use zero. For $r\le1$ the coefficient bounds give $\|h\|\le e^{C N^\alpha}r^{1/k}$ after increasing $C$. Terms above degree \(k\) in \eqref{eq:formal} cost at most \(\ee^{C' N^\alpha}r^{1+1/k}\) in norm, since \(l^{-p}\le 2^p N^\alpha\) and the degree is at most \(k^2\). This also bounds the first remainder in \eqref{eq:exp}. At the midpoint the state is \(rz_k\) up to that error. For \(r\le\ee^{-D N^\alpha}\) with \(D\) sufficiently large both expansions apply, and the second remainder is bounded by \(\ee^{C' N^\alpha}r^2\) after changing \(C'\). Thus
\[
 \|y(t)\|\le C r(\ee^{-cN^\alpha}+\ee^{C N^\alpha-c lN^\beta})
             +\ee^{C' N^\alpha} r^{1+1/k}.
\]
Here the middle term uses decay on \(Y\) only. Take \(N=\lceil Kt^{-p/\alpha}\rceil\). Since \(lN^{\beta-\alpha}\ge K^{\beta-\alpha}/2\), one can fix \(K\) large, and then \(D\) large, to obtain for some \(F>0\)
\begin{equation}\label{eq:st}
 r\le\ee^{-F/t^p}\quad\Longrightarrow\quad
 \|y(t)\|\le r\ee^{-1/t^p},\qquad \|h\|\le\ee^{F/t^p}r^{1/k}.
\end{equation}
In this choice \(F\) already incorporates the upper bound \(N^\alpha\le(K+1)^\alpha t^{-p}\).

Take \(q>1\) so close to one that \(H=1/(q-1)>kF+F+1\). Set \(b=q^{-1/p}\), \(t_i=(1-b)Tb^i\), \(d=((1-b)T)^{-p}\). From initial radius \(r\le\ee^{-Hd}\) the successive radii
\[
 r_i=r\ee^{-Hd(q^i-1)}
\]
satisfy \(r_{i+1}=r_i\ee^{-1/t_i^p}\) and \(r_i\le\ee^{-Fdq^i}\). The total cost in \eqref{eq:st} is bounded by
\[
 r^{1/k}\ee^{Fd}\sum_{i\ge0}\ee^{-(H/k-F)d(q^i-1)}
 \le C r^{1/k}\ee^{Fd}.
\]
Use the joining property. This proves the upper bound.

A fixed number of derivatives with polynomial losses in \(N\) can be included in the exponential bound. A surviving term of degree \(j<k\), even an exponentially small one at fixed \(N\), is generally too large as \(r\to0\).

For the reverse inequality, if a bounded linear functional \(\ell\) annihilates \(P_{j,T}\) for \(j<k\) and \(\ell(S_T x)\ne0\), then
\begin{equation}\label{eq:lower}
 \cost_T(a x)\ge c_{T,x}\,a^{1/k}
\end{equation}
whenever \eqref{eq:exp} holds for every admissible endpoint at that fixed \(T\). This follows by the absorption argument at the end of the proof of Theorem~1.1. The same proof applies to a one-sided obstruction if all lower terms paired with \(\ell\) have the same weak sign as \(\ell(S_T x)\). In particular the hypotheses of Theorem~1.2 with $k=1$ and $S_Tx\ne0$ give a cost comparable to $a$.
\hfill\(\square\)

\subsection*{Proof of Theorem 1.3}
We give the finite-dimensional argument behind the colorful Carath\'eodory theorem of B\'ar\'any \cite{Bar}. In dimension $d$ we must approximate $y_*$ by a convex combination using one point from each of the $d+1$ families. Fix $\varepsilon>0$. For each $i$ the unit sphere has a finite open cover by sets of the form $(g,v-y_*)>-\varepsilon$ with $v\in A_i$, by \eqref{eq:sign} and compactness. Retain just those finitely many points from each family. Among the convex hulls of selections of one point per family, choose one with least distance to $y_*$ and let $p_*$ be a nearest point. We claim $\|p_*-y_*\|\le\varepsilon$.

Otherwise take $g=(y_*-p_*)/\|y_*-p_*\|$. Each selected vertex $v$ has $(g,v-p_*)\le0$ by differentiation along the segment to $v$. Equality holds for every positive weight in a representation of $p_*$. Those vertices lie in one affine hyperplane, so at most $d$ are needed. Indeed, if there are more, vary the positive weights along a nonzero affine dependence up to the first vanishing weight and repeat. An unused family has a point $v'$ among the retained choices with $(g,v'-y_*)>-\varepsilon$. Replace the vertex of this family by $v'$. The new hull contains $p_*$ and the segment towards $v'$, whose initial direction strictly decreases the squared distance. This is impossible.

Use $\varepsilon=e^{-cN^\alpha}/(1+\|J\|)$ in this argument. Equation \eqref{eq:mix} now gives $\|D_N z_k\|\le2e^{-cN^\alpha}$. Decrease $c$ and increase $N_0$ if necessary. Theorem~1.2 gives the upper bound. Even if $J$ is badly conditioned we never invert it. When all the inequalities in \eqref{eq:sign} are strict one may use the open covers with $\varepsilon=0$ and obtain exact selection.

For the lower bound put $b=\|h\|$ for any successful input within the expansion range. By homogeneity and \eqref{eq:obstruction},
\[
 a\le e^{-\delta/T^p} b^k+E_{A+D}(T)(a^2+a b+b^{k+1}).
\]
Choose $c>0$ with $kc<\delta$ and take $B>k(A+D+(k+1)c+1)$. If $b<e^{c/T^p}a^{1/k}$ on the stated range, the expansion applies for small $T$. After division by $a$ the last power contributes at most $\exp((A+D+(k+1)c-B/k)/T^p)$, and every other term also tends uniformly to zero. This contradicts the inequality. One may enlarge $B$ to meet the upper estimate as well. \hfill$\square$

\lead{Why the sign matters} On the Dirichlet interval \((0,\pi)\) let \((\dt-\partial_{xx})u=\ind_\omega h\), \((\dt-\partial_{xx})v=u^{2d}\), \(d\ge1\) integral, with \(u(0)=0\). The first input contribution in \(v\) has degree \(2d\). Take any nonzero \(u\in C_c^\infty((0,T)\times\omega)\) and put \(h=(\dt-\partial_{xx})u\). This gives a nonzero response in \(v\). Yet from \(v(0)=a\sin x\), \(a>0\), its first sine coefficient at \(T\) is at least \(a\ee^{-T}\) in the unnormalized sine expansion, since the heat kernel multiplier and the test sine are positive. Here \(u\) has bounded supremum norm for \(L^2\) inputs by the one-dimensional heat estimate of Section~6. Even local null control fails.

\subsection*{The leading cost and the linear range}
Let \(k\ge2\). On each fixed horizon \(t>0\) suppose all sufficiently small data and inputs admit paths and every endpoint satisfies
\begin{equation}\label{eq:two}
 y=S_tx+L_th+Q_t(h)+O_t(\|x\|^2+\|x\|\|h\|+\|h\|^{k+1}).
\end{equation}
Here \(S_t,L_t\) are bounded linear, and \(Q_t\) is a continuous homogeneous polynomial of degree \(k\), weakly sequentially continuous on bounded sets. Suppose for each \(t>0\) that \(\cost_t(x)\le C_t\|x\|^{1/k}\) near zero. Write \(R_t=\overline{\ran L_t}\) in \(X\). Define, for any fixed \(x\),
\begin{equation}\label{eq:moment}
 m_t(x)=\inf\{\|u\|_{\U_t}:L_tu=0,\quad S_tx+Q_t(u)\in R_t\}.
\end{equation}
A control in this problem has no linear endpoint. The remaining mismatch need only lie in the closure of the linear range.

\statement{Theorem 2.2} The infimum in \eqref{eq:moment} is a minimum. For each \(x\), \(t\mapsto m_t(x)\) is finite and nonincreasing. For every \(T>0\),
\begin{equation}\label{eq:squeeze}
 m_T(x)\le\liminf_{a\downarrow0}\frac{\cost_T(ax)}{a^{1/k}}
 \le\limsup_{a\downarrow0}\frac{\cost_T(ax)}{a^{1/k}}\le m_{T-}(x).
\end{equation}
Consequently the limit equals \(m_T(x)\) except at most countably many times, with the exceptional set allowed to depend on \(x\). Also \(m_T(x)=0\) if and only if \(S_Tx\in R_T\).

\lead{Proof of the lower comparison} Put \(\eps=a^{1/k}\). Along a sequence realizing the lower limit select null controls \(h=\eps u_\eps\) with cost within \(\eps^2\) of the infimum. The \(u_\eps\) are bounded, so pass to a weak limit \(u\) along a subsequence. Equation \eqref{eq:two} gives
\[
 0=\eps L_Tu_\eps+\eps^k(S_Tx+Q_T(u_\eps))+O_T(\eps^{k+1}).
\]
Divide first by \(\eps\) and then, after projection onto \(R_T^\perp\), by \(\eps^k\) in the original equation. The limits give \(L_Tu=0\) and \(S_Tx+Q_T(u)\in R_T\). Lower semicontinuity proves the first comparison and finiteness. The feasible set is weakly sequentially closed, so the same compactness applied to a minimizing sequence gives attainment. The zero criterion follows by taking \(u=0\).

\lead{Proof of the upper comparison} Fix \(0<s<T\) and a minimizer \(u\) at \(s\). For any \(\delta>0\), take \(w\in\U_s\) with \(\|S_sx+Q_s(u)+L_sw\|<\delta\). Use \(h=\eps u+\eps^k w\) up to time \(s\). Since \(2k-1\ge k+1\), the polynomial difference beyond \(\eps^kQ_s(u)\) is \(O_{s,u,w}(\eps^{k+1})\). Therefore the residual norm is at most \(2\delta a\) for sufficiently small \(a\) at fixed \(s,\delta,w\). Use the available exact null estimate on \([s,T]\). Taking first the upper limit as \(a\downarrow0\) and then letting \(\delta\downarrow0\) gives
\[
 \limsup_{a\downarrow0}a^{-1/k}\cost_T(ax)\le
 m_s(x)+\lim_{\delta\downarrow0}C_{T-s}(2\delta)^{1/k}=m_s(x).
\]
Together with the lower comparison this proves monotonicity. Let \(s\uparrow T\) to obtain \eqref{eq:squeeze}. The open intervals between the two one-sided values at strictly positive jumps are disjoint and each contains a rational. \hfill\(\square\)

\lead{The worst direction} If each \(S_s\) is compact, the same conclusions of monotonicity and \eqref{eq:squeeze} hold for
\[
 M_s=\sup_{\|x\|\le1}m_s(x),\qquad
 C_s^*(a)=\sup_{\|x\|\le1}\cost_s(ax)
\]
in place of \(m_s(x),\cost_s(ax)\). The lower comparison follows for every \(x\). For the upper one cover \(S_s\) of the closed unit ball by finitely many balls of radius \(\delta\) with centers \(S_sx_j\) in that image. Use the preceding controls at the centers. The additional error is at most \(\delta a\) and the other estimates are uniform over finitely many choices and all \(\|x\|\le1\). Sending \(a\) and then \(\delta\) to zero proves the assertion. Finiteness of \(M_s\) follows from the uniform local bound and the lower comparison.

\lead{What a linear estimate means} For \(k=2\), if \(-S_sx=L_sw\) exactly for some \(s<T\), the input \(aw\) gives an \(O(a^2)\) residual, costing \(O(a)\) to remove in time \(T-s\). Conversely, if even a subsequence of null costs at \(T\) is \(O(a)\), division by \(a\) and weak compactness of the scaled controls give \(-S_Tx\in\ran L_T\). Closure of the range alone cannot justify that last equality. If \(S_T x\ne0\), the cost is always at least \(c_{T,x}a\) by \eqref{eq:two}.

\lead{Lower terms} In the quadratic case \eqref{eq:exp} gives \eqref{eq:two} if the estimate holds for every endpoint and the quadratic map is weakly sequentially continuous on bounded sets at that horizon. For higher orders \eqref{eq:two} imposes extra structure. One may also use it in input coordinates \(h=J_t(u)\) if this map is a bijection between neighborhoods of zero, \(\|J_t(u)-u\|\le C_t\|u\|^2\), the inverse is continuous at zero and the expansion holds with \(u\). Indeed \(\|h\|/\|u\|\to1\) uniformly as \(u\to0\), and the same holds in the inverse coordinates. The near-minimizers and recovery inputs in the proof then have unchanged limiting normalized costs. No such coordinate change is assumed available for a general equation.

\lead{The role of time} At \(T\) the trial input \(a^{1/k}u\) from a minimizer in \eqref{eq:moment} may leave an error of order \(a\). Adding \(aw\) as in the upper comparison reduces the error to at most \(2\delta a\) for any fixed \(\delta>0\) and sufficiently small \(a\), but leaves no time for exact correction. This explains the left limit. The order estimate \eqref{eq:lower} has no such restriction.

\subsection*{Intermediate powers from a linear observation}
The preceding minimum identifies when the full \(k\)-th root is necessary. The following refinement also tests the powers between \(1/k\) and one. It requires a stronger bound on mixed terms when \(k>2\). Only a linear observation appears in the test, once a uniform nonlinear estimate at exponent \(1/k\) has been proved.

\statement{Theorem 2.3} Fix \(k\ge2\). Assume the existence and concatenation conditions of Section~1. On each fixed horizon \(t>0\), assume the local bound \(\cost_t(z)\le C_t\|z\|^{1/k}\) and, for all sufficiently small \(z,h\), nonempty terminal sets with
\begin{equation}\label{eq:rest}
 \|y-S_t z-L_t h\|\le C_t(\|z\|+\|h\|)^k\qquad(y\in\FL_t(z,h)),
\end{equation}
where \(S_t,L_t\) are bounded linear. For \(1/k\le\gamma\le1\), put
\[
 \xi=\frac{k\gamma-1}{(k-1)\gamma}\in[0,1].
\]
For fixed \(x\) define the observation test at \(t\) to be the existence of \(C>0\) such that
\begin{equation}\label{eq:observe}
 |(S_t x,g)|\le C\|g\|^{1-\xi}\|L_t^*g\|^\xi\qquad(g\in X).
\end{equation}
Here a factor to power zero equals one. Then, for \(0<s<T\),
\[
 \boxed{\quad
 \text{\eqref{eq:observe} at }s\quad\Longrightarrow\quad
 \cost_T(ax)=O(a^\gamma)\quad\Longrightarrow\quad
 \text{\eqref{eq:observe} at }T .
 \quad}
\]
The same implications hold for \(C_T^*(a)\) if the left side in \eqref{eq:observe} is replaced by \(\|S_t^*g\|\). In particular, a power bound at every positive horizon is equivalent to the corresponding observation test at every positive horizon, with constants allowed to depend on the horizon.

\lead{Proof} First suppose the cost bound holds at \(T\). Choose actual null inputs of norm at most \(C a^\gamma\) for all sufficiently small \(a>0\). With \(\|g\|=1\), \(d=\|L_T^*g\|\), \eqref{eq:rest} implies
\[
 |(S_Tx,g)|\le C\left(a^{\gamma-1}d+a^{k\gamma-1}\right).
\]
For \(d>0\) small take \(a=d^{1/((k-1)\gamma)}\), so both terms equal \(d^\xi\). At \(d=0\) take the limit as \(a\downarrow0\). For larger \(d\) use the bound on \(S_Tx\). Homogeneity proves the second implication.

Now assume \eqref{eq:observe} at \(s\). For unit \(g\) split into \(\|L_s^*g\|\) above or below \(a^{(k-1)\gamma}\). Since \(\xi\le1\), this gives for arbitrary \(g\)
\[
 |(aS_sx,g)|\le C a^\gamma\|L_s^*g\|+ C a^{k\gamma}\|g\|.
\]
The right side is the support function of the convex sum
\(L_s\overline B_{\U_s}(0,Ca^\gamma)+\overline B_X(0,Ca^{k\gamma})\). This sum is closed by weak compactness of both balls and bounded linearity. Separation gives membership of \(-aS_sx\) in that sum. Thus some \(\|h\|\le Ca^\gamma\) leaves a linear residual at most \(Ca^{k\gamma}\). This is the elementary linear duality behind approximate control estimates, as in \cite{TWX}.

By \eqref{eq:rest}, the true residual after that control is \(O(a^{k\gamma})\), since \(\gamma\le1\). Null it on \([s,T]\) at cost \(O(a^\gamma)\). The uniform version follows by taking the supremum over \(\|x\|\le1\) in the necessity argument and by using the same constants in the construction for every such \(x\). \hfill\(\square\)

\lead{At a fixed horizon} Define the two best powers
\[
 p_x(T)=\sup\{\gamma\in[1/k,1]:\cost_T(ax)=O(a^\gamma)\},
 \qquad q_x(T)=\sup\{\gamma\in[1/k,1]:\text{\eqref{eq:observe} holds at }T\}.
\]
Both sets contain \(1/k\). Theorem~2.3 gives
\[
 q_x(s)\le p_x(T)\le q_x(T)\qquad(0<s<T).
\]
Thus \(q_x\) is nondecreasing and \(p_x(T)=q_x(T)\) except possibly at countably many times. For a prescribed \(\gamma\) the two tests can differ at most at one time, since a test holding at \(s\) implies both tests for all later \(T\). These statements also hold in the uniform version. An endpoint exponent need not be attained, as the logarithm in Section~15 shows.

\lead{A quantitative version} To test general moduli, define \(d_t(a,x)\) as the smallest \(r\ge a\) satisfying
\begin{equation}\label{eq:modulus}
 a|(S_t x,g)|\le r\|L_t^* g\|+r^k\|g\|\qquad(g\in X).
\end{equation}
The admissible set is closed and nonempty since \(r^k\ge a\|S_t x\|\) suffices. For \(0<s<T\) and small \(a\),
\[
 d_T(a,x)\le C_{T,x}(a+\cost_T(ax))\le C_{T,s,x}\,d_s(a,x).
\]
Indeed for each small null input \eqref{eq:rest} gives \eqref{eq:modulus} with \(r=C_{T,x}(a+\|h\|)\), then take the infimum. Conversely separation gives an input of norm at most \(d_s\) with linear error at most \(d_s^k\). The same remainder and repair estimates apply since \(a\le d_s\to0\). When \(S_Tx\ne0\) one may omit the additive \(a\) by the elementary linear lower bound. Thus the nonlinear correction converts linear approximation at tolerance \(r^k\) into exact control at cost \(O(r)\) with a reserve interval.

\lead{In the quadratic case} Condition \eqref{eq:two} with \(k=2\) implies \eqref{eq:rest}. The observation exponent is then \(2-1/\gamma\). A strictly positive value rules out any component of \(S_Tx\) orthogonal to the linear range, and value one requires exact linear solvability. Intermediate values quantify the rate of approximation by that range. For instance \(\gamma=2/3\) corresponds to the geometric mean
\[
 |(S_t x,g)|\le C\sqrt{\|g\|\|L_t^*g\|}.
\]
Section~4 identifies the observation \(L_t^*g\) explicitly for the thermal actuator. For \(k>2\), a mixed term of size \(\|z\|\|h\|\) may exceed \(a^{k\gamma}\). Theorem~2.3 requires the extra estimate \eqref{eq:rest}, even when Theorem~2.2 already applies.

\subsection*{Simultaneous estimates for smooth controls}
The preceding argument used one input norm. In Section~3 we need to sum the same corrections in infinitely many norms, with a different cost constant in each. A polynomial sequence of time lengths allows the decay accumulated in the preceding intervals to dominate every one of these constants.

\statement{Proposition 2.4 (one input at every derivative order)}
Suppose \eqref{eq:st} holds with base norm $H^1_0$ and the joining assumptions of Section~1. Thus a step of length $t$ reduces a radius $r\le e^{-F/t^p}$ to at most $re^{-1/t^p}$. Assume the same input for each step belongs to every $H^m_0(0,t;U)$ and satisfies
\[
 \|h\|_{H^m}\le e^{F_m/t^p}r^{1/k}\qquad(m=1,2,\ldots)
\]
with $F_1=F$. Then there exists $B$ independent of $m$ such that for $0<T\le1$ and $\|x\|\le e^{-B/T^p}$ there is a single null control $h$ satisfying
\[
 \|h\|_{H^m(0,T;U)}\le e^{C_m/T^p}\|x\|^{1/k}\qquad(m=1,2,\ldots).
\]
Its zero extension is smooth. In Theorem~1.2 the step hypothesis follows if the same coefficient inputs satisfy $\|h_j\|_{H^m}\le e^{C_m N^\alpha}$ at all orders, with the cutoff and the state estimates fixed in the base norm. Indeed the actual polynomial input has each of the required bounds by $N^\alpha\le (K+1)^\alpha t^{-p}$, and the contraction uses only the base norm.

\lead{Proof}
Choose $t_i=c_*T(i+1)^{-2}$ for $i\ge0$, with $c_*^{-1}=\sum_{i\ge0}(i+1)^{-2}$. Set
\[
 d=(c_*T)^{-p},\qquad b_i=(i+1)^{2p},\qquad A_i=\sum_{j<i}b_j,\qquad
 r_i=\|x\|e^{-d A_i}.
\]
The point of these lengths is that $A_i/b_i$ tends to infinity. For $i\ge2$, summing the last half of the terms gives $A_i\ge c_p i^{2p+1}$. Thus
\[
 L=\sup_i(Fb_i-A_i)<\infty,\qquad
 M_m=\sup_i(F_m b_i-A_i/k+i)<\infty .
\]
For $\|x\|\le e^{-dL}$ the radius $r_i$ meets the base smallness condition at time $t_i$, and \eqref{eq:st} reduces it to at most $r_{i+1}$. The input norms of order $m$ sum to at most
$\|x\|^{1/k}e^{d M_m}/(1-e^{-d})$.
Summing after zero extension gives the same function in every $H^m_0$, by uniqueness of the $L^2$ limit. The state pieces join by summability and their endpoints tend to zero. For each $j\ge0$, the estimate $\|v^{(j)}\|_\infty\le\sqrt T\|v^{(j+1)}\|_2$ on smooth compactly supported functions and approximation in $H^{j+1}_0$ give a continuous derivative vanishing at the two ends. The fundamental theorem of calculus identifies the limiting derivatives. Thus the zero extension is smooth. \hfill$\square$

\Needspace{9\baselineskip}
\section{One signal for infinitely many missing modes}

\statement{Theorem 3.1 (one real signal)}
For each $1\le\alpha<2$ put $p=\alpha/(2-\alpha)$. There is an affine map $\Gamma:L^2(0,\pi)\to L^2(0,\pi)$ with bounded linear part, fixed for this $\alpha$, with the following property for the homogeneous Neumann problem
\[
 z_t-z_{xx}=u(t)\Gamma[z].
\]
Every odd-index cosine mode is lost at first order. Write $x_{\rm even}$ and $x_{\rm odd}$ for the orthogonal projections according to the cosine index, including the constant among the even modes. For every $T>0$ and every real $L^2$ datum $x$, there is one signal $u\in C_c^\infty(0,T)$ driving the solution to zero along a path in $C([0,T],L^2)\cap L^2(0,T;H^1)$. For each integer $m\ge1$ write $\cost_T$ for the cost in $H^m_0(0,T)$. The same $u$ satisfies all the estimates
\begin{equation}\label{eq:split}
 \cost_T(x)\le\|u\|_{H^m(0,T)}\le \exp(C_m/T^p)\big(\|x_{\rm even}\|_2+\|x_{\rm odd}\|_2^{1/2}\big),
 \qquad 0<T\le1,
\end{equation}
with $C_m$ independent of $x,T$. On each nonzero ray $a x$, the order at fixed $T>0$ as $a\downarrow0$ is exactly $a$ if $x_{\rm odd}=0$, and $\sqrt a$ otherwise. For one fixed odd unit vector $w$ and all sufficiently small $T$,
\[
 \cost_T(aw)\ge \exp(c/T^p)\sqrt a\qquad (a>0).
\]
This addresses the existence question in Beauchard and Marbach \cite[Remark 1.18]{BM}. We use the permitted freedom to choose the nonlinearity. The spatial coupling is nonlocal.

For each missing mode, successive blocks supply pairs of rapidly damped modes with opposite signs of the quadratic transfer. Each input pulse acts most strongly on the mode whose diffusion time matches its duration. We estimate the sum of the unwanted interactions and the price of returning all the directly controlled modes to zero.

\stephead{Step~1. A triangular heat equation}
Use the orthonormal Neumann basis $e_0=1/\sqrt\pi$, $e_n=\sqrt{2/\pi}\cos(nx)$ for $n\ge1$. Write $X=L^2(0,\pi)$, $P$ and $Q$ for the even-index and odd-index projections and $S_t e_n=e^{-n^2 t}e_n$. Even and odd always refer to the integer index. The heat solution space is $Z_t=C([0,t],X)\cap L^2(0,t;H^1)$. To compare the state norms with \cite{BM}, consider the form $\int(fg+f'g')$ on $H^1$. It gives a compact positive inverse on $X$ by representation and compact embedding. For an eigenvalue $1/\lambda$ of this compact operator the eigenvectors satisfy $-f''=(\lambda-1)f$ with the derivative zero at the two endpoints, by the weak equation and integration by parts. Solving this ODE and using completeness gives the displayed basis and $H^1$ norm squared $\sum(1+n^2)|f_n|^2$ (the form-normalized family is complete by testing the form). This norm and the one with $(1+n)^2$ in \cite{BM} agree up to a factor $\sqrt2$.

Let $R\ge2$ be an integer to be fixed once, $1\le\alpha<2$. For $q\ge1$ define
\[
 n_q=2R^{\lceil q^\alpha\rceil},\qquad \lambda_q=n_q^2.
\]
Assign labels $j(q)$ and signs $\sigma_q$ in successive blocks. For each $L=1,2,4,\ldots$, the block $2L-1\le q\le4L-2$ consists of
\[
 (1,+),(1,-),(2,+),(2,-),\ldots,(L,+),(L,-).
\]
Define $\mu$ supported on all even indices with $\mu_n=1/(1+n)$ except $\mu_{n_q}=1/q$. Put
\[
 Bz=\sum_{q\ge1}\frac{\sigma_q}{q}\,z_{n_q}\,e_{2j(q)-1},
 \qquad \Gamma[z]=\mu+Bz.
\]
Then $\mu\in X$ and the series converges absolutely in $X$ by Cauchy--Schwarz. Thus $B=QBP$ is bounded on $X$, and $\Gamma:H^1\to(H^1)'$ has bounded first and second derivatives. There is one real scalar control $u(t)$.

Write $y=Pz$, $v=Qz$, $y_0=Px$, $v_0=Qx$. The mild solution of the Neumann equation is
\begin{equation}\label{eq:tri}
 y(s)=S_s y_0+Y_u(s),\quad
 Y_u(s)=\int_0^s S_{s-r}\mu u(r)\dd r,\quad
 v(s)=S_s v_0+\int_0^s S_{s-r}B y(r)u(r)\dd r.
\end{equation}
Both forces are in $L^2(0,t;X)$ since $y$ is continuous in $X$. On finite cosine sums, multiplying by the coefficients and integrating gives the $Z_t$ estimate $C(\|x\|+\|f\|_{L^2 X})$ for $t\le1$, using the $X$ contraction and Cauchy--Schwarz for the zero mode. Apply to differences to pass to the weak Neumann formulation and obtain continuity at every time. Testing any weak solution against the same modes proves uniqueness, first for $y$, then for $v$.

\stephead{Step~2. Control of the visible modes}
For any $0<t\le1$ there exists a linear choice of $u\in H^m_0(0,t)$ taking $y_0$ to zero with
\begin{equation}\label{eq:even}
 \|u\|_{H^m}\le e^{C_m/t}\|y_0\|.
\end{equation}
The choice is the same for every positive integer $m$. To verify this, use Theorem~1.2 for the linear even system with $k=\alpha_{\rm test}=1$, $\beta=2$. Project onto modes $2j$, $0\le j\le N$. Take $N\ge1/t$, $l=t/2$, $\delta=1/(8N^2)$ and a nonnegative smooth bump $\rho$ of integral one supported compactly in $(0,1)$. On $(0,l)$ use
\[
 u(s)=\sum_{i=0}^N c_i\delta^{-1}\rho((l-s)/\delta-i).
\]
The supports fit since $(N+1)\delta\le t/4$. At index $2j$ the input contributes
$\mu_{2j} b_j \sum_{i=0}^N c_i r_j^i$, where
\[
 r_j=e^{-j^2/(2N^2)},\qquad b_j=\int_0^1 e^{-j^2 s/(2N^2)}\rho(s)\dd s\ge e^{-1/2}.
\]
Interpolate the polynomial to values $-e^{-4j^2 l}(y_0)_{2j}/(\mu_{2j} b_j)$. These have magnitude at most $C(1+N)\|y_0\|$. The Lagrange numerators have coefficient sum in absolute value at most $2^N$. The denominators satisfy
\[
 \prod_{i\ne j}|r_i-r_j|\ge(c/N^2)^N
 \prod_{i\ne j}|i^2-j^2|\ge(c/N^2)^N(N!)^2/2\ge e^{-CN}.
\]
Indeed the middle product is $(N!)^2$ for $j=0$ and $(N-j)!(N+j)!/2$ otherwise. Use $\sum_{j=1}^N\log j\ge\int_1^N\log s\dd s$. Each scaled bump costs $O_m(\delta^{-m-1/2})$, so the finite control and entire terminal norm are bounded by $e^{C_m N}\|y_0\|$. The remaining heat tail decays by \eqref{eq:damp}. In this linear construction choose the cutoff multiplier using only $H^1_0$. The interpolation at each step is linear and independent of $m$, and every derivative estimate holds for that same interpolation. Proposition~2.4 applies with $k=p=1$. In fact there is no initial size restriction here since the exact step is linear, so each contraction and norm estimate extends by scaling. Using fixed times and cutoffs gives one bounded linear control operator into every $H^m_0$. This proves \eqref{eq:even}.

\lead{Joining and expansion}
For \eqref{eq:tri} the bound $\|Y_u\|_{C X}\le \sqrt{t}\|\mu\|\|u\|_2$ makes the quadratic endpoint bounded bilinear before setting the two inputs equal. Only $O(\|x\|\|u\|_2)$ is omitted by the free and pure input terms. Finite joins agree with \eqref{eq:tri}. The total signal for summable pieces belongs to $H^m_0$ by zero extension. Its unique continuous mild solution agrees on every partial interval and hence also at the limit. These facts verify the corresponding assumptions of Theorem~1.2, including for Step~2.

\stephead{Step~3. A scale-selective quadratic response}
Choose a real nonzero $f\in C^\infty_c(0,1)$ of integral zero. Define
\[
 b_r(s)=\int_0^s e^{-r(s-v)}f(v)\dd v,\qquad
 F(r)=\int_0^1 f(s)b_r(s)\dd s .
\]
For $r>0$,
\[
 F(r)=\half b_r(1)^2+r\int_0^1 b_r^2>0,\qquad
 |F(r)|\le C\min(r,1/r).
\]
The ODE gives positivity. For $r\le1$ subtract the kernel $1$, whose contribution is $(\int f)^2/2=0$. For $r\ge1$ integrate the exponential against $\|f\|_\infty$. Normalize $f$ so $F(1)=1$.

Use once the pulse $u(s)=d_q q\lambda_q f(\lambda_q(s-s_q))$ on its support, with no earlier signal and zero initial even state. Before the odd heat propagation is included, the time integral of $u B Y_u$ contributed by the even index $n_r$ is exactly
\begin{equation}\label{eq:matrix}
 \sigma_r d_q^2(q/r)^2 F(\lambda_r/\lambda_q)\, e_{2j(r)-1}.
\end{equation}
Indeed $Y_{u,n_r}(s)=(q/r)d_q b_{\lambda_r/\lambda_q}(\lambda_q(s-s_q))$ during the pulse. Each column has one main term of prescribed sign. For a fixed column $q$ the sum of the absolute coefficients other than the main one when $d_q=1$ satisfies
\begin{equation}\label{eq:row}
 \sum_{r\ne q}(q/r)^2|F(\lambda_r/\lambda_q)|
 \le 2C\sum_{j\ge1}(1+j)^2R^{-2j}<1/32 .
\end{equation}
Indeed $q/r\le1+|q-r|$ and successive exponents $\lceil q^\alpha\rceil$ increase by at least one. Fix the integer $R$ large enough once, independently of the Sobolev order and the times.

\stephead{Step 4. A scalar test in every time interval}
Use Theorem~1.3 with $k=\beta=2$, the given $\alpha$ and $N\ge t^{-1/(2-\alpha)}$ large, so $1/t\le N^\alpha$. For a constant $D\ge2$ to be fixed, take the least dyadic $L\ge DN$. In that block keep the $2N$ columns assigned to the first $N$ odd indices, a set $I$. All these column labels are between $DN$ and $8DN$. Let $s_i=t/8+(i-1)N^{-8}$, $1\le i\le N+1$, and $s_*=t/8+2N^{-7}<t/4$. Each interval $(s_i,s_i+N^{-8}/2)$ can hold any one of these pulses since $\lambda_{\min}=\min_{q\in I}\lambda_q\ge R^{2(DN)^\alpha}$.

Take the first $N$ odd coordinates at time $s_*$ as the test space in \eqref{eq:sign}, with projection $\Pi$. The target is $y_*=-\Pi S_{s_*}Qx$, of norm at most one. For each interval take as its family all isolated quadratic responses in these coordinates from zero with a single pulse in that interval, with amplitude $d_q=2N^{1/4}$. For a unit test $g$ first use amplitude one and choose the column with label $j(q)$ maximizing $|g_j|$, and sign $\sigma_q$ matching that coordinate. The pairing from \eqref{eq:matrix} is at least $(31/32)\|g\|_\infty$ by \eqref{eq:row}. Restoring odd heat propagation to $s_*$ costs at most $C_DN^{-3}$ in this pairing. In fact the projected heat multiplier differs from the identity by at most $8N^{-5}$, and the signal's integral norm and the supremum of its isolated even response are each at most $Cq$. The actual squared amplitude multiplies the pairing by $4\sqrt N$. Since $\|g\|_\infty\ge N^{-1/2}$, \eqref{eq:sign} holds strictly for large $N$.

\stephead{Step 5. The mixed terms}
Choose any one column $q_i$ in each interval, allowing repetitions. Multiply its pulse by $\sqrt{\lambda_i'}$, where the weights $\lambda_i'$ are nonnegative with sum one. We use primes to distinguish these weights from the decay rates. The effective amplitudes $d_i=2N^{1/4}\sqrt{\lambda_i'}$ satisfy $\sum |d_i|\le C N^{3/4}$. For their summed signal $U$ this gives $\|U\|_1\le C_D N^{7/4}$. Its $H^m_0$ norm is at most
\[
 \sum_i C_m |d_i| q_i\lambda_{q_i}^{m+1/2}\le e^{C_{D,m}N^\alpha}.
\]
At time $s$ separated by a gap $\tau>0$ from the end of pulse $u_i$,
\begin{equation}\label{eq:res}
 \|Y_{u_i}(s)\|\le C |d_i| q_i\lambda_{q_i}^{-1}\tau^{-1}\|\mu\|.
\end{equation}
Subtract the even heat multiplier at the start of that pulse. Its contribution vanishes by zero mean and its time derivative has norm at most $C/\tau$. On a later pulse the sum of earlier responses is therefore bounded by $C_D N^{39/4}/\lambda_{\min}$. Integrating their products with the later signal and the bounded operator $B$ shows that the discrepancy between the actual quadratic response and the weighted sum of isolated ones is at most $C_D N^{23/2}/\lambda_{\min}$ in the full odd space.

\stephead{Step 6. Exact linear return}
At time $t/4$ the even response is at most $C_D N^{10}/\lambda_{\min}$ by \eqref{eq:res}, since the gap is at least $N^{-8}/2$. Use the linear control of Step~2 to return it to zero at $l=t/2$. This correction has $H^1$ norm at most
\[
 C_D N^{10}e^{4C_1/t}/\lambda_{\min}\le e^{-4N^\alpha}
\]
if $2D^\alpha\log R>4C_1+5$ and $N$ is sufficiently large. Its contribution to the odd endpoint has norm at most $C(1+C_D N^2)e^{-4N^\alpha}$ by the bound on $\|U\|_1$ and the even integral formula. The mixed error in Step~5 is also exponentially small. The first input coefficient $h_1$ is the corrected signal. Take a separate $h_2$ by Step~2 annihilating the even free datum $Px$ at $l$. It contributes nothing to the quadratic term at this order.

Thus $z_1=0$ exactly, $z_2$ is odd, and \eqref{eq:mix} holds with $J=S_{l-s_*}$ on the first $N$ odd coordinates. The norm of $z_2$ is bounded by $e^{C_{D,1}' N^\alpha}$ by the integral formulas. The remaining odd heat tail decays as required by Theorem~1.2. Use the same linear operator for every derivative order. In the exponentially small correction choose $D$ using only $C_1$ and estimate the error in the odd field using the $H^1$ bound, which controls the integral norm. For any $m$ the correction still satisfies
\[
 \|h_{\rm corr}\|_{H^m}\le C_D N^{10}e^{4C_m/t}/\lambda_{\min}
             \le e^{C'_{D,m}N^\alpha}.
\]
The pulses and the separate even null input have the same type of bound. The test directions, selections and weights depend only on the base construction. The cutoff multiplier and smallness radius in Proposition~2.4 can therefore be fixed independently of $m$. The resulting local estimate holds for one signal at all orders.

For pure odd data the rescaling $(u,y,v)\mapsto(bu,by,b^2v)$ of signal, even and odd fields takes initial state $x$ to $b^2x$ and preserves the null condition. Thus the bound extends to every odd datum.

For general data with $0<T\le1$ first use Step~2 on $(0,T/2)$, leaving the even state zero. The odd norm there is bounded by $\|Qx\|+e^{C_1'/T}\|Px\|^2$ from \eqref{eq:tri}. Apply the pure odd bound on $(T/2,T)$ and sum the two costs to obtain \eqref{eq:split}, since $p\ge1$.

The pure odd rescaling uses the common radius and the general-data split uses the same linear inverse, so the estimate holds simultaneously at every derivative order after these operations as well. To obtain compact support inside $(0,T)$ put $\tau=\min(1,T)$, evolve freely for $\tau/4$, use the construction on the next $\tau/2$ and remain at zero thereafter. Free heat contracts both initial components separately. Zero extension preserves all the derivative norms, and the shorter time changes only the constants $C_m$. This gives a single $C_c^\infty(0,T)$ signal. The constants may depend on $m$.

\stephead{Step~7. Necessity at fixed time}
For $Qx\ne0$, write $h=\|u\|_{H^m}$. The odd equation for any null path from $ax$ gives
\[
 a\|S_T Qx\|\le C_T(a\|Px\|h+h^2).
\]
The left coefficient is positive by injectivity. Absorb the mixed term when $h$ is small. Larger inputs already satisfy the lower bound for small $a$. For $Qx=0$ and $x\ne0$ the even equation gives $a\|S_T Px\|\le\sqrt T\|\mu\|h$. This proves the two fixed-time orders.

\stephead{Step~8. A fixed direction with sharp short-time growth}
Take a unit odd vector $w$ with $w_{2j-1}=c_0/j$ for $j\ge1$, $c_0>0$. With zero even initial datum, the response at $n_q$ has time $L^2$ norm at most $\|u\|_2/(q\lambda_q)$, by multiplying its scalar ODE by the response and integrating. For every null control from $a w$, therefore,
\[
 a(c_0/j)e^{-(2j-1)^2T}\le
 \|u\|_2^2\sum_{j(q)=j}q^{-2}\lambda_q^{-1}
 \le C\|u\|_2^2 e^{-d j^\alpha},\qquad d=2\log R,
\]
since $q\ge j$. Absolute convergence justifies integration term by term. Choose $j=\lfloor b T^{-1/(2-\alpha)}\rfloor$ with $b>0$ so small that $4b^{2-\alpha}\le d/2$. For all sufficiently small $T$, $j\ge b T^{-1/(2-\alpha)}/2$, and $4j^2T\le(d/2)j^\alpha$. The factor $1/j$ can be absorbed into half of the remaining exponential. Taking square roots proves the asserted $e^{c/T^p}\sqrt a$ lower bound for every $a>0$, even in the weaker time $L^2$ norm. This is also \eqref{eq:obstruction} with the coordinate functional divided by $e^{-(2j-1)^2T}c_0/j$, whose norm is at most $e^{C/T^p}$. In particular the same exponent holds on the worst $L^2$ ball of radius $0<a\le1$ for the stated $H^m_0$ costs.

\lead{What changes with the system}
For any prescribed $1\le p<\infty$, put $\alpha=2p/(p+1)$. Every member has quadratic control of the entire odd subspace, yet the logarithmic growth exponent in time can be any such $p$. Even for one fixed nonzero direction and the same set of missing modes, the order in amplitude alone does not determine the time cost. All members use an affine map with bounded linear part on $X$, hence also meet the derivative bounds in (1.6) of \cite{BM}. That paper uses signed blocks of frequencies in its construction for negative Sobolev controls. Here the active finite group moves with the cutoff. Separated pulse lengths control the diagonal error, the later exact linear correction costs exponentially little, and only the remaining quadratic tail is left to heat decay. The map $\Gamma$ stays fixed as $m$ and $T$ vary. There is no assertion that the particular map of \cite[Theorem 6]{BM} has the new property.

\lead{A useful distinction}
The lower estimate on $w$ does not imply an exponential lower estimate with a common positive coefficient on every fixed odd direction. Its use of a coordinate with index depending on time is essential to the proof. No tail assumption on the initial datum is needed in \eqref{eq:split}. The same signal works at every derivative order because Proposition~2.4 fixes all the times using only the base estimates.

\Needspace{9\baselineskip}
\section{A single localized heat source in three dimensions}
The example that motivates the square-root question is a horizontal rotation in a ball. A vertical buoyancy force does no work against this field to first order. For the system below, Jin \cite[Proposition~7]{Jin} gives a lower bound $c\sqrt a$ on one such ray and an upper bound $C_\zeta a^{1/2-\zeta}$ for small data of norm $a$ on every admissible domain, for $0<\zeta<1/8$. We remove the loss $\zeta$ and determine which initial directions require the square root. The argument uses only small solutions and the energy inequalities, independently of the global steering construction in \cite{Jin}.

Let \(\Omega\subset\R^3\) be smooth, bounded and connected, \(\omega\subseteq\Omega\) nonempty open, and \(T,\nu,\kappa>0\) arbitrary and independent. On \(Q=(0,T)\times\Omega\) take the real system
\begin{equation}\label{eq:bs}
\begin{aligned}
 v_t-\nu\Delta v+\Div(v\ot v)+\nabla p_f&=\theta e_3,\qquad \Div v=0,\\
 \theta_t-\kappa\Delta\theta+\Div(\theta v)&=\ind_\omega h,\qquad
 v|_{\partial\Omega}=0,\quad\theta|_{\partial\Omega}=0 .
\end{aligned}
\end{equation}
Here \(e_3=(0,0,1)\), \((v\ot w)_{ij}=v_iw_j\), \((D_xv)_{ij}=\partial_j v_i\), and divergence acts on rows. We take \(U=L^2(\omega)\), signed inputs extended by zero, \(H\) the \(L^2\) closure of compactly supported smooth solenoidal fields, \(V=H\cap H^1_0(\Omega)^3\), and
\(X=H\times L^2(\Omega)\), \(Z=V\times H^1_0(\Omega)\), with the Hilbert product norm for \(X\) and gradient norm for \(Z\).

An admissible state \(z=(v,\theta)\) belongs to \(C_{\rm w}([0,T];X)\cap L^\infty(0,T;X)\cap L^2(0,T;Z)\). Equations \eqref{eq:bs} hold distributionally with \(p_f\in\D'(Q)\), the wall traces almost everywhere in time. Use the weakly continuous representatives at every specified time. Require for \(s=0\) and almost every \(s\in(0,T)\), in each case for every \(t\in[s,T]\),
\[
\begin{aligned}
 \tfrac12\|v(t)\|_2^2+\nu\int_s^t\|\nabla v\|_2^2
 &\le\tfrac12\|v(s)\|_2^2+\int_s^t\!\int_\Omega\theta v_3,\\
 \tfrac12\|\theta(t)\|_2^2+\kappa\int_s^t\|\nabla\theta\|_2^2
 &\le\tfrac12\|\theta(s)\|_2^2+\int_s^t\!\int_\omega h\theta .
\end{aligned}
\]
The cost is the infimum of \(\|h\|_{L^2(0,T;U)}\) over controls admitting at least one such trajectory with both endpoint equalities in \(X\).

\statement{Theorem 4.1} There is \(B=B(\Omega,\omega,\nu,\kappa)>0\) such that
\begin{equation}\label{eq:B}
 \cost_T(z_0)\le\ee^{B/T}\sqrt{\|z_0\|_X}
 \qquad (0<T\le1,\ \|z_0\|_X\le\ee^{-B/T}).
\end{equation}
Let \(H_0\subset H\) be the closed span of all Dirichlet Stokes eigenfields \(w\) with \(w_3=0\). For every \(T>0\) and fixed \(x=(v_0,\theta_0)\in X\) one has
\[
 \cost_T(ax)\asymp\sqrt a\quad\text{if }v_0\notin H_0^\perp,\qquad
 \cost_T(ax)=o(\sqrt a)\quad\text{if }v_0\in H_0^\perp.
\]
The supremum over the closed energy ball of radius \(a\) is comparable to \(\sqrt a\) if \(H_0\ne\{0\}\), and is \(o(\sqrt a)\) otherwise. For both the directional and the worst costs the comparisons of Theorem~2.2 hold with \(k=2\), \(R_T=H_0^\perp\times L^2(\Omega)\), and the linear and quadratic variations defined below.

For every \(1/2\le\gamma\le1\), the directional bound \(\cost_T(ax)=O_{T,x}(a^\gamma)\) at every \(T>0\) is equivalent to the following test at every \(T>0\), with a constant depending on \(T,x\). The test is
\[
 |(S_Tx,(p,q))|\le C_{T,x}\|(p,q)\|_X^{1/\gamma-1}
 \|\Psi\|_{L^2((0,T)\times\omega)}^{2-1/\gamma}.
\]
Here \((p,q)\) is arbitrary in \(X\) and \(\Psi\) is the scalar part of its free adjoint evolution. The test follows from Theorem~2.3 after the verification of \eqref{eq:BX} and \eqref{eq:B} below.

\lead{Operators} Write \(P\) for the orthogonal projection to \(H\), \(A=-P\Delta\) on \(V\cap H^2\), and \(D=-\Delta\) on \(H_0^1\cap H^2\) in the scalar equation. Let \(S_t\) denote the free coupled linear evolution obtained by dropping both transport terms. Denote the zero-initial linear solution operator on a force pair by \(\I\). Its velocity component includes buoyancy from its scalar solution.

\lead{Linear estimates} We include the analytic details because the cost infimum ranges over weak paths. On \([0,t]\) set
\[
 \|z\|_{\E_t}=\|z\|_{C Z}+\|z\|_{L^2 H^2}+\|\dt z\|_{L^2 X},\qquad
 \|z\|_{\mathcal W_t}=\|z\|_{L^\infty X}+\|z\|_{L^2 Z}.
\]
Constants below are uniform for \(0<t\le1\), except for explicit powers or exponentials of \(1/t\). They can depend on a fixed upper bound for \(t\) if longer times are used.

Both positive diagonal operators come from the gradient form. Poincaré, compact embedding and the spectral theorem give orthonormal eigenbases on the two energy spaces. The basis vectors divided by the square roots of their eigenvalues are complete orthonormal systems in the gradient spaces by testing the form. Elliptic regularity \cite[Lemma 4.2]{N}, \cite[Theorem 4.31]{H} identifies the domains and bounds the \(H^2\) norms by the positive operator norms. For \(z_0\in Z,\ f\in L^2 X\) this gives
\[
 \|S_{\cdot} z_0+\I f\|_{\E_t}\le C(\|z_0\|_Z+\|f\|_{L^2 X}).
\]
Indeed on scalar spectral sums expand the squared norm of \(\partial_s\theta+\kappa D\theta\), integrating the cross term up to any time. Apply the same calculation to velocity with the scalar solution on the right. Apply the estimates to differences of truncations to pass in the strong space. For general \(z_0\in X\) one has \(\|S_t z_0\|_Z\le Ct^{-1/2}\|z_0\|_X\) by \(\sup_{\lambda>0}\lambda^{1/2}\ee^{-c t\lambda}\le C t^{-1/2}\) and convolution of the bounded heat-to-velocity force. In particular \(S_t\) is compact for \(t>0\).

Write \(Bh=(0,\ind_\omega h)\), \(C(z,\widetilde z)=(P(v\cdot\nabla)\widetilde v,(v\cdot\nabla)\widetilde\theta)\) and \(\mathcal B=-\I C\). Since \(H^2\hookrightarrow L^\infty\),
\[
 \|C(z,\widetilde z)\|_{L^2X}+\|\mathcal B(z,\widetilde z)\|_{\E_t}
 \le C_0\|z\|_{\E_t}\|\widetilde z\|_{\E_t}.
\]
From \(z=S_\cdot z_0+\I Bh+\mathcal B(z,z)\), iteration in the strong ball of twice the linear norm \(b\) contracts for \(4C_0 b\le1/2\). Strong solutions satisfy both work identities at every pair of times by testing and the zero traces.

\lead{Weak paths and joins} For any admissible path, the two inequalities and Gronwall give
\begin{equation}\label{eq:energy}
 \|z\|_{\mathcal W_t}\le C(\|z_0\|_X+\|h\|_{\U_t}).
\end{equation}
For existence, project both equations and initial states onto the first modes. The two energy identities give \eqref{eq:energy} and prevent finite-dimensional blowup. Interpolation gives \(\mathcal W_t\subset L^{8/3}L^4\), hence both fluxes are bounded in \(L^{4/3}L^2\) and the time derivatives in \(L^{4/3}Z'\), since the projections contract the gradient norm. Each fixed coefficient is equicontinuous, so take a subsequence converging uniformly in every coefficient. This gives weak convergence at every time and weak continuity. The integrated squared tail in \(X\) is bounded by the integrated squared gradient divided by the first omitted eigenvalue in the relevant component. Thus convergence is strong in \(L^2 X\), and after extraction strong in \(X\) at almost every time.

Products converge in \(L^1\), and the bounded fluxes converge weakly in \(L^{4/3}L^2\) to these products. Pass to the equations using finite-mode tests and then gradient-space density. The work terms converge in \(L^1\). Lower semicontinuity at each terminal time and on each restricted interval gives both inequalities from zero and the same full-measure set of strong convergence times to every later time. The appendix deals with pressure and density.

At concatenations add each inequality separately. For countably many pieces as in Section~1, \eqref{eq:energy} gives summable \(\mathcal W\) norms, so the states tend uniformly to zero in \(X\) at accumulation. Pass to that endpoint by the inequalities on finite unions. The trace terms telescope for the projected distributional equations, then one recovers a single pressure. The countable union of excluded starting sets and joins is null, and the first start is retained.

\lead{Uniform expansion for every weak solution} From zero and small \(h\), let \(z^h\) be the strong solution. Put \(Z_h=\I Bh\). The bilinear bound gives
\[
 \|z^h\|_{\E_t}\le C\|h\|,\qquad
 z^h= Z_h+\mathcal B(Z_h,Z_h)+O_{\E_t}(\|h\|^3).
\]
Indeed subtract \(Z_h\) first to obtain the quadratic error, then expand the difference of bilinear terms. Define \(L_th=Z_h(t)\) and \(Q_t(h)=\mathcal B(Z_h,Z_h)(t)\).

Let \(z\) be any weak solution from \(x\) with the same \(h\) and put \(w=z-z^h=(w_v,w_\theta)\). Testing the weak equations against the strong fields, and combining with the work inequalities, gives
\begin{equation}\label{eq:diff}
 \|w\|_{\mathcal W_t}\le C\|x\|_X.
\end{equation}
Indeed the convection terms remaining in relative energy are integrals of
\(-((w_v\cdot\nabla)v^h)\cdot w_v-((w_v\cdot\nabla)\theta^h)w_\theta\).
Integrate by parts to put derivatives on the differences. The resulting spatial integrals are bounded in absolute value by \(C\|z^h\|_\infty\|w\|_X\|w\|_Z\). Buoyancy costs at most \(\|w\|_X^2/2\). Absorb half the dissipation, then use Gronwall with \(1+\|z^h\|_\infty^2\) integrable. The cross tests follow by spectral truncation and time smoothing, converging in \(C Z\) with derivatives in \(L^2 X\). Weak fluxes are in \(L^{4/3}L^2\). The identical estimate gives agreement with any strong solution started at an allowed restart time with the same state and input.

Let \(a=\|x\|_X,\ b=\|h\|\). The flux difference \(F\), consisting of \(v\ot v-v^h\ot v^h\) and \(\theta v-\theta^h v^h\), has \(L^1_t L^2_x\) norm at most \(C a(a+b)\) by interpolation and \eqref{eq:diff}. The pair of projected divergences maps \(L^2\) to \(Z'\) boundedly. The linear evolution maps \(Z'\) to \(X\) with norm at most \(Cs^{-1/2}\) for \(0<s\le1\), by the diagonal spectral bound and the integrable convolution for buoyancy. Variation of constants therefore yields
\[
 \int_0^t\|w(s)-S_s x\|_X\,ds\le C\sqrt t\, a(a+b).
\]
To justify the formula, solve first each scalar coefficient equation and then the velocity coefficient equations with that scalar solution. The integrals converge in \(L^1_t X\) by the preceding integrable kernel and absolute integration. Uniqueness of coefficients identifies the result with the weak difference a.e.

By averaging both bounds choose a common allowed \(s\in(t/4,t/2)\) such that
\[
 \|w(s)\|_Z\le Ct^{-1/2}a,\qquad
 \|w(s)-S_sx\|_X\le Ct^{-1/2}a(a+b).
\]
For example take each threshold large enough to exclude less than half the interval, using the integrated square for the first bound. If \(a+b\le c\sqrt t\) for sufficiently small \(c\), the strong construction now applies from \(s\), and agrees with \(z\) there by relative energy. Subtracting the two strong equations and absorbing the bilinear difference gives
\(\|w\|_{\E([s,t])}\le Ct^{-1/2}a\). On this last interval the difference of convection terms in \(L^2 X\) is therefore at most \(Ct^{-1}a(a+b)\). Propagate the discrepancy at \(s\) linearly in \(X\) and add the contribution of that force. We obtain
\begin{equation}\label{eq:BX}
 \|z(t)-S_t x-L_t h-Q_t(h)\|_X
 \le C\left(t^{-1}a(a+b)+b^3\right).
\end{equation}
This gives \eqref{eq:exp} for \(p=1\), and the fixed-time argument works with changed constants on any finite horizon.

If \(h_n\rightharpoonup h\) in \(\U_t\), then \(Z_{h_n}\rightharpoonup Z_h\) in \(L^2H^2\cap H^1X\), with strong \(L^2 X\) convergence by the same tail argument. The products converge distributionally. Their convective derivatives are bounded in \(L^2 L^2\), so converge weakly there, and projection preserves the weak limits. Since the forced linear endpoint is bounded from \(L^2 X\) to \(X\), \(Q_t(h_n)\rightharpoonup Q_t(h)\). The estimates above apply to the energy cost itself, even for rough initial states.

\lead{A linear scalar preparation} For \(0<l\le1\) the heat equation \(\theta_t+\kappa D\theta=\ind_\omega h\) admits a null control on \([0,l]\) with norm at most \(\ee^{C/l}\|\theta(0)\|_2\). Here is the short-time dependence needed below. Use Guerrero \cite[pp.~32--34, (14), (16), (20)]{G} with zero backgrounds, zero vector unknown and homogeneous scalar adjoint \(-\psi_t-\kappa\Delta\psi=0\), rescaling time by \(\kappa\). Write \(d=\kappa l\) and \(q(s)=\sigma/[s(d-s)]^4\), \(s=\kappa t\). Take a fixed sufficiently large spatial parameter and \(\sigma=C_0(d^7+d^8)\) with \(C_0\) fixed large. The zero-order term of (20) gives
\[
 \iint q^3\ee^{-2q b(x)}|\psi|^2
 \le C\iint_{(0,d)\times O_1} q^3\ee^{-2q b(x)}|\psi|^2 .
\]
Here \(O_1\Subset\omega\) is an interior ball, \(0<c\le b(x)\le C\) is the spatial numerator in (16) of \cite{G}, and fixed positive spatial factors have been absorbed. The left integral is over \((0,d)\times\Omega\). On the middle third \(q\asymp 1+1/d\), and the weight is bounded above everywhere. Since \(\|\psi(0)\|_2\le\|\psi(t)\|_2\), this gives \(\|\psi(0)\|_2\le\ee^{C/l}\|\psi\|_{L^2((0,l)\times O_1)}\). Represent the bounded functional \(\psi|_{O_1}\mapsto-(\theta(0),\psi(0))\) on the closure of the observations by an \(L^2\) control. Duality against all terminal tests gives the claim.

\lead{Verification of Theorem 1.2} Take \(k=2,\ \alpha=1,\ \beta=2,\ p=1\). The subspace \(Y=H\times\{0\}\) has scalar component zero. Its free evolution is \(S_v(t)=\ee^{-\nu t A}\). Use \(D_N\) corresponding to the Stokes eigenvalues \(\mu_j\le N^2\), with velocity projection \(\Pi_N\) and range \(E_N\). This gives \eqref{eq:damp} immediately. Write \(b=t/4\). Within the active half of length \(2b\) use the first interval of length \(b\) to apply the scalar preparation to the coefficient of degree two, starting from the unit datum \(x\) of \eqref{eq:formal}. Use no first-order input there. The scalar coefficient ends at zero and the resulting velocity \(v_*\) has \(H\) norm at most \(\ee^{C/t}\) by the linear energy estimate. All bounds in this construction are for \(N\ge t^{-1}\) sufficiently large.

On the second interval of length \(b\), with its time translated to \(s\in[0,b]\), we will use one localized velocity for each time interval in Theorem~1.3. Choose nested interior balls \(O_1\Subset O_2\Subset O_3\Subset\omega\) and \(0\le\chi\in C_c^\infty(O_2)\) equal to one on \(O_1\). By Chaves-Silva and Lebeau \cite[p.~1147, (3.5)]{CL},
\begin{equation}\label{eq:curl}
 \|y\|_2^2\le C\ee^{CN}\|\curl y\|_{L^2(O_1)}^2,\qquad y\in E_N .
\end{equation}
For \(y\in E_N\) put \(J_y=\curl(Ay)\), \(d_y=\curl(\chi J_y)\), \(M_y=D_xd_y+(D_xd_y)^\top\). The compact solenoidal field \(d_y\) gives
\[
 (-\Div M_y,z)=(-\Delta d_y,z)=(d_y,Az)=(\chi J_y,J_z),\qquad z\in E_N.
\]
\lead{A test for strain}
Let $\mathsf{E}g=(D_xg+(D_xg)^\top)/2$ denote the symmetric gradient. For each $g\in E_N$ with unit $H$ norm, \eqref{eq:curl} applied to $Ag$ gives
\[
 \int M_g:\mathsf{E}g=(\chi J_g,J_g)\ge e^{-CN},
\]
since $\|Ag\|_2\ge\mu_1$. The stationary Stokes estimates give $\|g\|_{H^{2j}}\le C_jN^{2j}$ for every fixed $j$, by iteration with forcing $Ag$. Thus $\|M_g\|_1\le C N^6$ and there is a point $x_0\in\supp\chi$ with $|\mathsf{E}g(x_0)|\ge e^{-A_0N}$ for a fixed $A_0$. Also $m=\dim E_N\le CN^4$. Indeed each component of point evaluation has norm $\le CN^2$ by $H^2$ embedding. Sum its squares on an orthonormal basis and integrate in space.

We use compactly supported velocities of the form
\begin{equation}\label{eq:loop}
 U_1=e_3\Delta\Phi-\nabla\partial_3\Phi,\quad q_1=(\dt-\nu\Delta)\Delta\Phi,\quad
 p_1=(\dt-\nu\Delta)\partial_3\Phi .
\end{equation}
Here $\dt$ is the time derivative on the second quarter. The field $U_1$ is solenoidal and $(\dt-\nu\Delta)U_1+\nabla p_1=q_1 e_3$. Take $h_1=(\dt-\kappa\Delta)q_1$, $h_2=U_1\cdot\nabla q_1$ there. The linear response $(U_1,q_1)$ ends at zero. The second input cancels the scalar transport at order two, leaving temperature zero and velocity
\begin{equation}\label{eq:vel}
 S_v(b)v_*-\int_0^b S_v(b-s)P\Div(U_1\ot U_1)(s)\dd s .
\end{equation}

\lead{A finite list of velocity profiles}
Use the coordinate unit vectors and the six vectors $(e_i\pm e_j)/\sqrt2$, $i<j$. Their tensor squares span the symmetric matrices and sum to $3I_3$. Rotate by an orthogonal matrix with third row $(1,2,3)/\sqrt{14}$ and reverse individual signs to obtain vectors $u_j$ with $-1<(u_j)_3<0$. Thus for some $\gamma>0$ every symmetric trace-free matrix $M$ satisfies
\[
       \max_j (u_j\ot u_j):M\ge\gamma |M|.
\]
Indeed the pairings sum to zero, and they cannot all vanish on the unit sphere.

Write $\mathcal D\Phi=e_3\Delta\Phi-\nabla\partial_3\Phi$. Following the choice of directions in \cite[Section 12]{L}, choose $\xi_j$ so that $\xi_j(\xi_j)_3-e_3|\xi_j|^2=u_j$. Take the horizontal component parallel to that of $u_j$, with length $\sqrt{-(u_j)_3}$, and third component equal to the ratio of the two horizontal lengths, that of $u_j$ divided by that of $\xi_j$. Fix a real unit $L^2$ bump $a_0\in C_c^\infty(B(0,1))$ and let
\[
 \Psi_j(y)=\sqrt2\,L^{-2}a_0(y)\cos(L\xi_j\cdot y),
 \qquad W_j=\mathcal D\Psi_j .
\]
The product rule gives $W_j=\sqrt2\,u_j a_0\cos(L\xi_j\cdot y)+O_{L^2}(L^{-1})$. Integration by parts once in the $\xi_j$ direction for the double frequency gives
$\left|\int W_j\ot W_j-u_j\ot u_j\right|\le C/L$.
Choose $L$ once so that this is below $\gamma/4$ for every $j$.

\lead{One velocity per time interval}
Set $s_*=b/2$ and $r=e^{-D_0 N}$ with $D_0>A_0+1$. Use $m+1$ consecutive intervals of length $r$ ending at $s_*$, all in $(b/8,5b/8)$ for large $N$. On the interval starting at $s_i$, take
\[
 \Phi_i(s,x)=\rho((s-s_i)/r)\Psi_j((x-x_0)/r),
\]
where $\rho\in C_c^\infty(0,1)$ has $L^2$ norm one. Its support lies in the prescribed cylinder with base $O_3$. Write $U_i=\mathcal D\Phi_i$. The isolated response $v_i$ is the projection on $E_N$ of the integral in \eqref{eq:vel} with its minus sign, evaluated at $s_*$ instead of $b$ and with $U_i$ in place of $U_1$. Thus
\[
 (v_i,g)=\int_0^{s_*}\int U_i\ot U_i:\mathsf{E}(S_v(s_*-s)g)\dd x\dd s.
\]
The pressure disappears by solenoidality. At every point of the support the strain differs from $\mathsf{E}g(x_0)$ by at most
$C(N^4r+N^6(m+1)r)$.
Indeed $H^4$ controls the spatial derivatives through order two and $\|Ag\|_{H^4}\le CN^6$ controls the time derivative, also after contraction on $E_N$. Since $U_i$ has scale $r^{-2}$ and the space-time Jacobian is $r^4$, replacing the strain by its value at $x_0$ costs $o(e^{-A_0N})$ uniformly. Choose $j$ giving the maximum for $\mathsf{E}g(x_0)$, which has trace zero. We obtain $(v_i,g)\ge(\gamma/2)e^{-A_0N}$.

Use Theorem~1.3 with $F=E_N$ in its $H$ norm, $y_*=-\Pi_NS_v(s_*)v_*$ and $J=S_v(b-s_*)$ into the velocity component. Take all the preceding $v_i$ on each interval multiplied by $M_*=4\gamma^{-1}e^{A_0N}(1+\|v_*\|_H)$. This gives \eqref{eq:sign} strictly. To realize any combination in \eqref{eq:mix} take
$\Phi=\sum_i\sqrt{M_*\lambda_i}\,\Phi_i$.
Disjoint time supports eliminate every mixed product in the stress and in $h_2$. All first-order endpoints are exactly zero. Each unscaled potential gives $L^2$ bounds $Cr^{-2},Cr^{-4},Cr^{-5}$ respectively for $q_1,h_1,h_2$, by counting derivatives and multiplying by the square root $r^2$ of the Jacobian. Summing still costs at most $e^{CN}$. The full second coefficient has the same kind of bound by the linear and bilinear estimates. Thus \eqref{eq:mix} holds with zero error. The strict selection in Theorem~1.3 makes the projection in \eqref{eq:vel} exactly zero.

The state coefficients of orders one and two are taken on the active half, with input $\eps h_1+\eps^2 h_2$ and the earlier scalar preparation in $h_2$. The higher-order errors satisfy \eqref{eq:BX}. This proves \eqref{eq:B}. For $T>1$ one may finish at time one and stay at rest.

\lead{The invisible subspace} We show directly that \(R_T^\perp=H_0\times\{0\}\). This uses the Stokes eigenfield observation underlying \cite{LZ}, with an extra thermal equation here. Take \((p,q)\perp\ran L_T\). In reverse time \(s\) the adjoint has
\[
 P_s=\ee^{-\nu s A}p,\qquad
 \Psi_s=\ee^{-\kappa s D}q+\int_0^s\ee^{-\kappa(s-b)D}(P_b)_3\,db .
\]
Orthogonality is equivalent to \(\Psi_s|_\omega=0\) almost everywhere on \((0,T)\). Indeed the input adjoint is \(\Psi_{T-\cdot}|_\omega\) by linear duality. The scalar equation implies \((P_s)_3=0\) there in distributions, hence in \(L^2(\omega)\) at all such positive times by continuity. The restricted spectral series is real analytic in \(s>0\). At \(s_0>0\) the exponential Taylor series converges in operator norm for \(|s-s_0|<s_0\), since \(\lambda^d\ee^{-\lambda s_0}/d!\le s_0^{-d}\). Hence vanishing propagates along the positive axis by overlapping intervals. Multiply by the exponential of the first distinct eigenvalue times \(\nu s\), let \(s\to\infty\) and repeat after subtracting each vanishing restriction. The tail decays by the next gap. This isolates each eigenspace projection \(p_\mu\), including full multiplicities.

The third component of \(p_\mu\) vanishes globally. Indeed its Stokes pressure is harmonic. Where that component vanishes, the third pressure derivative vanishes, hence does so everywhere by harmonic uniqueness. The component now solves \((\Delta+\mu)w=0\), so \(\ee^{\sqrt\mu y}w(x)\) is harmonic in the extra variable \(y\) and the same uniqueness applies. Thus \(p\in H_0\) and \(\Psi_s=\ee^{-\kappa sD}q\). The identical spectral isolation and harmonic lifting for this scalar yield \(q=0\). The reverse inclusion follows immediately from the displayed adjoint. This proves the assertion.

Since \(S_T\) acts on each invisible pairing by multiplication by \(\ee^{-\nu\mu T}\), Theorem~2.2 gives precisely the claimed alternatives, including the supremum by compactness. For the unit ball take the rotational mode of \cite[Proposition~7]{Jin}. Choose \(\lambda\in(\pi,3\pi/2)\) with \(\sin\lambda=\lambda\cos\lambda\), and take the unit multiple \(W\) of
\[
 F(\lambda|x|)(-x_2,x_1,0),\qquad F(s)=(\sin s-s\cos s)/s^3 .
\]
The signs at the endpoints are opposite for the numerator. The quotient is even analytic at zero and \(F''+4F'/s+F=0\). Thus \(W\) is solenoidal, no slip, horizontal, and \(-\Delta W=\lambda^2 W\). It belongs to \(V\) by radial cutoffs, since it is tangent and vanishes linearly at the wall. Consequently \(\cost_T((aW,0))\asymp\sqrt a\) for every \(T>0\). \hfill\(\square\)

\Needspace{9\baselineskip}
\section{A single localized force in three dimensions}

We compare the heat input of Section~4 with a direct vertical force. Each can generate the same first-order compact velocity loop. To obtain a lower bound at short times we need to estimate the part of the quadratic response that can be produced far from the forcing.

\lead{Two systems and costs}
Let $\Omega$ be smooth, bounded and connected in $\R^3$, $\varnothing\ne\omega\subseteq\Omega$ open. Fix $\nu>0$ and, for the thermal system only, $\kappa>0$. Use $e_3$ after rotation and write $\tilde h=\ind_\omega h$ for the zero extension of one real $L^2((0,T)\times\omega)$ signal. Use
\[
 v_t-\nu\Delta v+(v\cdot\nabla)v+\nabla p=f e_3,\qquad
 \Div v=0,\qquad v|_{\partial\Omega}=0.
\]
In the mechanical case $f=\tilde h$. In the thermal case $f=\theta$ and
\[
 \theta_t-\kappa\Delta\theta+v\cdot\nabla\theta=\tilde h,\qquad
 \theta|_{\partial\Omega}=0 .
\]
Let $H$ be the $L^2$ closure of smooth compactly supported solenoidal fields, $V=H\cap H^1_0$ with gradient norm. Use $X=H$, $Z=V$ in the mechanical case and $X=H\times L^2$, $Z=V\times H^1_0$ with square-sum norms in the thermal case. Write $z$ for the state. The strong path space has norm
\[
 \|z\|_{\E_T}=\|z\|_{C([0,T],Z)}+\|z\|_{L^2(0,T;H^2)}
                  +\|z_t\|_{L^2(0,T;X)}.
\]
Use pressure in $L^2_t H^1_x$ of mean zero for such paths. For energy paths require $C_{\rm w}([0,T],X)\cap L^2(0,T;Z)$, the equations in distributions with distributional pressure, and the energy inequalities for $s=0$ and almost every $s>0$, in each case for every $t\in[s,T]$,
\[
 \tfrac12\|v(t)\|_2^2+\nu\int_s^t\|\nabla v\|_2^2
 \le \tfrac12\|v(s)\|_2^2+\int_s^t(f,v_3).
\]
For thermal actuation require also
\[
 \tfrac12\|\theta(t)\|_2^2+\kappa\int_s^t\|\nabla\theta\|_2^2
 \le \tfrac12\|\theta(s)\|_2^2+\int_s^t(\tilde h,\theta).
\]
Weak continuity gives a bounded $X$ norm (also immediate from the work inequalities and their integrable right sides). The velocity flux is $\Div(v\ot v)$, the scalar flux $\Div(v\theta)$. Traces are imposed almost everywhere in time. Initial and terminal equalities use the indicated representatives and equality in $X$. One whole-interval path ending at zero suffices. Let $\cost^X_T$ denote the infimal control norm on energy paths, $\cost^Z_T$ that on strong paths. For $D=X,Z$ set
\[
 M_D(T,a)=\sup_{\|x\|_D\le a}\cost^D_T(x).
\]

\statement{Theorem 5.1 (control and trajectory norms)}
In either system, for constants depending on the fixed geometry and coefficients, for $0<T\le1$,
\begin{equation}\label{eq:ub}
 M_D(T,a)\le e^{C/T}\sqrt a\qquad (0\le a\le e^{-B/T},\ D=X,Z).
\end{equation}
For $D=Z$ a strong null path can be chosen with $\|h\|_2+\|z\|_{\E_T}\le e^{C/T}\sqrt a$. Increasing $B$ and $C$ is allowed. In the mechanical case, given a tolerance $0<r\le1$ in the control and path norms, a sufficient initial radius is thus $r^2e^{-B'/T}$ with $B'\ge\max(B,2C)$. This gives an explicit admissible radius in \cite[Theorem 1]{CorLis}, up to a constant for equivalent norms. For later times stop at time one and extend by zero.

For the lower bound let $\Omega$ be a ball centered at zero. Assume that a circle of positive radius centered on the $x_3$ axis, in a horizontal plane, is compactly contained in $\Omega\setminus\overline\omega$. This holds in particular for every $\omega\Subset\Omega$. There is one smooth compactly supported velocity $w$, identified with $(w,0)$ in the thermal problem, with $\|w\|_X,\|w\|_Z\le1$, $w\ne0$, such that for some $a_0,T_0,c_0,c_1>0$,
\begin{equation}\label{eq:lb}
 \cost^X_T(aw)\ \ge\ c_0\min(1,e^{c_1/T}\sqrt a)
 \qquad (0<a\le a_0,\ 0<T\le T_0).
\end{equation}
In particular, on this geometry after increasing $B$ and reducing $T_0$,
\begin{equation}\label{eq:sharp}
 e^{c/T}\sqrt a\le M_D(T,a)\le e^{C/T}\sqrt a
 \qquad (0<a\le e^{-B/T},\ 0<T\le T_0,\ D=X,Z).
\end{equation}

\stephead{Step 1. Small solutions}
We use the linear estimates and the weak solution construction of Section~4, omitting the temperature equation in the mechanical case. The linear projected propagator $S_t$ is generated by the diagonal Stokes and Dirichlet heat operators with the bounded coupling $\theta\mapsto P(\theta e_3)$ if present. Here $P$ denotes the Leray projection. The linear estimate in $\E_T$ is $C(\|x\|_Z+\|\text{forcing}\|_{L^2 X})$, uniformly for $T\le1$. The gradient forms and elliptic estimates in Section~4 give this by expanding the squared $L^2$ norm of time derivative plus positive operator on spectral sums, solving the scalar equation first. Projection leaves a pressure gradient in $L^2$, giving the asserted pressure by Poincar\'e. The bilinear transport satisfies the bound $C\|z\|_{\E_T}\|z'\|_{\E_T}$ in $L^2 X$ by $H^2\subset L^\infty$ on the undifferentiated factor.

Iteration in twice the linear bound gives a strong solution when $\|x\|_Z+\|h\|_2\le\delta$ for a fixed $\delta>0$. In particular
\begin{equation}\label{eq:strong}
 \|z\|_{\E_T}\le C(\|x\|_Z+\|h\|_2).
\end{equation}
Subtracting the free and forced linear terms costs $O((\|x\|_Z+\|h\|_2)^2)$. In the bilinear integral replace each argument by the forced linear term from zero. Terms with an initial factor cost $O(\|x\|_Z(\|x\|_Z+\|h\|_2))$ and the remaining error is cubic. This gives \eqref{eq:exp} on $Z$ with $k=2$. The strong solution satisfies the work identities. Weak--strong agreement holds on these data by the relative energy proof of Section~4 following \eqref{eq:diff}. Integrate the two convection differences by parts against the strong fields, pay half the dissipation and $C(1+\|z_{\rm strong}\|_\infty^2)$ times the squared difference. This coefficient is integrable by \eqref{eq:strong}. With the same initial state the difference is zero at every time. Removing all scalar terms gives the mechanical version. This argument applies at zero and at any allowed restart time.

For strong input pieces in the proof of Theorem~1.2 the local smallness conditions ensure summable $\E$ bounds by \eqref{eq:strong}. Summability and the endpoint identities give continuity up to the accumulation time. Derivatives on successive intervals assemble in $L^2 X$ by integration by parts with cancellation of traces. The equations recover the pressure on the whole interval. Equivalently, if the constructed total input and initial norm are small, apply uniqueness on each finite prefix to the global small strong solution.

\stephead{Step 2. Verifying the common test}
Use $\alpha=1,\ \beta=2$, $Y=V$ (or $V\times\{0\}$), with velocity projection $\Pi_N$ onto eigenvalues $\le N^2$ of the unit no-slip Stokes operator $A$. The decomposition is orthogonal also in the gradient norm. The free tail bound follows with exponent $\nu t N^2/2$. Let $b=t/4$, $N\ge1/t$, $\|x\|_Z\le1$. On the first interval of length $b$ evolve freely in the mechanical case, or null the scalar coefficient of degree two in the thermal case by the linear scalar preparation of Section~4. This costs at most $e^{C/t}$ for that input coefficient. Use no first-order input there. The resulting second-order velocity $v_*$ has $H$ norm $\le e^{CN}$.

The construction of Section~4 ending at \emph{One velocity per time interval} gives a real smooth $\Phi$ compactly supported in $(b/8,5b/8)\times O$ with $O\Subset\omega$. On the next interval of length $b$ in local time $s$, set
\[
 U=e_3\Delta\Phi-\nabla\partial_3\Phi,\qquad q=(\partial_s-\nu\Delta)\Delta\Phi .
\]
Then $\Div U=0$ and $(\partial_s-\nu\Delta)U+\nabla((\partial_s-\nu\Delta)\partial_3\Phi)=q e_3$.

The resulting terminal velocity coefficient
\[
 W=e^{-\nu bA}v_*-\int_0^b e^{-\nu(b-s)A} P\Div(U\ot U)(s)\dd s
\]
satisfies $\Pi_N W=0$, while $q,(\partial_s-\kappa\Delta)q,U\cdot\nabla q$ have space-time $L^2$ norm $\le e^{CN}$. The bound for $q$ follows directly by differentiating the potential there. The scalar strain test and the disjoint intervals of Section~4 require only the displayed $H$ bound on $v_*$, with a fixed exponential constant.

Use $h_1=q,h_2=0$ on this interval in the mechanical case. For thermal actuation take $h_1=(\partial_s-\kappa\Delta)q$, $h_2=U\cdot\nabla q$. The first response is exactly $U$ or $(U,q)$ with zero endpoint. The thermal second input cancels the whole degree-two scalar transport. Thus $z_2=W$ or $(W,0)$. Step~1 bounds the $Z$ norm by $e^{CN}$, and the vanishing projection remains zero in the gradient norm. Apply Theorem~1.2 on $Z$ and then \eqref{eq:strong}, increasing $B$ for smallness of the constructed input. For energy data use an unforced energy solution to a good slice $s\in[T/4,T/2]$ with $\|z(s)\|_Z\le C T^{-1/2}\|x\|_X$. Existence and the integrated bound are the Galerkin and work estimates in Section~4, deleting the scalar equation in the mechanical case. The slice can belong to the common full-measure set of allowed restarts. Apply the strong result on $[s,T]$, absorbing the power of $1/T$ and the shorter horizon into the exponential constants. Add the work inequalities across $s$. This proves \eqref{eq:ub}.

\stephead{Step 3. An invisible test}
Choose a small solid torus about the given circle, compact in the patch-free interior and away from the axis. Use $w=g(\rho,x_3)(-x_2,x_1,0)$ with $\rho=(x_1^2+x_2^2)^{1/2}$ and nonzero smooth $g$ supported there. Scale to the sizes in Theorem~5.1. Its divergence vanishes. Let $K$ be a slightly larger closed solid torus with the same separations, containing $\supp w$ in its interior.

Let $\psi(t)=e^{\nu(T-t)\Delta_D}w$ with componentwise Dirichlet heat on the ball. For each orthogonal $R$ fixing $e_3$, $w(Rx)=(\det R)R w(x)$, and the same holds for $\psi$ by uniqueness. Reflection through each meridional plane forces the field there to be normal to that plane. Rotations make it purely azimuthal with coefficient independent of angle. Hence $\psi_3=0$ and $\Div\psi=0$. For positive heat times smoothness follows by powers of the Dirichlet operator and elliptic regularity, so the identities extend to the axis. At zero heat time they hold by construction. Consequently this heat solution is the Stokes solution with constant pressure. Compact smooth data belong to the Dirichlet operator domain, giving a strong backward test up to both endpoints.

For small $T$,
\begin{equation}\label{eq:test}
 (w,\psi(0))\ge\half\|w\|_2^2,\quad
 \sup_t\|\psi(t)\|_2\le\|w\|_2,\quad
 \sup_t\|\psi(t)\|_{L^2(\Omega\setminus K)}\le C e^{-c/T}.
\end{equation}
The first two follow from strong continuity and contraction. For the third choose smooth $d$ zero near $\supp w$ and one off $K$. Test the forward heat solution $u$ with $e^{2\lambda d}u$. The product identity
\[
 \int\nabla u:\nabla(\chi^2 u)=\|\nabla(\chi u)\|_2^2-\|u\nabla\chi\|_2^2
\]
gives $\|e^{\lambda d}u(s)\|_2\le e^{C\lambda^2 s}\|w\|_2$. Choose $\lambda=\delta_1/T$ with $\delta_1>0$ small. No off-diagonal Stokes estimate for arbitrary data is used.

\stephead{Step 4. Removing the initial vorticity}
Write $h_*=\|h\|_2$, $b_*=a+h_*$. When $b_*$ is smaller than a fixed constant, every energy solution from $aw$ agrees with the small strong solution by Step~1. Hence
\[
 \|z\|_{\E_T}\le C b_*,\qquad \sup_t\|v(t)\|_3\le C b_* .
\]
The latter follows from $H^1_0\subset L^6$. Put $\zeta=\curl v$. In the patch-free interior,
\[
 (\partial_t-\nu\Delta)\zeta=\curl(v\times\zeta+\theta e_3).
\]
Omit $\theta$ everywhere for the mechanical input. This follows from $(v\cdot\nabla)v=\nabla(|v|^2/2)-v\times\curl v$. Pressure can transmit velocity instantaneously without being a source in this equation.

For this fixed $v$ let $r$ solve on the entire ball
\[
 (\partial_t-\nu\Delta)r=\curl(v\times r),\qquad
 r|_{\partial\Omega}=0,\qquad r(0)=a\curl w .
\]
This auxiliary field does not impose a boundary condition on $\zeta$. In $C L^2\cap L^2 H^1_0$ with norm $\|r\|_{C L^2}+\|\nabla r\|_{L^2 L^2}$ it satisfies
\begin{equation}\label{eq:aux}
 \|r\|_{C L^2}+\|\nabla r\|_{L^2 L^2}\le C a.
\end{equation}
Indeed the heat equation with force $\curl F$ has this norm bounded by $C(\|r(0)\|_2+\|F\|_{L^2 L^2})$. Testing finite Dirichlet sums gives this by $\int F\cdot\curl r$ and absorption. Approximate the initial data and $F$ in $L^2$ by smooth compact data. For those data use the strong heat solution and pass by the same estimate on differences. The limit has time derivative in $L^2H^{-1}$. Since $\|v\times r\|_{L^2L^2}\le C\sup_t\|v(t)\|_3\|\nabla r\|_{L^2L^2}$, contraction gives \eqref{eq:aux} for sufficiently small $b_*$.

\stephead{Step 5. Local vorticity estimate}
Write $\mathcal W=(\zeta-r,\theta)$, deleting the second entry for mechanical forcing. It starts at zero, has $C L^2$ norm $\le Cb_*$ and belongs to $L^2 H^1$. In the patch-free interior,
\[
 (\partial_t-\nu\Delta)(\zeta-r)=\curl\big(v\times(\zeta-r)+\theta e_3\big),
 \qquad (\partial_t-\kappa\Delta)\theta=-\Div(v\theta).
\]
Choose smooth $0\le\eta,d\le1$ supported in that interior, with $d=1$ on $K$ and $\eta=1$ near $\supp d$. Let $\chi=\eta e^{\lambda d}$, $\lambda>0$. Set
\[
 Y=\|\chi \mathcal W\|_2^2,\quad G=\|\nabla(\chi \mathcal W)\|_2,\quad L=\|\mathcal W\nabla\chi\|_2.
\]
Pair the equations with $\chi^2 \mathcal W$ and integrate by parts. This is legal since $\chi \mathcal W\in L^2 H^1_0$ and its time derivative belongs to $L^2 H^{-1}$ by these equations and the product estimates below. The Hilbert triple differentiation formula applies to $\chi \mathcal W$ up to time zero. No wall term arises. The diffusion identity in Step~3 gives
\[
 \half Y'+c G^2
 \le C L^2+C(\|v\|_3 G+\sqrt{Y})(G+L).
\]
Indeed the weighted products with $v$ are bounded in $L^2$ by $\|v\|_3\|\chi \mathcal W\|_6\le C\|v\|_3 G$, and $\nabla(\chi^2\mathcal W)=\chi\nabla(\chi \mathcal W)+\chi \mathcal W\ot\nabla\chi$ with the tensor order fixed by the derivative. These estimates also give local $L^2$ integrability of the unweighted products by an enlarged cutoff. Absorb terms in $G$ using smallness of $\sup_t\|v\|_3$ and Young's inequality. Since $d=0$ on $\supp\nabla\eta$,
\[
 L^2\le C\lambda^2Y+C\|\mathcal W\|_2^2,\qquad
 Y'\le C(1+\lambda^2)Y+C b_*^2 .
\]
Now $Y(0)=0$. Gronwall and $\chi=e^\lambda$ on $K$ give
\[
 \sup_{t\le T}\|\mathcal W(t)\|_{L^2(K)}
 \le C b_* \sqrt{T}\exp\{-\lambda+C(1+\lambda^2)T\}
 \le C b_* e^{-c/T}
\]
by taking $\lambda=\delta_2/T$ for a fixed sufficiently small $\delta_2>0$. In particular
\begin{equation}\label{eq:vort}
 \sup_t\|\zeta(t)\|_{L^2(K)}\le C(a+e^{-c/T}b_*).
\end{equation}
Separating $r$ before the weighted estimate avoids exponential amplification of the initial vorticity.

\stephead{Step 6. Necessity for the entire admissible class}
For a successful path in the small regime, pair momentum with $\psi$ from Step~3. The pressure and gradient parts vanish by solenoidality and the trace. The vertical force has zero pairing, even when the temperature is distributed throughout the domain. Integration in time gives
\[
 0=a(w,\psi(0))+\int_0^T(v\times\zeta,\psi)\dd t.
\]
By \eqref{eq:test}--\eqref{eq:vort}, splitting the integral on $K$ and its complement,
\[
 a\le C\int_0^T \|v(t)\|_\infty
  \big(a+e^{-c/T}b_*\big)\dd t
 \le C b_*(a+e^{-c/T}b_*).
\]
Here $\sup_t\|\zeta(t)\|_2\le Cb_*$ globally, and $\int\|v\|_\infty\le C\sqrt T\|v\|_{L^2H^2}$. Absorb $C b_* a$ by decreasing the fixed smallness threshold. It follows that $b_*\ge c' e^{c/(2T)}\sqrt a$. For $a\le a_0$ with $\sqrt{a_0}\le c'/2$, subtracting $a$ retains at least half this lower bound on $h_*$. If $b_*$ is above the threshold, $h_*$ is at least half the threshold for small $a_0$. Taking the infimum proves \eqref{eq:lb}. This covers every energy trajectory without any assertion about uniqueness for large data or large controls. Taking $B>2c_1$ in addition to the upper-bound requirements and decreasing $c_1$ to absorb the constant proves \eqref{eq:sharp}.

The lower test \eqref{eq:obstruction} can also be read directly from this proof. Normalize the terminal velocity pairing with $w$ by $(w,\psi(0))$, using a unit rescaling of the initial direction if needed. The linear response has zero pairing. With zero initial data the forced linear solution obeys the estimates of Steps~4--5 with the nonlinear terms removed and $r=0$ in the auxiliary vorticity equation. In particular the forced linear vorticity on $K$ has norm at most $C e^{-c/T}\|h\|_2$ for every input by linearity. The quadratic momentum contribution paired with $w$ is the integral in Step~6 with the linear velocity and its curl, because the scalar second variation acts vertically. It is bounded by $Ce^{-c/T}\|h\|_2^2$ by the same split. This gives \eqref{eq:obstruction} in both norms. The direct estimate in Step~6 also treats amplitudes outside the small exponential range.

\lead{Interpretation of the time-cost question}
For $D=X,Z$ define the local coefficient
\[
 K_D(T)=\limsup_{a\downarrow0}\frac{M_D(T,a)}{\sqrt a}.
\]
We have $K_D(T)\le e^{C/T}$ in every domain considered, and $K_D(T)\ge e^{c/T}$ for the separated circle on the ball at small times. In the latter case $M_D(T,a)/a$ diverges as $a\downarrow0$ at each such fixed time. Thus a formulation with a linear cost per unit norm on arbitrarily small balls would be false in general. The upper bound does not give the cost on any fixed positive radius as $T\downarrow0$. The authors of \cite[p.~20]{CFS} propose an $O(e^{C/T})$ estimate in the discussion of a single control but leave the nonlinear normalization unspecified. We state exactly which upper bound holds and which lower bound matches it.

\statement{Corollary 5.2 (the radius in the local theorem)}
In the mechanical case let $\mathcal R(T,r)$ be the supremum of radii $\rho$ such that every $\|v_0\|_V\le\rho$ admits a null path with control norm and $\|v\|_{L^\infty V}+\|v\|_{L^2H^2}$ both at most $r$, in the strong class defined above. Then in the separated-circle geometry there exist $C,c,T_*,r_*>0$ such that
\[
 r^2 e^{-C/T}\le\mathcal R(T,r)\le r^2 e^{-c/T}
 \qquad (0<T\le T_*,\ 0<r\le r_*).
\]
The left inequality follows from Theorem~5.1 and holds in all the stated geometries. For any positive admissible radius take $a=\min(\rho,a_0)$, so $aw$ is in its ball. If $r\le c_0/2$, \eqref{eq:lb} forces $a\le c_0^{-2}r^2 e^{-2c_1/T}$. For small $T$ this is strictly below $a_0$ uniformly, hence $a=\rho$. Absorb $c_0^{-2}$ into the exponential and take the supremum. The same conclusion holds with the strong class of \cite[Theorem 1]{CorLis}. Its momentum equation gives $v_t\in L^2 H$ by solenoidal projection since $v\cdot\nabla v\in L^2L^2$. Spectral truncation gives $C V$ by the gradient-energy identity on tails, and the equation recovers the pressure gradient in $L^2$. Thus those paths also obey the lower bound.

\lead{Relation to the spectral test}
The admissible values of $p$ in Theorem~1.2 reflect the balance between the cost of matching the retained modes and the decay of the others. The examples in Sections~3 and~5 both have a second-order mechanism and heat decay. In Section~3 the frequency assignment changes that cost. Here it is bounded by an exponential in the frequency cutoff. The distinct lower tests explain why the respective time exponents are sharp under the stated conditions.

\Needspace{9\baselineskip}
\section{A localized example for every order above two}
On \(I=(0,\pi)\) write \(L=\partial_t-\partial_{xx}\) and \(H_t=\ee^{t\partial_{xx}}\) with homogeneous Dirichlet conditions. Let \(\omega\subseteq I\) be any nonempty open set. For each integer \(k\ge3\) consider
\begin{equation}\label{eq:cas}
 Lu=\ind_\omega h,\qquad Lw=u,\qquad Lv=w u^{k-1},\qquad
 X=H_0^1(I)\times H_0^1(I)\times L^2(I).
\end{equation}
There is just one signed input in \(L^2((0,T)\times\omega)\). Use mild solutions with the first two components in the strong heat space of Section~4 and the last in \(C L^2\cap L^2 H^1_0\). The third component has zero linear response to the control.

\statement{Theorem 6.1} This system satisfies the estimate of Theorem~1.2 with \(p=1\) and exponent \(1/k\). For fixed \(T>0\) and \(x=(u_0,w_0,v_0)\ne0\),
\[
 \cost_T(a x)\asymp
 \begin{cases}
 a^{1/k},& v_0\ne0,\\
 a,& v_0=0.
 \end{cases}
\]
For \(x=(0,0,v_0)\) the cost is exactly \(a^{1/k}\cost_T(x)\) for all \(a>0\). From zero, every target \((0,0,H_T v_*)\) is reached at cost \(\cost_T((0,0,-v_*))\), although no \(X\)-ball of terminal states is reachable.

\lead{Proof} The sine-series heat estimates used above and \(H_0^1(I)\subset L^\infty(I)\) show that \(u,w\) are uniquely determined, with strong norms bounded by \(C_T(\|u_0\|_{H^1}+\|w_0\|_{H^1}+\|h\|)\). The third equation has forcing in \(L^2 L^2\), so its unique mild solution exists globally. The integrated scalar equations concatenate by continuity, including at accumulation by the estimates and the assumed summability. The solution is triangular. Its linear part is
\[
 S_t x=(H_t u_0,H_t(w_0+t u_0),H_t v_0).
\]
Besides the linear term in \(h\), the pure input polynomial has just degree \(k\), the forced response in \(v\) from zero data. Mixed terms have at least one initial factor and are bounded by \(C_T(\|x\|^2+\|x\|\|h\|)\) on the unit ball. The constants are bounded for \(T\le1\). The polynomial has a bounded multilinear representation by the product formula. It is weakly sequentially continuous on bounded sets, since the first pair converges strongly in \(L^2L^2\) along weakly converging controls by the spectral tails, and is bounded in \(L^\infty_{t,x}\). The products converge strongly in \(L^2L^2\) by the difference of powers.

\lead{A finite-dimensional inverse} Let \(\Pi_N\) project to the first \(N\) normalized sines and take \(0\le\chi\in C_c^\infty(\omega)\) equal to one on a closed interval \(J\Subset\omega\) of positive length. For \(p_N\) in their span,
\[
 \|p_N\|_2\le\ee^{CN}\|p_N\|_{L^2(J)} .
\]
Indeed \(p_N(x)=\sin x\,P(\cos x)\) for a polynomial of degree at most \(N-1\). Divide \(J\) into \(2N\) equal subintervals. In every other one pick a point \(x_i\) with \(|P(\cos x_i)|\le C\sqrt N\|p_N\|_{L^2(J)}\) by averaging. The nodes in the cosine variable are separated by at least \(c|i-j|/N\), since \(\sin x\) is bounded below on \(J\).

Lagrange interpolation on \([-1,1]\) gives a factor at most
\((2N/c)^{N-1}\sum_{i=1}^N[(i-1)!(N-i)!]^{-1}\le\ee^{CN}\)
by the binomial identity and \(\log n!\ge\int_1^n\log s\,ds\). This proves the bound, also immediate for \(N=1\). Inverting \(\Pi_N\chi\) on this span gives
\[
 R_N=\chi(\Pi_N\chi|_{\ran\Pi_N})^{-1},\qquad
 \Pi_N R_N g=g,\qquad \|R_Ng\|_{C^m}\le\ee^{C_m N}\|g\|_2,
\]
since \(\int\chi |p_N|^2\) controls the squared norm up to \(\ee^{CN}\), and differentiating \(N\) sine modes costs only powers of \(N\).

\lead{The first two components} Apply Theorem~1.2 with \(l=t/2\), \(N\ge t^{-1}\), \(Y=X\), and all three components projected to the first \(N\) sines. The free high part decays by \(C\ee^{-lN^2}\) from the explicit formula. Work in the coefficients of \eqref{eq:formal} with \(\|x\|\le1\). Use
\[
 h_k(s)=R_N H_s\Pi_N[A(s)u_0+B(s)w_0],\qquad
 \int_0^l (A,sA,B,sB)\,ds=(-1,0,0,1).
\]
Two fixed bumps of integral one with disjoint supports in \((1/4,1/2)\) and distinct means, rescaled to the interval of length \(l\), solve these moment equations by a two-by-two inversion, with size \(O(l^{-2})\). The contribution of \(h_k\) to \(w(l)\) uses the kernel \((l-s)H_{l-s}\). Hence both degree-\(k\) low components vanish, with full norms and input norm bounded by \(\ee^{CN}\). In degree \(k\), the product \(w u^{k-1}\) sees only the degree-one fields, independently of this choice of \(h_k\).

\lead{Both signs from one input} Choose smooth real one-periodic pulses \(\Phi_\pm\) of disjoint compact supports inside a period, with
\[
 \int_0^1\Phi_\pm(\Phi_\pm')^{k-1}\,ds=\pm1.
\]
For odd \(k\) take a positive bump and its negative translate, normalized by a positive factor. For even \(k\ge4\) let a nonnegative smooth pulse rise from zero to one over duration \(p_1\) and return over duration \(p_2>p_1\), using the same increasing profile \(G\) in opposite directions, flat at both ends. Its moment is
\[
 (p_1^{2-k}-p_2^{2-k})\int_0^1 G(G')^{k-1}\,ds>0 .
\]
Reversal in time changes its sign. Use short durations, disjoint translates and normalization. The same moment is always zero for \(k=2\).

\lead{Concentration in space and time}
Let $s_*=l/2$. Use $N+1$ consecutive intervals of length $\delta=r^4$ ending at $s_*$, where $r=e^{-D_0N}$ and $D_0$ is sufficiently large. They fit since $N\ge1/t$. For a unit $g$ in the first $N$ sines, the spectral estimate on $J$ gives a point $x_0\in J$ with $|g(x_0)|\ge e^{-A_0N}$, with $A_0$ fixed before $D_0$. Choose a nonnegative smooth bump $\eta$ supported in $(-1,1)$ with $\int\eta^k=1$. On the interval starting at $s_i$ use $\tau=(s-s_i)/\delta$, $y=(x-x_0)/r$, and take
\[
 w_1=A_*\Phi_\pm(\tau)\eta(y),\qquad
 u_1=Lw_1,\qquad h_1=L^2w_1,\qquad A_*^k\delta^{2-k}r=1,\quad A_*>0.
\]
Use one copy of the pulse, extended by zero. All three fields have compact support in the control cylinder. The first two return exactly to zero. We have
\[
 u_1=A_*\delta^{-1}\big(\Phi_\pm'\eta-r^2\Phi_\pm\eta''\big),\qquad
 \|h_1\|_2\le C A_*\delta^{-2}\sqrt{r\delta}\le e^{CN}.
\]
Let $v_i$ be the projection of the isolated output in the third component at $s_*$. Its pairing with $g$ is the time integral of $(w_1 u_1^{k-1},H_{s_*-s}g)$. Scaling to $(\tau,y)$ and using the moment identity gives
\[
 (v_i,g)=\pm g(x_0)+O_k\big(N^{3/2} r+N^{5/2}(N+1)\delta+N^{1/2}r^2\big).
\]
Indeed the uniform bounds on the first $N$ sines for $H_\sigma g$ and its space and time derivatives are $C\sqrt N,C N^{3/2},C N^{5/2}$ by Cauchy--Schwarz. These give the first two errors by replacing the test by $g(x_0)$, and the last by the $r^2$ correction in $u_1$. The normalization of $A_*$ cancels all other factors.

Choose the sign of $g(x_0)$ and $D_0>A_0+1$. For large $N$ the pairing is at least $e^{-A_0N}/2$. In Theorem~1.3 take the space of the first $N$ sines, $y_*=-\Pi_N H_{s_*}v_0$ and the map sending $v$ to $(0,0,H_{l-s_*}v)$. Multiply all isolated outputs by $M_*=4e^{A_0N}$. This gives \eqref{eq:sign} strictly. For \eqref{eq:mix} sum the corresponding $h_1$ with factors $(M_*\lambda_i)^{1/k}$, keep $h_k$ as prescribed and use zero for all intermediate coefficients. Disjoint supports give exact additivity in $w_1 u_1^{k-1}$. The first two components vanish at order one, and the third has no pure input term below order $k$. The uniform polynomial bounds give the full $e^{CN}$ estimate. Thus the selection cancels all three low projections exactly and Theorem~1.3 gives the upper bound.

\lead{Sharpness and targets} If \(v_0\ne0\), the functional on the third component given by \(H_T v_0\ne0\) annihilates all lower pure input terms and detects \(S_Tx\). Apply \eqref{eq:lower}. When \(v_0=0\), first null the linear pair on \([0,T/2]\) at cost \(O_T(a)\). This follows by applying Theorem~1.2 with \(k=1\) to that pair alone, using exactly the two moment equations above. During this stage the first two fields are \(O_T(a)\) in supremum norm, so the third at the midpoint has norm \(O_T(a^k)\). The upper estimate on the remaining half costs \(O_T(a)\). Injectivity of \(S_T\) and the linear bound on the endpoint response give the matching lower bound.

From \(x=(0,0,v_0)\), multiplying the input and the first two fields by \(a^{1/k}\) and the last field by \(a\) is an exact bijection of null trajectories for \(x\) and \(ax\) when \(a>0\). The small-data result therefore gives finite cost and the scaling identity at every amplitude. Subtracting \(H_s v_*\) from \(v(s)\) changes the initial third component by \(-v_*\) without changing the source. This proves equality of the two infima. A minimizing sequence for the pure third-component problem has a weakly convergent subsequence. The linear and degree-\(k\) endpoint terms preserve the constraint by weak continuity, so the infimum is attained. From zero the last component belongs to \(H_0^1\) at every positive terminal time by the strong heat estimate. Thus arbitrary small \(L^2\) terminal targets cannot all be attained. \hfill\(\square\)

The same smoothing distinction holds for \eqref{eq:bs} from rest with sufficiently small inputs. The strong solution on a fixed horizon then has terminal value in \(Z\), and every admissible weak solution agrees with it by \eqref{eq:diff}. This excludes exact reachability of an \(X\)-neighborhood by controls tending to zero.

\lead{Short times away from the input}
Suppose $f\in C_c^\infty(I)$ has norm one in $L^2$ and $d=\operatorname{dist}(\supp f,\omega)>0$. From $(0,0,af)$ the cost satisfies, for every $0<c<d^2/(4k)$ and some $C>0$,
\begin{equation}\label{eq:caslower}
 e^{c/T}a^{1/k}\le\cost_T((0,0,af))\le e^{C/T}a^{1/k}
          \qquad (a>0,\ T\text{ sufficiently small}).
\end{equation}
The upper bound follows from exact homogeneity. Let $\psi(x)=\operatorname{dist}(x,\omega)$. For either sign and $\lambda\ge0$ the heat energy identity with multiplier $e^{\pm2\lambda\psi}$ yields
\[
 \|e^{\pm\lambda\psi}H_s z\|_2\le e^{\lambda^2s}\|e^{\pm\lambda\psi}z\|_2.
\]
Indeed, on completing the square, half the time derivative of the weighted norm squared is at most $\lambda^2$ times that square, because $|\psi'|\le1$ a.e. The Lipschitz weights preserve $H^1_0$, and approximation by finite sine sums gives the estimate on $L^2$ data. Since $\psi=0$ on the actuator, Duhamel's formula gives
\[
 \|e^{\lambda\psi}u(s)\|_2\le\sqrt{s}\,e^{\lambda^2s}\|h\|_2,\qquad
 \|e^{-\lambda\psi}H_{T-s} f\|_2\le e^{\lambda^2(T-s)-\lambda d}.
\]
Pair the last endpoint with $f$. The free contribution is at least $a/2$ for small $T$ by strong continuity. Bound the factors $w u^{k-2}$ in the uniform norm by $C\|h\|_2^{k-1}$ using the linear heat estimates for $T\le1$. The other two factors are controlled by the displayed inequalities, so every successful input with $\lambda=d/(2T)$ satisfies
\[
          a/2\le C T^{3/2} e^{-d^2/(4T)}\|h\|_2^k .
\]
This proves \eqref{eq:caslower}. In this case the scalar test of Theorem~1.3 has no higher-order error on the specified ray.

\Needspace{9\baselineskip}
\section{Two ways to pass from variations to exact endpoints}

The heat cascade of Section~6 already has two costs, according to which component of the initial state is present. For a dissipative equation one may let the uncontrolled tail decay. For a wave or a unitary evolution one can instead seek a bounded inverse on the whole target at once. We give the two arguments in a form that records componentwise powers.

For an admissible path from $x$ to $y$ in time $T$ let $C_T(x,y)$ be the infimum of the input norm, so $\cost_T(x)=C_T(x,0)$. Constants in directional estimates may depend on the fixed nonzero direction, while constants in ball estimates are uniform over that ball.

\lead{Convention} On $\T^d=(\R/2\pi\Z)^d$ use normalized volume, basis $\ee^{i n\cdot x}$, coefficients $\widehat f_n$ against its conjugate, and weight $\langle n\rangle^s=(1+|n|^2)^{s/2}$ in $H^s$. Real series have conjugate symmetry. Complex spaces are real for nonlinear derivatives. Intervals use ordinary length. A localized input is zero almost everywhere off the specified open set. All control spaces use $L^2$ in time. The constructions use no impulses.

\statement{Proposition 7.1 (bounded inversion at one time)} Let $X=\bigoplus_{j=1}^m X_j$ with the maximum norm on a finite sum of Banach spaces. Choose positive integer weights $d_j$. Put
\[
 D_r x=(r^{d_j}x_j)_j,\qquad R(x)=\max_j\|x_j\|^{1/d_j}.
\]
Write $E(x,h)$ for a chosen endpoint, $h$ in a normed input space. Suppose $D_r^{-1}E(D_r x,rh)$ extends to $r=0$ near $(x,h)=(0,h_*)$, continuously there with its Fr\'echet derivative in $h$. Assume the limiting value at $(0,h_*)$ is zero and the input derivative there has a bounded linear right inverse $J$. Then, for small $x,y$,
\[
 C_T(x,y)\le C\max(R(x),R(y)).
\]
Here and below zero is maintained with zero input. Indeed write the scaled endpoint as $F(r,z,h)$. For small $r,z,w$ the map
\[
 b\longmapsto b+w-F(r,z,h_*+Jb)
\]
has derivative of norm at most $1/2$ in a fixed small closed ball of $X$, and its value at zero has norm at most half the radius. Successive iterates are Cauchy by the geometric series, and continuity solves the equation. Take $r=A\max(R(x),R(y))$ with $A$ fixed large and $z=D_r^{-1}x,w=D_r^{-1}y$. If this maximum vanishes use the zero input. Otherwise $r$ is small for small data and the actual norm is at most $Cr$.

An approximate sequence of returns suffices if the residual tends to zero, the right inverses are uniformly bounded and the derivatives vary uniformly little on small balls in the correction variables. Indeed use the same contraction at $r=z=w=0$ to obtain an exact return with derivative still invertible on the correction space, since $\|I-L\|<1$ implies $L^{-1}=\sum_{j\ge0}(I-L)^j$. Only one fixed member of the sequence is then used. Its input norm need not be uniform.

\lead{Lower test} For a given initial ray suppose every sufficiently small successful input of norm $b$ satisfies
\[
 0=a v+e,\qquad v\ne0,\qquad \|e\|\le C(a^2+ab+b^k).
\]
Then $b\ge c a^{1/k}$ by absorption. Costs outside the small ball satisfy the bound after decreasing $c$. We use this test only on a specified component. For weights $1,k$ the pair estimate of Proposition~7.1 is therefore optimal on rays with nonzero second component provided the displayed error bound holds for every successful path on that component, with $v$ the nonzero free second response. A derivative at the chosen return alone gives no such lower bound. On pure first rays the linear lower bound needs only $\|e\|\le C(b+a^2)$ in that component.

\lead{Regularity convention} For fixed points $u=\ell+B(u)$ in the applications, $\ell$ is bounded linear in the data and $B$ is a finite sum of bounded multilinear terms in $u$ and data, all of degree at least two. On twice a sufficiently small common linear bound the map contracts. Its derivative in $u$ has norm below $1/2$ there. Subtraction of two fixed point equations gives Lipschitz dependence. Expansion of the multilinear terms leaves quadratic error after subtracting their first derivative. Inverting $I-B_u$ by the same series proves continuous differentiability. Repeating this argument, using the identity for the difference of two inverses, gives every fixed finite order of differentiation. Taylor remainders and their first derivatives on smaller balls follow by integrating on line segments. These facts also hold on a finite time interval with constants depending on its length.

\statement{Proposition 7.2 (successive corrections)} Suppose that for each $0<t\le1$, $R(x)\le r\le\exp(-D/t)$, one can construct an admissible step of length $t$ satisfying
\begin{equation}\label{p:1}
 \|h\|\le r\exp(F/t),\qquad R(y)\le r\exp(-1/t).
\end{equation}
Assume consecutive steps with summable lengths, norms of controls and initial states, and endpoints tending to zero can be joined at their accumulation time with endpoint zero. Then
\[
 \cost_T(x)\le \exp(C/T) R(x),\qquad R(x)\le\exp(-C/T),\quad 0<T\le1 .
\]
For $q>1$ with $1/(q-1)>D+F+1$ use $t_i=t_0 q^{-i}$, $t_0=(1-q^{-1})T$. Successive radii are bounded by $R(x)\exp(-(q^i-1)/((q-1)t_0))$. They meet every size restriction if $C$ is large. The costs sum to at most $R(x)\exp(C'/T)$ since $q^i-1\ge i(q-1)$. This proves the claim.

Here is the finite frequency test we will use to get \eqref{p:1}. In each component the free flow is a heat flow preserving a spectral cutoff $N$. At the midpoint, arrange a leading coefficient multiplying $r^{d_j}$ with norm at most $\exp(CN)$ and projection below or at $N$ at most $\exp(-cN)$. At the final time this coefficient has evolved freely over the second half. Assume all errors in that component at the final time are bounded by $r^{d_j+1}\exp(CN)$, and the input by $r\exp(CN)$. These tests are for $N\ge 1/t$ sufficiently large and $r\le\exp(-C'N)$. They may include the initial state. When the free tail decays by $\exp(-ctN^2)$, choosing $N=\lceil K/t\rceil$ first, with $K$ large, and then $D$ large gives \eqref{p:1}. Indeed each normalized output is bounded by a constant times
\[
 \exp(-cN)+\exp(CN-ctN^2)+r\exp(CN)\le \exp(-d_j/t)
\]
after enlarging the choices to absorb the constant. In particular the different orders must hold during whatever part of the construction uses them as inputs to later interactions. Controlling their final projections alone would not justify such use.

\Needspace{9\baselineskip}
\section{The wave cascade and the sign of its coupling}

For the cubic wave cascade, Zhang \cite[Theorem 1.2]{Zhang} obtains controllability of smooth compatible data by a return construction. At equal unit speeds the sufficient time in that theorem agrees with our odd-power threshold, and the estimate there already has a cube root in the smooth norms. Here the questions are the least time, the endpoint spaces and the cost for arbitrary integer powers. For even powers the sign of the forcing imposes a stronger coverage requirement on the characteristics.

Let $I=(0,\pi)$, $\omega=(a,b)$ with $0<a<b<\pi$, $\Box=\partial_t^2-\partial_x^2$. Use homogeneous Dirichlet data, $h\in L^2((0,T)\times\omega;\R)$ extended by zero, and an integer $k\ge2$. In the first version consider
\begin{equation}\label{p:2}
 \Box u=h,\qquad \Box v=u^k.
\end{equation}
The $(u,u_t)$ space is $E=H^1_0(I)\times L^2(I)$ and the $(v,v_t)$ space is $E_+=(H^2\cap H^1_0)(I)\times H^1_0(I)$. In the second version use
\begin{equation}\label{p:3}
 \Box u=h,\qquad \Box v=\partial_t(u^k)
\end{equation}
with both spaces equal to $E$. Solutions are continuous in their paired spaces and distributional in the interior, equivalently the Dirichlet energy evolutions. The norms are the usual product norms.

\statement{Theorem 8.1 (the threshold)} All pairs of states in these spaces can be joined if and only if
\begin{equation}\label{p:4}
 \boxed{\qquad T>
 \begin{cases}
 2\max(a,\pi-b),& k\text{ odd},\\
 2\pi-(b-a),& k\text{ even}.
 \end{cases}\qquad}
\end{equation}
Below and at the thresholds even local null controllability fails. Above them $C_T(X,Y)\le C\max(R(X),R(Y))$ with weights $1,k$ on the two pairs, at every size. Along a fixed nonzero initial ray, as its amplitude $\rho\downarrow0$, the null cost is comparable to $\rho^{1/k}$ for nonzero second pair, to $\rho$ otherwise. For \eqref{p:2} with both pairs instead in $E$, above \eqref{p:4} the exact condition is that the desired second endpoint minus its free evolution belong to $E_+$.

\stephead{Step~1. Characteristic coordinates} For a Dirichlet pair $(w,p)$ use the odd periodic extensions and put $f=p+w'$ on the circle. This is an isomorphism from $E$ to mean-free $L^2(\T)$, and from $E_+$ to mean-free $H^1(\T)$. The odd part gives $p$, and the even part integrates from zero to $w$, vanishing again at $\pi$ by the zero mean. The second assertion follows by differentiating, with no jump of the reflected first derivative. Write $r=t+x,s=t-x$ modulo $2\pi$. For a source $Q$ extended oddly in space put
\[
 DQ(r)=\int_0^T Q(t,r-t)\,dt .
\]
The final profile evaluated at $r-T$ is the initial one plus $DQ(r)$, since $(\partial_t-\partial_x)(w_t+w_x)=Q$. For $\partial_t Q$ in place of $Q$ the increment is
\begin{equation}\label{p:5}
 Q(T,r-T)-Q(0,r)+\partial_r DQ(r).
\end{equation}
These identities hold first for smooth waves and then by integration along translations, which are isometries in both norms. Specifically the first formula with variable upper time constructs the unique solution by odd/even splitting. In passing from the interval to the circle, the odd difference of a smooth periodic test vanishes linearly at both walls. Cutting it off on strips of width $\epsilon$ therefore changes the spatial $H^1$ test norm by $O(\sqrt\epsilon)$, also for its time derivatives. This justifies the extension in the weak identity. After translation the distributional transport equation is scalar time integration. Conversely even and odd splitting gives $\partial_t w_x=\partial_x p$ and $\partial_t p=\partial_x w_x+Q$ with the appropriate source. Oddness removes the spatial constant in $w_t-p$. For $h\in L^2$ it gives a continuous energy path bounded by $C_T(\|X_u\|+\|h\|)$. On the interval $\|u\|_\infty\le\sqrt\pi\|u'\|_2$. Thus $u^k$ taken on $I$ and then extended oddly belongs to $C H^1$, and its time derivative belongs to $C L^2$, with bounds by the $k$-th power of that energy bound. Formula \eqref{p:5} follows by differentiating the translated integrand, or by approximation in these norms. In particular \eqref{p:2} adds only $E_+$ to the free motion.

\stephead{Step~2. An inverse from rays} Let $m\ge0$ be smooth and compactly supported in the control cylinder. Assume the images of $\{m>0\}$ under $r,s$, taken together, cover the circle. The operator
\[
 Lf=D\big[m(t,x)(f(r)-f(s))\big]
\]
uses the bracket on $I$ before odd extension. It is an isomorphism on mean-free $L^2$ and on mean-free $H^1$. Indeed, with ordinary circle length,
\[
 (Lf,f)=\int_0^T\!\!\int_I m|f(r)-f(s)|^2\,dx\,dt .
\]
In $(r,s)$ this is a finite periodization with Jacobian $1/2$. Thus $L$ is multiplication by a smooth positive function (the sum of both marginals) minus an integral operator with smooth kernel. The latter is compact on $L^2$ by uniform finite trigonometric approximation and maps $L^2$ to $H^1$ boundedly. A function in the kernel is a.e.\ constant on each projection of each positive rectangle by the displayed identity and absolute integration. These projections cover the connected circle, so local constants agree. For unit mean-free vectors with quadratic form tending to zero, Cauchy--Schwarz for that form gives $Lf\to0$. Compactness and division by the positive multiplier give a norm-convergent subsequence, contradicting the kernel calculation. Self-adjointness then gives closed dense range on the mean-free space. Solving for the multiplication term gives the bounded $H^1$ inverse as well.

The projected open arcs are $(a,T+b)$ and $(-b,T-a)$ modulo $2\pi$. They cover precisely for $T>2\max(a,\pi-b)$. A finite subcover by projections of smaller rectangles yields such an $m$. Hence the first equation has a bounded linear endpoint right inverse by taking $h=m(f(r)-f(s))$. If coverage fails, the sum of the two marginal lengths of the open cylinder is continuous and vanishes somewhere, including at equality. Mean-free unit tests supported on shrinking neighborhoods there have $\|f(r)-f(s)\|_{L^2((0,T)\times\omega)}\to0$. Surjectivity would contradict this, since the bounded operator $h\mapsto Dh$ would have a bounded inverse on the orthogonal complement of its kernel. For completeness, a bounded onto map of Hilbert spaces sends the unit ball onto a set containing a neighborhood of zero. Indeed the closures of the images of integer balls cover the target, and one contains a ball by the nested closed balls proof of Baire (otherwise choose successively smaller closed balls avoiding each closure, with radii tending to zero). Taking differences, scaling and approximating the residual with geometrically decreasing error gives actual surjection of a fixed ball onto the unit ball. Restrict by orthogonal projection. This proves the obstruction for the first equation since its free evolution is invertible.

\stephead{Step~3. Returning the second pair} Look for a real $U$ compactly supported in the cylinder with $D(U^k)=0$ and $\{U\ne0\}$ covering the circle by its two projections. The control $\Box U$ gives a return of both pairs from zero. For a variation
\[
 B=U^{k-1}(f(r)-f(s)),\qquad f\in H^1(\T),\quad \widehat f_0=0,
\]
$\Box B$ is localized in $L^2$, bounded by $C_U\|f\|_{H^1}$ because the free wave factor solves the homogeneous equation. This variation fixes the first endpoint. Its second endpoint derivative is $L$ with $m=k U^{2k-2}$ in \eqref{p:2}, and $\partial_r L$ in \eqref{p:3} by \eqref{p:5}. Both are isomorphisms into the required profile spaces, since $\partial_r$ inverts by the mean-free primitive. First solve for an arbitrary first component by Step~2 and subtract its bounded second effect. This verifies the right inverse hypothesis of Proposition~7.1. A small residual suffices with uniform control of the derivative and the correction, as detailed next. The endpoint map is polynomial and exactly homogeneous under $D_\rho$ and $h\mapsto \rho h$, so the local estimate scales to all sizes.

\lead{Odd powers} Choose a smooth nonnegative $W$ of compact support with the full projection property. Let $q$ be a smooth real $2\pi$-periodic function, $|q|\le1$, $q(t+\pi)=-q(t)$, equal to $\pm1$ except on intervals of total length $\delta$. Take $U=W q(Mt)$ and let the integer $M$ grow. Then $D(U^k)\to0$ in $H^1$ since $q^k$ has a bounded periodic primitive and integration by parts costs $O(1/M)$ on the translated smooth factor and its first spatial derivative. Use $B=W(f(r)-f(s))$ in place of the previous variation. The derivative now differs from Step~2 with $m=kW^k$ by at most $C_W(\delta+1/M)$ in $H^1\to H^1$ before any $\partial_r$. Indeed the spatial $H^1$ norm of the product on each exceptional time is at most $C_W\|f\|_{H^1}$, and no temporal derivative is used. Fix $\delta$ small first. Higher derivatives in these corrections are uniformly bounded by the same spatial product estimate. The approximate-return argument of Proposition~7.1 therefore gives an exact return by a small $B$, with the derivative of the second endpoint still invertible in the correction variables. The corrected loop need only have energy regularity. For \eqref{p:3} both endpoint terms of \eqref{p:5} vanish for these loops.

\lead{Even powers, necessity} Take the first pair zero initially and finally. Finite propagation forward and backward gives $u(t,x)=0$ if either $t$ or $T-t$ is at most $\operatorname{dist}(x,\omega)$. Indeed the zero-data formula on the odd extension integrates the source over the backward triangle with factor $1/2$, obtained by integrating the two characteristic transports. The nearest reflected patch is no closer for $x\in I$. Reverse time for the terminal formula. The continuous representative follows by the energy embedding. Consequently $u(t,x)\ne0$ requires $a<t+x<T+b$. If $T\le2\pi-b+a$, the positive marginal at $r=a$ is zero, and the reflected term gives $D(u^k)(a)\le0$. This value is meaningful in $H^1$. In \eqref{p:2} a null target can require a positive value by choosing the initial second profile $-\epsilon\cos(r-a)$. In \eqref{p:3} take its derivative as initial profile and use \eqref{p:5} and the mean-free primitive. Thus arbitrarily small initial data fail.

\lead{Even powers, sufficiency} It suffices to work on a possibly shorter interior time interval of length $2\pi-\ell$ with $0<\ell<b-a$. On the circle put a directed edge $s\to r$ whenever $s=t-x,r=t+x$ in the open control cylinder. We claim every point can reach every other by finitely many edges. This ensures a nontrivial cycle through each point.

First let $d=b-a\le\pi/2$. Every vertex has incoming and outgoing open sets since $\ell<d$. If some vertex cannot reach all others, the closure $K$ of its forward orbit including itself is a proper closed forward invariant set. Indeed every edge is open in its two endpoints, so the closure is forward invariant, and if dense the orbit hits the incoming set of each vertex. Its complement is backward invariant. For either invariant set $E$ in the corresponding orientation, with positive measure and positive-measure complement, the expansion $E\pm 2(a,b)$ has measure at least $\min(2\pi,|E|+2d)$. To see this, first expand a compact subset by an interval of length $2d$. Each complementary gap of length $g$ shrinks by $\min(g,2d)$ up to endpoints. Approximate the open complement of $K$ from inside by compact sets. The part of this expansion outside $E$ lies in the omitted time arc translated by $\pm(a,b)$, of length at most $\ell+d<2d$. Hence both invariant sets have measure greater than $2\pi-2d$, impossible.

For $d>\pi/2$ write $a=\pi/2-A,\ b=\pi/2+B$, $0<A,B<\pi/2$. Rotate both circle coordinates to center the omitted time arc at zero. Write $J=-\pi/2+[-\ell/2,\ell/2]$. Outside $J\cup(J+\pi)$, the choice $x=\pi/2$ gives both directions of the half turn. Two steps then move locally in both signs by openness. The two open arcs of this complement form one mutually reachable set by connectedness and the half turn. Points of $J+\pi$ have a half-turn edge into $J$.

For $s=-\pi/2+z$ in $J$, choose $x=\pi/2+\delta$ with either
\[
 \delta=\ell/2-z+\epsilon<B,\qquad\text{or}\qquad
 \delta=-\ell/2-z-\epsilon>-A .
\]
At least one choice works for all sufficiently small positive $\epsilon$ since $A+B>\ell$. Use the first for $z\ge0$ and the second for $z<0$ whenever feasible. Time is just outside the omitted arc. The new point is $\pi/2\pm(\ell+2\epsilon)-z$, outside $J+\pi$ for $2\epsilon<(\pi-\ell)/2$. If still in $J$, the new coordinate there is
$z'=\mp(\pi-\ell-2\epsilon)-z$.
For the preferred choice $|z'|-|z|=\pi-\ell-2\epsilon$. If forced to take the first for $z<0$, then $z\ge A-\ell/2>\ell/2-B$, so the gain is at least $\pi-2B-2\epsilon$ by the reverse triangle inequality. The other forced choice gives at least $\pi-2A-2\epsilon$. Using sufficiently small $\epsilon$ at each step ensures a common strictly positive gain until the complement is reached. The reversed edges are obtained by reflection $s\mapsto-s$ since the good time arc is symmetric, and the complement is reflection invariant. This proves the claim.

For each finite cycle take small intervals about its successive vertices and real nonnegative smooth bumps $B_i$ positive inside, each of ordinary integral one. Each successive rectangle supports a single chosen lift to the open cylinder by a local inverse of $(t,x)\mapsto(s,r)$. On that lift put $B_i(s)B_{i+1}(r)$, indices cyclic, and sum the contributions, extended by zero. The two marginals agree by the common Jacobian $1/2$ and normalization. Take finitely many cycles so the positive projections cover the circle, and add all the contributions into $Q$. Thus $DQ=0$. For bumps proportional to $\exp(-1/((x-c)(d'-x)))$ on $(c,d')$, every derivative of any fixed order satisfies $|D^j Q|\le C_{j,\epsilon} Q^{1-\epsilon}$ for $0<\epsilon<1$, by the exponential decay and finiteness of the sum. Consequently $U=Q^{1/k}$ is smooth including at zeros. On the positive set each derivative of order $m$ is bounded by $C Q^{1/k-m\epsilon}$ with $\epsilon$ chosen small. The zero extensions of these derivatives give the derivatives everywhere by the one-dimensional mean value estimate along each coordinate line to the nearest zero. Step~3 applies.

Finally the forcing bound in Step~1 gives $c\rho\le C(\rho+\|h\|)^k$ if the second initial pair is nonzero and scaled by $\rho$, giving the root lower bound. For a pure first pair use its invertible free evolution and the bounded control map. Subtracting the free second solution proves the assertion for two energy spaces in \eqref{p:2}. \hfill$\square$

\Needspace{9\baselineskip}
\section{Observation with a forbidden family of modes}

The next two applications use localized controls with a Fourier constraint. We need an observation estimate that takes the constraint into account. For spatial observation on two-dimensional tori see Burq and Zworski \cite{BZ}. Subtracting a vertical average changes the observation form in the second estimate below.

We give the linear inverses here. The restriction on the source matters even though its support contains an open set. Write $S(t)$ for a unitary Fourier multiplier group with phases $\exp(i\lambda_n t)$, and write $H$ for a closed coordinate subspace. For a bounded nonnegative self-adjoint spatial operator $P$ mapping into $H$, and a smooth nonnegative time cutoff $\alpha$ of compact support positive on an interval, use
\begin{equation}\label{p:6}
 G=\int\alpha(t)S(-t)P S(t)\,dt\quad\text{on }H.
\end{equation}
If $G$ has bounded inverse in the desired norm and $P$ is bounded there, a control in the range of $P$ giving interaction-coordinate increment $w$ is $\alpha(t)P S(t)G^{-1}w$. Time can be translated or the prescribed increment rotated by free evolution. This supplies a bounded linear endpoint right inverse.

\statement{Lemma 9.1 (a line of frequencies)} Suppose the phase on integer indices is a genuine quadratic or cubic polynomial, so each fixed nonzero shift has phase difference tending to infinity in modulus as the index tends to either infinity. Suppose $P_{mn}$ decays faster than every power of $|m-n|$ uniformly, the diagonal tends to a strictly positive constant, and $P$ has no nonzero finite trigonometric polynomial in its kernel on $H$. Here $H$ may omit indices. Then \eqref{p:6} is bounded below in $L^2$. Indeed the off-diagonal is compact. Cut to finitely many differences by summing the supremum along each diagonal, and use integration by parts in time for each fixed difference. Each resulting diagonal shift with coefficients tending to zero is a norm limit of finite rank operators. The full matrix differs from a positive multiple of the identity by a compact operator.

We record the kernel argument for reuse. When $G$ has a positive lower bound on vectors supported outside some finite set, its kernel is finite-dimensional and it is bounded below on the orthogonal complement of that kernel. Otherwise take a sequence of unit vectors in that complement of quadratic forms tending to zero, and take a subsequence convergent on the finite set. The differences of the tails tend to zero by applying the bound to them, using the triangle inequality for the form seminorm. The limit gives a contradiction. The identical argument applied to an orthonormal sequence excludes an infinite kernel. If the observation vanishes on a time interval, every sufficiently small translate of the initial vector lies in the finite-dimensional kernel for a shorter interval (use a cutoff there). These translates span a space of dimension at least the number of distinct occupied eigenvalues. Indeed any finite subset of distinguishable frequencies gives linearly independent exponentials on an interval by differentiating and using the Vandermonde determinant. Finite multiplicity thus gives a trigonometric polynomial. Vanishing observation at an interior time forces this polynomial to be zero. Positivity of the form implies $P S(t)f=0$ there by Cauchy--Schwarz and continuity. This proves the lower bound and hence invertibility.

\statement{Lemma 9.2 (a transverse constraint in two dimensions)} On $\T^2$ use $S(t)=\exp(i t\Delta)$, and exclude exactly the frequencies $(n_1,0)$. In any given open patch take a smaller rectangle, and smooth nonnegative nonzero $\chi(x),\psi(y)$ supported inside its sides. With normalized circle integrals define
\[
 (Pf)(x,y)=\chi(x)\psi(y)
 \left(f(x,y)-\frac{\int\psi(z)f(x,z)\,dz}{\int\psi}\right).
\]
The form is a weighted squared deviation, its range has zero vertical average, and the output is supported in the patch. Its matrix has entries
\[
 \widehat\chi_{m_1-n_1}
 \left(\widehat\psi_{m_2-n_2}-
 \widehat\psi_{m_2}\widehat\psi_{-n_2}/\widehat\psi_0\right).
\]
It has rapid decay in the difference by repeated integration by parts. Any polynomial in $H$ in its kernel is constant in $y$ on a rectangle and hence independent of $y$ globally by trigonometric uniqueness in each variable. This implies it vanishes. We prove \eqref{p:6} invertible for every nonempty time interval.

Consider any sequence of integer centers $c$ escaping to infinity, and translate both matrix indices by $c$. Extract so that for each $d\in\Z^2$, $c\cdot d$ is eventually constant or tends to infinity in modulus, using successive subsequences and a diagonal choice. The subgroup of bounded shifts is either zero or generated by a primitive $p\in\Z^2$. Indeed two independent bounded pairings bound $c$ itself, and division of a bounded shift by an integer preserves boundedness when integral. For any two fixed offsets, the phase difference has the additional term $-2c\cdot d$, where $d=n-m$ for input index $n$ and output index $m$. The time integral therefore tends to zero outside that subgroup. Along it the translated entries have a limit. The allowed offsets stabilize on each fixed finite set.

We claim a common positive lower bound on all limiting forms for finitely supported vectors of allowed offsets.
\begin{itemize}[leftmargin=16pt,itemsep=3pt]
\item If $c_2$ remains bounded, it is eventually fixed. The surviving blocks are vertical lines of offsets with a fixed first component. They reduce, after reindexing, to Lemma~9.1 in $y$ with the zero mode deleted, the above weighted deviation in $y$ times $\widehat\chi_0$, and phase $-n_2^2$. The diagonal tends to $\widehat\chi_0\widehat\psi_0$.
\item Otherwise $|c_2|\to\infty$ and the subtraction term disappears. Isolated diagonal entries equal $\widehat\chi_0\widehat\psi_0\int\alpha$. Along a surviving line with indices $d_0+jp$ one gets the compression of multiplication by $\chi\psi$ to that line and the phase $-|p|^2j^2-2Lj$ up to an irrelevant constant, where $L$ is the eventual integer $(c+d_0)\cdot p$. No nonzero polynomial on that line vanishes on the rectangle. For fixed $p$, reindexing $j$ reduces $L$ modulo $|p|^2$ to finitely many values, so Lemma~9.1 is uniform. For $|p|$ large, the sum over $j\ne0$ of $|\widehat{\chi\psi}_{jp}|$ tends to zero, giving half the diagonal as a common bound. This proves the claim.
\end{itemize}

Let the common bound be $\sigma>0$. For each fixed integer side length $M$, every compression to a translated $M$ by $M$ lattice square sufficiently far out has bound $\sigma/2$. Otherwise extraction on the finite square contradicts the claim. Average the forms of restrictions of a tail vector to all translated squares, dividing the sum by $M^2$. The coefficient at shift $d$ is multiplied by $\prod_{i=1}^2(1-|d_i|/M)_+$. The change in norm tends to zero because the diagonal suprema are summable. The averaged squared norms equal the original squared norm. Choose $M$ first so this change is less than $\sigma/4$, then discard a sufficiently large finite square. Every box meeting the remaining support is far enough out. This gives the required tail bound. Finite spectral multiplicity follows from finiteness of lattice circles. The kernel argument of Lemma~9.1 now proves invertibility in $L^2$.

It also holds in $H^2$. For $Gf=g$ commute with the bounded multiplier $W_R(n)=\min(\langle n\rangle^s,R)$ for $s=1,2$ successively. Differences satisfy
\[
 |W_R(m)-W_R(n)|\le C_s\langle m-n\rangle^s\langle n\rangle^{s-1}.
\]
Summing the rapid matrix diagonals bounds $\|[G,W_R]f\|_2$ by $C\|f\|_{H^{s-1}}$. The $L^2$ inverse bounds $\|W_R f\|_2$ uniformly for $g\in H^s$. Let $R\to\infty$ on finite partial sums. The same argument applies to the one-dimensional observations. Multiplication by the cutoffs and $P$ itself are bounded in $H^2$ by the same diagonal estimates.

\Needspace{9\baselineskip}
\section{Scalar nonlinear Schr\"odinger equations}
\statement{Theorem 10.1 (missing vertical averages)} On $\T^2$ let $\omega$ be any nonempty open patch. Fix $T>0$, $\lambda\in\C\setminus\{0\}$, integers $p>q\ge0$ with $k=p+q\ge2$. Consider
\begin{equation}\label{p:7}
 z_t=i\Delta z+\lambda z^p\overline z^{\,q}+h,\qquad
 h|_{\omega^c}=0,\quad \av_y h=0.
\end{equation}
Use complex $H^2$ states, continuous mild paths and $L^2(0,T;H^2)$ controls. Put $R(z)=\max(\|z-\av_y z\|_{H^2},\|\av_y z\|_{H^2}^{1/k})$. All nearby pairs satisfy the estimate of Proposition~7.1. The null cost on a fixed ray is comparable to $a^{1/k}$ for a nonzero average and to $a$ otherwise. This includes both signs of the cubic Hamiltonian nonlinearity. For the different case $p=q>0$ even local null control fails. In that case the component of the full spatial mean along $\lambda$ is nondecreasing.

\stephead{Step~1. Scaled equation} The Fourier estimate $\|\widehat z\|_{\ell^1}\le C\|z\|_{H^2}$ follows by Cauchy--Schwarz and $\sum_{\Z^2}\langle n\rangle^{-4}<\infty$. The product estimate follows by splitting $\langle m+n\rangle^2\le2(\langle m\rangle^2+\langle n\rangle^2)$ and summing translations of $\ell^2$ vectors against $\ell^1$ coefficients. Thus Duhamel iteration works in $C H^2$ by the regularity argument of Section~7. Any small-data solution remains small by the same bound up to its first exit time. Write the scaled solution as $r u+r^k v$ with $v$ the average coordinate after scaling. With input $rh$, the $u$ equation has nonlinear coefficient $r^{k-1}$ applied to the complementary projection of the monomial in $u+r^{k-1}v$. The $v$ equation has coefficient one multiplying its average. Equivalently solve for the whole state divided by $r$ with the small factor $r^{k-1}$, then obtain $v$ from its integral. This proves the $C^1$ extension on any bounded scaled neighborhood for small $r$. At zero scale $u$ is linear and $v$ is driven by its averaged monomial. The lower bounds follow from the lower test in Section~7 and unitarity, since the nonlinear term is bounded by $C_T(\|z_0\|+\|h\|)^k$ for small data.

\stephead{Step~2. An exact return at zero scale} Take a rectangle in $\omega$. Write $d=p-q>0$. There exists a complex smooth $\phi$ compactly supported in the vertical interval, and a nonzero integer $m$, such that
\[
 \int\phi=0,\qquad \int\phi^p\overline\phi^{\,q}=0,\qquad
 p|A|>q J,\quad
 A=\int \phi^{p-1}\overline\phi^{\,q}\ee^{imy},\quad
 J=\int|\phi|^{k-1}.
\]
Indeed use $L>d$ disjoint translates of an identical nonnegative bump with phases $\theta_j=2\pi j/L$ for $0\le j<L$. Their first and $d$-th phase sums vanish. Choose $m$ large and distinct centers $y_j$ inside the interval with $my_j+(d-1)\theta_j=0$ modulo $2\pi$. On sufficiently narrow bumps $|A|/J$ is arbitrarily close to one. There is no restriction on the fixed cost of constructing this profile.

Take a smooth real nonnegative nonzero $\gamma$ compactly supported in the horizontal interval. Choose a nonnegative nonzero smooth $\rho$ supported in a short open time window around $t_0\in(0,T)$ leaving intervals on both sides. Set
\[
 U=\rho(t)\gamma(x)\phi(y),\qquad h_*=(\partial_t-i\Delta)U .
\]
Then both scaled endpoints from zero vanish. Lemma~9.2 solves any first endpoint. To vary only the second, prepare on the preceding interval an arbitrary free trajectory on the window of the form
\[
 b(t,x,y)=\ee^{imy-im^2(t-t_0)} S_x(t-t_0)f(x),\qquad f\in H^2(\T;\C).
\]
Use Lemma~9.2 again to erase it on the following interval. Both maps are bounded linear with localized mean-free controls. Outside the window the monomial derivative at $U=0$ vanishes.

Remove the free factors from the average endpoint, divide by $\lambda$, and rotate by $\overline A/|A|$. The derivative in $f$ is the real-linear operator
\[
 L f=\int\rho^{k-1} S_x(-s)\gamma^{k-1}
 \big[p|A|\ee^{-im^2s}S_x(s)f+
       C_0\ee^{im^2s}\overline{S_x(s)f}\big]\,dt,\qquad s=t-t_0 ,
\]
where $|C_0|\le qJ$ by the conjugate derivative (zero if $q=0$). Shrink the window so $p|A|\cos(m^2s)-qJ\ge c>0$. Then
\[
 \Re (Lf,f)\ge c\int\rho^{k-1}\int\gamma^{k-1}|S_x(s)f|^2\,dx\,dt
 \ge c'\|f\|_2^2
\]
by Lemma~9.1 for the full line of indices. Thus $L$ is bounded below and its real adjoint is also bounded below by the same form. The range is closed and dense. The inverse preserves $H^2$ by the multiplier argument of Lemma~9.2, since the conjugate term has rapid decay in $m'+n'$ for output and input frequencies $m',n'$ and $W_R$ is even. This verifies the right inverse hypothesis of Proposition~7.1 by first matching the directly forced component and then correcting its second effect. \hfill$\square$

\Needspace{9\baselineskip}
\section{Periodic KdV with spectral restrictions}

Here an interaction that helps on a finite set of lost modes also imposes extra regularity on its output. We use successive averaging as in Babin, Ilyin and Titi \cite{BIT}, keeping the external force in the estimates.

Let $\omega\subset\T$ be any nonempty open set. Consider real zero-mean states in $L^2(\T)$ with $C([0,T];L^2)$ distributional solutions of
\begin{equation}\label{p:8}
 u_t+u_{xxx}+\tfrac12\partial_x(u^2)=h,\qquad
 h|_{\omega^c}=0,\qquad \widehat h_n=0\ \ (n=0\ \text{or}\ |n|\in J).
\end{equation}
The frequency constraints hold almost everywhere in time. Use space-time $L^2$ inputs.

\statement{Theorem 11.1 (finite and infinite exclusions)} For each finite nonempty $J\subset\{1,2,\ldots\}$ and
\begin{equation}\label{p:9}
 T>\pi\sum_{j\in J} j^{-3},
\end{equation}
nearby pairs satisfy Proposition~7.1 with weights one on the permitted modes and two on the excluded pairs. Along a fixed initial ray the null cost is of square-root order if a forbidden coefficient is present, and of linear order otherwise. No optimal time is asserted in \eqref{p:9}. For every infinite $J$ and every $T>0$ there are nonzero rays of arbitrarily small data that cannot be driven to zero, even without the support constraint.

\stephead{Step~1. Endpoint estimates at $L^2$} We give the forced calculation, following the successive averaging idea of Babin, Ilyin and Titi. Use $v_n=\ee^{-in^3 t}\widehat u_n$, $f_n=\ee^{-in^3 t}\widehat h_n$ and omit zero indices at each output and input of a quadratic node. Each coefficient of a continuous $L^2$ solution is absolutely continuous and
\[
 v_n'=f_n+Q_n(v,v),\quad
 Q_n(v,v)=-\frac{in}{2}\sum_{a+b=n}\ee^{-3inabt}v_a v_b.
\]
The convolution sum is absolutely bounded by $\|v\|_2^2$ by Cauchy--Schwarz. A primitive of the coefficient in $Q$ is $\ee^{-3inabt}/(6ab)$, defining $B_t$. Integration gives
\[
 v(t)=v(0)+\int_0^t f+[B_s(v,v)]_0^t-2\int_0^t B_s(f,v)+\int_0^t H_s(v,v,v),
\]
where the last term at first is interpreted coefficientwise. Writing $n=a+b+c,\ x=a+b\ne0,\ y=a+c,\ z=b+c$ gives
\[
 H_n=\frac i6\sum_{a+b+c=n,\ x\ne0}\frac{\ee^{-3itxyz}}{c}v_a v_b v_c .
\]
Indeed $n^3-a^3-b^3-c^3=3xyz$. Terms with $y z=0$ are bounded by $C |v_n|\|v\|_2^2$ by summing the opposite pair. With no truncation the sum there before the factor $i/6$ is $-v_n^2v_{-n}/n$. For $a=-c$ the terms are $v_n v_{-c}v_c/c$ with $c\ne n$, since $x=n-c$ cannot vanish. Their sum equals $-v_n^2 v_{-n}/n$ by pairing opposite signs. The case $b=-c$ gives the same value and their overlap $a=b=n,c=-n$ is subtracted once.

For $xyz\ne0$ use the primitive
\[
 D_n(t;v,v,v)=-\sum\frac{\ee^{-3itxyz}}{18cxyz}v_a v_b v_c .
\]
Replace the time integral of the nonresonant part by $[D_s(v,v,v)]_0^t$ minus the three integrals replacing one factor in turn by $f+Q(v,v)$. We justify these operations including the gain in regularity.

Fix $0\le\sigma<1/2$ and let $w(j)=|j|^{-1+\sigma}$ for $j\ne0$, $w(0)=0$, an $\ell^2$ sequence. $B$ maps two $\ell^2$ inputs to $H^\sigma$ since $\langle a+b\rangle^\sigma\le C_\sigma \langle a\rangle^\sigma\langle b\rangle^\sigma$ and each weighted factor divided by its index belongs to $\ell^1\cap\ell^2$. Consider the derivative at $a$ in $D$, bounding the convolution in $Q_a$ by the product of its two input norms times $|a|/2$. Since $2a=x+y-z$, after including the output weight the three resulting kernels are bounded by constants times
\[
 w(c)w(y)w(z),\quad w(c)w(x)w(z),\quad w(c)w(x)w(y).
\]
Indeed $n=y+z-c$ in the first and $n=x+c$ in the others. For the first two take the $\ell^2_n$ norm of $w(n-b)$ or $w(n-c)$ before summation in $b,c$ and use
$\sum_b |v_b|w(b+c)\le\|v\|_2\|w\|_2$ and $\sum_c |v_c|w(c)\le\|v\|_2\|w\|_2$.
For the third sum first over $b$ with $w(n-b)$ uniformly, then take the $\ell^2_n$ norm on $w(n-c)$ and sum over $c$. Differentiation at $b$ is identical after swapping $a,b$. At $c$ the factor $c$ cancels. Since $2n=x+y+z$, the kernel is at most $C w(x)w(y)w(z)$. The square of its sum with $|v_a v_b|$ is bounded by
\[
 C\left(\sum_{a,b}|v_a v_b|^2w(n-a)^2\right)
 \left(\sum_{a,b}w(a+b)^2w(n-b)^2\right).
\]
The second factor is uniform and the first is summable over $n$. These bounds also cover $D$ itself and insertions of $f$, by $\|f\|_\infty\le\|f\|_{\ell^2}$ for the sequence at a fixed time and $|a|,|b|,|c|\ge1$. The estimates hold with separate inputs in each position.

For an arbitrary solution first integrate finite outer sums for fixed $n$. The first cubic series converges absolutely by $\sum_c |v_c|/|c|<\infty$ and the bounded convolution. The next integration can thus use finite nonresonant triple sums followed by the absolute majorants just proved. They are time integrable with $v\in C\ell^2$ and $f\in L^1\ell^2$. Approximating these inputs by finite Fourier series in the given norms gives continuity of the boundary terms and the integrated expressions. In particular every such solution satisfies
\begin{equation}\label{p:10}
 v(t)-v(0)-\int_0^t f\ \in H^\sigma,\qquad 0<\sigma<1/2 .
\end{equation}
No smallness or uniqueness is needed here. For infinite $J$ choose $j_m\in J$ strictly increasing with $j_m\ge 2^m$, and real conjugate coefficients $1/m$ at $\pm j_m$, zero elsewhere. Their restriction is not in $H^{1/4}$. Formula \eqref{p:10} at $T$ precludes null control on every nonzero multiple.

For small data the twice integrated equation is a fixed point in $C\ell^2$ as in the regularity argument of Section~7. The absolute multilinear estimates with $\sigma=0$ remain valid with every intermediate index cut to modulus at most $N$, retaining the unsimplified resonant bound. The Galerkin ODE exists on the interval by its $L^2$ energy bound (the cubic integral of $u^2 u_x$ vanishes). It satisfies the same transformed equation with the node cutoffs. A first-exit estimate on each prefix places it in the common contraction ball, since the nonlinear terms are quadratic or higher in the data and solution norms. The cut-off fixed point maps converge at every fixed input and path by finite Fourier approximation and the uniform estimates. For finite Fourier inputs all retained expressions agree when $N$ is large. The contraction bound then gives convergence of the fixed points in $C\ell^2$. The limit solves \eqref{p:8} by $L^1$ convergence of squares. Every continuous $L^2$ solution stays in the same ball by the prefix estimate and is that fixed point. The endpoint map has the differentiability required by Proposition~7.1. Its first coefficient is free plus forced Airy evolution. Its quadratic coefficient at each fixed mode is the original Duhamel expression with both factors replaced by this first coefficient, by continuity of each fixed convolution.

\stephead{Step~2. Exact cancellation in the omitted pairs} For $J$ finite write $\Lambda=\{0\}\cup J\cup(-J)$. Take $P f=\chi(f-\Pi^\chi_\Lambda f)$ with $\chi$ a nonzero nonnegative smooth bump in $\omega$ and $\Pi^\chi_\Lambda$ the projection onto the $\Lambda$ exponentials in $L^2(\chi\,dx)$, taking the unique polynomial representative. The finite Gram is positive definite by polynomial uniqueness. The correction after multiplication by $\chi$ has a matrix rapidly decreasing in both indices, by the fixed finite inverse and smoothness. The range satisfies the required constraints. The form on the remaining indices has no nonzero trigonometric polynomial in its kernel. Lemma~9.1 with phases $n^3$ gives exact linear steering there at every positive time.

Take a real smooth nonzero $\phi$ supported inside an arbitrarily short interval of $\omega$ with all $\Lambda$ coefficients zero. Apply $\partial_x\prod_{j\in J}(\partial_x^2+j^2)$ to a nonzero bump. The output cannot vanish identically, since the bump would then be a polynomial in the excluded exponentials. Choose the containing interval short enough that each $\ee^{-ijx}$, $j\in J$, has positive real part after a fixed rotation throughout it. Thus $(\widehat{\phi^2})_j\ne0$.

Take a sum of equal-weight point masses at all subset sums of $\pi/j^3$ for $j\in J$, counting multiplicities. Translate into $(0,T)$ and convolve with a small smooth nonnegative flat bump as in Step~3 of Section~8. By \eqref{p:9} this gives a compactly supported function $g$ whose square root $\rho$ is smooth by the same zero extension argument. Its Fourier integral at each $j^3$ is zero by the factor $1+\ee^{-i\pi}$. The first-order trajectory $U=\rho(t)\phi(x)$ is generated by $h_*=(\partial_t+\partial_x^3)U$. It returns to zero and its second coefficient in every excluded positive mode is
\[
 -\frac{ij}2(\widehat{\phi^2})_j\int_0^T \rho(t)^2\ee^{-ij^3t}\,dt=0
\]
in interaction coordinates. Variations $B=b(t)\phi(x)$ with $b$ real smooth compactly supported where $\rho>0$ preserve the first endpoint. They replace $\rho^2$ by $2\rho b$. The resulting real map onto the omitted pairs is surjective by independence of the distinct sines and cosines on an open interval. Choosing preimages of a basis gives a bounded inverse on that finite-dimensional correction space. Together with Lemma~9.1 this gives the input right inverse of Proposition~7.1. Step~1 implies the scaled extension since no input first variation enters the omitted modes and free Airy evolution preserves the allowed initial subspace. In the omitted projection divide the Taylor formula with integral remainder by the square of the scale. Differentiability through order three gives the required continuity with the first input derivative. The lower tests follow by projecting the linear term and estimating the remaining quadratic error. \hfill$\square$

\Needspace{9\baselineskip}
\section{A fixed-time cost limit without assuming a regular minimizer}
We now give a way to distinguish a formal return calculation from the limiting optimal cost. This argument keeps the same horizon throughout. It also explains the role of the infinitely many missing frequencies in Theorem~11.1.

\stephead{A necessary range test} Let $X=X_1\oplus X_2$ and the input space $\U$ be real separable Hilbert spaces, with weights $1,k$, $k\ge2$. Suppose that on bounded sets of scaled $(x,h)$ every scaled endpoint differs by $o(1)$ in norm, uniformly as $r\downarrow0$, from
\begin{equation}\label{p:23}
 F_0(x,h)=\big(S_1 x_1+Lh,\ S_2 x_2+Q(x_1,h)\big).
\end{equation}
Here $S_j$ and $L$ are bounded linear, $L$ has a bounded linear right inverse and $Q$ is a continuous homogeneous polynomial of degree $k$ on the indicated product. Then a uniform bound $\cost_T((0,y))\le C\|y\|^{1/k}$ near zero requires
\begin{equation}\label{p:24}
 -S_2(\overline B_{X_2})\subset
 \overline{\{Q(0,h):h\in\ker L,\ \|h\|\le C+1\}}
\end{equation}
where the balls on the left have radius one and the closure is in norm. Indeed scale initial $(0,r^k y)$ with $\|y\|\le1$ and take controls with norm at most $r(C+1/2)$. The divided controls $h$ have $Lh=o(1)$. Subtract a bounded right inverse applied to $Lh$ and use the uniform Lipschitz bound for $Q$ on bounded sets. In particular if $S_2$ is invertible on an infinite-dimensional space and that polynomial on the kernel maps bounded sets to relatively compact sets, the upper bound is impossible. An orthonormal sequence cannot have compact closure. This is a fixed-time obstruction and uses no spectral decay.

\statement{Theorem 12.1 (regularization at the limiting cost)} Take $k=2$, $0<\dim X_2<\infty$. Assume the exact scaled endpoints are single-valued on bounded sets for small $r$, satisfy the uniform convergence above, and extend continuously in $(r,x,h)$ at $r=0$ with continuous input derivative there, as in Proposition~7.1. Assume also $Q(x_1,h_j)\to Q(x_1,h)$ in norm for each fixed $x_1$ and bounded $h_j\rightharpoonup h$. Write $K=\ker L$ and $q(h)=Q(0,h)$. We keep the bounded linear right inverse for $L$. The following condition on a finite list of vectors suffices. There are vectors $v_1,\ldots,v_M$ with zero in the interior of their convex hull in $X_2$ such that for every closed finite-codimensional subspace $K'\subset K$,
\begin{equation}\label{p:25}
 v_i\in\overline{q(K')}\qquad(1\le i\le M).
\end{equation}
No uniform bound on the norms used in \eqref{p:25} is needed. For every $x_r\to x,\ y_r\to y$ strongly,
\begin{equation}\label{p:26}
 \boxed{\displaystyle
 \lim_{r\downarrow0}\frac{C_T(D_r x_r,D_r y_r)}r
   =\min\{\|h\|:F_0(x,h)=y\}.}
\end{equation}
The minimum is finite.

To prove this, choose any $h$ satisfying the first equation of \eqref{p:23}. Intersect $K$ with the kernel of the derivative of $Q(x_1,\cdot)$ at $h$. In that subspace choose $w_i$ successively with $q(w_i)$ as close as desired to $v_i$, at each step additionally imposing $B(w_i,w_j)=0$ for the earlier vectors, where $B$ is the symmetric polarization of $q$. All these are finitely many continuous linear restrictions. The new vectors $q(w_i)$ still contain zero inside their convex hull. Indeed the maximum pairing with any unit vector was bounded below by a common positive number, and changes by at most the largest error. The assertion follows by separation from a finite-dimensional compact convex set using a nearest point. Thus
\[
 Q(x_1,h+\textstyle\sum_i t_i w_i)
   =Q(x_1,h)+\sum_i t_i^2 q(w_i)
\]
can match every desired second component. A minimizing sequence of feasible controls has a weakly convergent subsequence by diagonal extraction in an orthonormal basis, bounded by the lower limit of the norms by finite sums. The weak continuity hypotheses preserve the constraint, giving a minimizer. The same extraction on divided near-minimizing true controls proves the lower limit in \eqref{p:26} whenever finite, using uniform convergence on bounded sets and continuity in $x$ uniformly there.

Repeat the construction at a minimizer $h$. Choose all $\alpha_i>0$ with $\sum\alpha_i q(w_i)=0$. For example represent $-\sum q(w_i)$ by nonnegative combinations and add one to each coefficient. Then $h_\delta=h+\delta\sum\sqrt{\alpha_i}w_i$ is feasible and the derivative of the second component at that point in the $w_i$ directions has columns $2\delta\sqrt{\alpha_i}q(w_i)$. These span $X_2$ for every $\delta>0$. Combining with the right inverse of $L$ gives a bounded right inverse for the full derivative. The contraction in Proposition~7.1 centered at $(x,h_\delta,y)$ produces divided controls converging to $h_\delta$ as $r\downarrow0$, since the residual at its center goes to zero. First let $r$ tend to zero and then $\delta$ to zero to get \eqref{p:26}.

\stephead{Application to KdV} Fix a finite nonempty set $J$ as in Theorem~11.1. For $T$ satisfying \eqref{p:9} take the first component to be the permitted modes and the second the missing pairs. In interaction coordinates, \eqref{p:23} follows from Step~1 of Section~11, with the endpoints rotated back by the free group if desired. The quadratic part of the second component uses the linear solution from $x_1$ and $h$. For bounded weakly convergent inputs each fixed coefficient of that linear solution converges uniformly in time by convergence against the integrated kernel at each time and the common $1/2$-H\"older modulus in interaction coordinates. To pass the quadratic integral, integrate once as in Step~1 of Section~11 with $v'=f$ for the linear solution. At every fixed output $n$, terms with $|a|$ or $|b|$ above $M>2|n|$ in $B$ and its two forced integrals have size at most $C_n M^{-2}$ times the squared bound on the linear data and control, since $a+b=n$. The finite remainders converge by the uniform coefficient convergence and weak convergence of $f$. This proves the required weak continuity.

Use $\phi$ of Step~2 of Section~11 and the vector curve in the omitted real pair space, represented by its positive complex entries,
\[
 V(s)_j=-\tfrac{ij}2(\widehat{\phi^2})_j\ee^{-ij^3 s},\qquad j\in J .
\]
The nonnegative weight $g$ in Step~2 of Section~11 has zero integral against $V$ and is positive on an open interval. Composing any nonzero real linear functional on the omitted pairs with $V$ gives a nonzero trigonometric which therefore takes both signs on the positive set of $g$. By compactness of the unit sphere, finitely many points $s_i$ give vectors whose convex hull contains zero in its interior. Every arbitrarily short neighborhood of $s_i$ supports infinitely many independent controls $(\partial_t+\partial_x^3)(b(t)\phi)$, for smooth compactly supported real $b$. They belong to $K$ and their parametrization is injective by linear uniqueness. After finitely many linear restrictions choose a nonzero one and normalize $\int b^2=1$. Its quadratic endpoint in the omitted pairs is $\int b^2 V$, arbitrarily close to $V(s_i)$. This proves \eqref{p:25} and hence \eqref{p:26} for this $J$ at every time satisfying \eqref{p:9}.

In particular, for nonzero initial $x=(x_1,x_2)$ and zero target, if $x_2\ne0$ the limit of $\cost_T(a x)/\sqrt a$ is the minimum in \eqref{p:26} at $((0,x_2),0)$, since the divided first datum tends to zero. If $x_2=0$ the limit of $\cost_T(a x)/a$ uses $((x_1,0),0)$. Both numbers are positive by Theorem~11.1. The formula determines a constrained minimum, without asserting a closed form or uniqueness of its minimizer.

\Needspace{9\baselineskip}
\section{The same missing harmonics with dissipation}
\statement{Theorem 13.1 (antiperiodic forcing)} As in Section~11 use the circle, the real zero-mean $L^2$ state and the quadratic transport of \eqref{p:8}. Use all odd harmonics as inputs, so $h(t,x+\pi)=-h(t,x)$, with the space-time $L^2$ norm and no other support restriction. Take
\[
 u_t=\mathcal A u-\tfrac12\partial_x(u^2)+h,\qquad
 \widehat{\mathcal A u}_n=\lambda_n\widehat u_n .
\]
Here $\lambda_0=0$, $\lambda_{-n}=\overline{\lambda_n}$,
$|\lambda_n|\le C\langle n\rangle^m$ for some finite $m$, and
$\Re\lambda_n\le C-c|n|^\beta$ with $c>0,\ \beta>3/2$. Use continuous $L^2$ mild solutions. This covers viscous Burgers, KdV--Burgers and Kuramoto--Sivashinsky with respective symbols $-\nu n^2$, $in^3-\nu n^2$ and $\alpha n^2-\nu n^4$, $\nu>0$. Write $x=x_o+x_e$ for the odd and even \emph{frequency} components of an initial state. For every $T>0$, sufficiently small data satisfy
\begin{equation}\label{p:20}
 \cost_T(x)\le C_T\max(\|x_o\|_2,\sqrt{\|x_e\|_2}).
\end{equation}
On any fixed nonzero ray the maximum at the scaled data also gives the order from below. For $T\le1$ both $C_T$ and the reciprocal of the admissible radius grow at most polynomially in $1/T$. For pure KdV with this same actuator, \eqref{p:10} gives failure of local null control. For KdV--Burgers the loss of uniformity for specific data is quantified in Step~4.

\stephead{Step~1. The endpoint expansion} Put $S(t)=\exp(t\mathcal A)$. For $0<t\le1$,
\[
 \|S(t)\partial_x F\|_2\le C t^{-3/(2\beta)}\|F\|_1
\]
by summing $n^2\exp(-2ct|n|^\beta)$ over dyadic blocks (below $t^{-1/\beta}$ sum the cubes of the block sizes and above use the exponentially decaying factors). This is integrable in time. Since $L^2$ products are in $L^1$, the bilinear Duhamel map acts continuously on $C L^2$, with output continuous by the integrable bound near zero and multiplier continuity away from zero. On each fixed time horizon small data and inputs give unique small paths by the contraction and first-exit estimates as in Section~7. The quadratic error bound after the linear evolution is uniform for times at most one. A fixed nonzero even coefficient gives $\rho\le C_T(\rho+\|h\|)^2$ on a successful small ray $\rho x$, and a nonzero odd coefficient gives $\rho\le C_T(\|h\|+(\rho+\|h\|)^2)$. It remains to prove the upper estimate.

\stephead{Step~2. A square with an adjustable constant} We first seek the root upper bound in all directions. On a step of length $t\le1$ take data $r^2 x$, $\|x\|_2\le1$. At first order prescribe an antiperiodic loop $b$ with input $(\partial_s-\mathcal A)b$. The second-order input is $\chi'(s)S(s)x_o$, where $\chi(0)=1,\ \chi(t)=0$ is a smooth cutoff varying at scale $t$. This cancels the odd free component exactly. For the even component define two real $\pi$-periodic functions on $t/4<s<3t/4$,
\[
 F_\pm(s,y)=\partial_y^{-1}S(s)x_e\ \pm K\,S(s)\cos(2y).
\]
The primitive has zero mean. Every fixed number of space and time derivatives of the first term is bounded by a power of $1/t$ by the multiplier hypotheses. The second harmonic is a rotated cosine with amplitude at least $c_0 K$ on this window. Choose $K=C_0 t^{-p_0}$ so large that after division by its amplitude and a rotation the perturbation is less than $1/10$ in spatial $C^2$. On the circle of length $\pi$ each $F_\pm$ has one nondegenerate maximum and one nondegenerate minimum. Indeed outside arcs of radius $\pi/8$ about the two unperturbed critical points the derivative has fixed nonzero sign on each component, and inside each arc the second derivative has fixed sign bounded away from zero in normalized units.

Let $m_\pm(s)=\min_y F_\pm(s,y)$. There is a smooth real antiperiodic square root $b_\pm$ of $F_\pm-m_\pm$. Lift the unique minimizer $y_*(s)$ continuously to the line using the rotating minimum arc. Differentiating the critical point equation gives bounds by powers of $1/t$ for every fixed derivative, by the second derivative bound (ordinary difference quotients give the first derivative). Near this point use the signed root
\[
 (y-y_*)\left(\int_0^1(1-\theta)\partial_y^2 F_\pm(s,y_*+\theta(y-y_*))\,d\theta\right)^{1/2}.
\]
Continue positively to the next minimum and change sign at each translate. The local formula makes the extensions smooth. Outside fixed small neighborhoods the normalized difference is bounded below by a positive constant by the curvature and monotonicity just proved. Thus every fixed derivative of the roots costs at most a power of $1/t$.

Take two smooth real pulses $g_\pm$ supported in disjoint fixed fractions of the window, each with $\int g_\pm^2=1/2$, obtained by rescaling fixed pulses. Use $b=\sqrt2(g_+ b_+ +g_- b_-)$ extended by zero. Its source is bounded in $L^2$ by $C t^{-P}$ for some $P$, since the generator has polynomial growth. Now
\[
 \int_0^t S(t-s)\partial_y(b^2/2)(s)\,ds
 =\sum_\pm \left(\int g_\pm^2\right) S(t)(x_e\pm K\partial_y\cos(2y))=S(t)x_e .
\]
The derivative removes the moving constants and the two artificial harmonics cancel. This is simultaneous cancellation of the entire second-order endpoint.

\stephead{Step~3. Iteration} For the sum of the first input times $r$ and the second times $r^2$, expansion of the mild equation using Step~1 gives endpoint norm at most $C t^{-P}r^3$ and input at most $C t^{-P} r$ whenever $r\le c t^{P}$, enlarging $P$ if needed. Indeed the difference from $r b$ is $O(t^{-P'} r^2)$ by subtracting the linear response, and the bilinear difference gives the extra factor $r$. Use lengths $t_j=T2^{-j-1}$ and radii $r_j=r2^{-Lj}$, $L>P+1$. If $r\le c' T^P$ with $c'$ small enough, $C t_j^{-P} r_j^3\le r_{j+1}^2$ and the restrictions hold at every step. The controls sum in norm to at most $C' T^{-P} r$. The paths tend uniformly to zero on the final pieces by Step~1. The mild formula extends by continuity to the accumulation time using the integrable kernel. This proves the root bound. First removing $x_o$ alone on a half interval by $\chi' S(\cdot)x_o$ leaves a linear residual bounded by $C\|x_e\|$ and a nonlinear error at most $C_T\|x\|^2$ by Step~1 with polynomial constants. Apply the root bound on the rest to obtain \eqref{p:20}. For longer times finish early. \hfill$\square$

\stephead{Step~4. Loss of uniformity at zero viscosity} For KdV--Burgers write $\cost_T^\nu$ for the cost with just the odd frequencies permitted. For fixed $T>0$, $0<\sigma<1/2$ and $0<\nu\le1$ any successful input satisfies
\begin{equation}\label{p:21}
 \rho\left(\sum_{n\ {\rm even}}\langle n\rangle^{2\sigma}
    \ee^{-2\nu n^2T}|\widehat x_n|^2\right)^{1/2}
 \le C_{T,\sigma}(M^2+M^4),
 \quad M=\rho\|x\|_2+\|h\|_{L^2},\quad u(0)=\rho x .
\end{equation}
Consequently if $x_e\notin H^\sigma$, the cost diverges as $\nu\downarrow0$ at any fixed $\rho>0$. Also $\cost_T^\nu(\rho x)/\sqrt\rho\to\infty$ along every joint limit $\nu,\rho\downarrow0$. In the latter case a bounded subsequence of the ratios would give $M=O(\sqrt\rho)$ for near minimizers, contradicting divergence of the weighted sum. The statements allow infinite cost. Estimate \eqref{p:20} for each positive viscosity guarantees finiteness on a possibly shrinking neighborhood.

For the proof use $\lambda_n=in^3-\nu n^2$. Energy gives $\sup_t\|u(t)\|_2\le \rho\|x\|_2+\sqrt T\|h\|_{L^2}$. To justify it, Fourier truncations obey it by integration against the truncated state, taking a regularized norm $(\|u\|_2^2+\delta)^{1/2}$ and sending $\delta$ to zero. For fixed $\nu>0$, Step~1 gives a contraction factor bounded by a constant times $\nu^{-3/4}t^{1/4}$ times the ball radius for small steps. This works uniformly in truncation. Each truncated map converges at a fixed path by uniform convergence of projections on compact sets of $L^2$ and the bilinear bound. Thus the fixed points converge in $C L^2$ step by step, choosing length from the energy bound. Every continuous mild solution agrees by the same local difference estimate. Only the energy bound is used uniformly in viscosity.

Carry out Step~1 of Section~11 directly on the physical coefficients $u_n$ with the heat and Airy factors left in the integrating factor. With $Q^0_n=-in\sum_{a+b=n}u_a u_b/2$, the multiplier of the quadratic correction is
\[
 \mathcal B_{ab}^\nu
 =\frac{-in}{2(\lambda_a+\lambda_b-\lambda_n)}
 =\frac{-in}{2ab(2\nu-3in)}.
\]
Applying $\partial_t-\lambda_n$ to the quadratic expression gives $Q^0_n$ plus the two insertions of $h+Q^0$. In the equation for $u-\mathcal B^\nu(u,u)$ the cubic term from $-2\mathcal B^\nu(Q^0,u)$ therefore has coefficient $n/[2(2\nu-3in)c]$ for $a+b+c=n$, $a+b\ne0$. The factor multiplying $1/c$ depends only on the output, so the same resonant cancellation holds. For $xyz\ne0$ in the notation of Step~1 of Section~11 divide this coefficient by
\[
 \lambda_a+\lambda_b+\lambda_c-\lambda_n=2\nu(ab+ac+bc)-3i xyz .
\]
Its modulus in the denominator is at least $3|xyz|$. Subtract the resulting cubic correction as well, leaving its three insertions of $h+Q^0$, the resonant term and the forced quadratic terms. This is coefficientwise integration by parts with the contractive multiplier $\ee^{\lambda_n(T-t)}$. Finite partial sums and the absolute estimates of Step~1 of Section~11 justify the passage exactly as there. In particular the two boundary corrections and the integrated residual other than $h$ have combined $H^\sigma$ norm at most $C_{T,\sigma}(M^2+M^3+M^4)$, uniformly in $\nu$. No even linear forcing survives. This proves \eqref{p:21}.

There is a stronger statement for the iterated limit. For fixed $\nu>0$,
\begin{equation}\label{p:22}
 \liminf_{\rho\downarrow0}
 \frac{\cost_T^\nu(\rho x)}{\sqrt{\rho}}
 \ \ge\ c_T\left\|\exp(\nu T\partial_x^2)x_e\right\|_{H^1}^{1/2},
\end{equation}
with $c_T$ independent of $\nu$. Indeed the quadratic boundary and forced quadratic terms have $H^1$ norm at most $C_T M^2$ since $|n|/|ab|\le 1/|a|+1/|b|$ and convolution of $\ell^1$ and $\ell^2$ maps into $\ell^2$. All cubic and quartic terms divided by $\rho$ tend to zero in $L^2$ on a sequence with bounded normalized cost. Pass first on each finite projection after division by $\rho$, then take increasing cutoffs. This yields \eqref{p:22} including the case of zero or infinite lower limit.

For example take $\widehat x_{\pm 2^j}=1/j$ for $j\ge1$, all other coefficients zero. Use $2^j$ between $\nu^{-1/2}/2$ and $\nu^{-1/2}$ as $\nu\downarrow0$. At fixed $\rho>0$, \eqref{p:21} implies a lower bound of order $\rho^{1/4}\nu^{-\sigma/8}(1+|\log\nu|)^{-1/4}$ for sufficiently small $\nu$ depending on $\rho$. The right-hand side of \eqref{p:22} grows at least as fast as $c_T\nu^{-1/4}(1+|\log\nu|)^{-1/2}$. The two bounds concern different limit orders.

\Needspace{9\baselineskip}
\section{Three orders in a single magnetic control problem}

For approximate steering with degenerate magnetic forces see De Nitti, Rissel and Xu \cite{DRX}. We consider local null control and a class of spatial differential operators. A single input can act on some magnetic modes at first order, on velocity at second order and on other magnetic modes at third order. We construct the two nonlinear interactions on the same short time interval.

We work on $\T^3$. Let $H$ denote real mean-free solenoidal $L^2$ fields, $P$ the orthogonal projection onto $H$ (at $n\ne0$ project onto $n^\perp$), $V=H\cap H^1$. All vector spaces for the fields are real. Use $(u\otimes v)_{ij}=u_i v_j$ and row divergence. The viscous resistive equations are
\begin{align}
 \partial_t u-\nu\Delta u&=P\Div(B\otimes B-u\otimes u),\notag\\
 \partial_t B-\eta\Delta B&=\curl(u\times B)+h . \label{p:11}
\end{align}
Here $\nu,\eta>0$ are independent. There is no mechanical input. Fix a nonempty open patch $\omega$. We specify the allowable magnetic forces by their directions.

\lead{Magnetic actuators} Let $D(\partial)$ be a nonzero homogeneous $3$ by $m$ matrix differential operator of degree $d\ge1$ with integer coefficients, with real polynomial symbol $D(\xi)$ satisfying $\xi^\top D(\xi)=0$. The Fourier multiplier is $i^d D(n)$. Assume that for finitely many nonzero $\xi_j$ there are $b_j\in\ran D(\xi_j)$ such that
\begin{equation}\label{p:12}
 \{b_j\otimes b_j\}_j\text{ spans }\operatorname{Sym}_3,\qquad
 \sum_j b_j\otimes b_j=c I,\quad c>0.
\end{equation}
Let $S\subset H$ impose $\widehat B(n)\in\ran_\C D(n)$ at every $n\ne0$, and $R=S^\perp$ in $H$. Write $P_S,P_R$ for the corresponding orthogonal projections. Use any closed linear force space $U$ between the $L^2$ closure of $D C_c^\infty(\omega;\R^m)$ and the fields in $S$ supported a.e.\ in $\omega$. Use the $L^2(0,T;U)$ norm inherited from spatial $L^2$.

Admissible paths are pairs in $(C_{\rm w}([0,T];H)\cap L^\infty H\cap L^2 V)^2$ solving \eqref{p:11} distributionally with their indicated initial data. For $s=0$ and a.e.\ $s\in(0,T)$ require for every $s\le t\le T$
\[
 \tfrac12\|(u,B)(t)\|_2^2+
 \int_s^t(\nu\|\nabla u\|_2^2+\eta\|\nabla B\|_2^2)\,dr
 \le \tfrac12\|(u,B)(s)\|_2^2+\int_s^t(h,B)\,dr .
\]
Use these weakly continuous representatives for every time comparison, requiring at least one admissible path for the chosen control. The zero target concerns both fields in $H$. The pressure in the unprojected velocity equation is recovered on nonzero frequencies by the complementary gradient multiplier, since the spatial mean of each divergence is zero.

\statement{Theorem 14.1 (optimal directional costs)} For every $T>0$ there exists $C_T<\infty$ such that all sufficiently small energy data satisfy
\begin{equation}\label{p:13}
 \cost_T(u_0,B_0)\le C_T\max\{\|P_S B_0\|_2,\ \|u_0\|_2^{1/2},\
                                           \|P_R B_0\|_2^{1/3}\}.
\end{equation}
For each fixed nonzero pair, as $a\downarrow0$,
\[
 \cost_T(a u_0,a B_0)\asymp \max\{a\|P_S B_0\|_2,\sqrt{a\|u_0\|_2},(a\|P_R B_0\|_2)^{1/3}\}.
\]
The lower bound constant is directional. These estimates also hold if one prescribes $h=D\phi$ with potential cost $\|\phi\|_{L^2(0,T;H^d_0(\omega))}$, using the closure of smooth compactly supported potentials in the ambient periodic $H^d$ norm. This is a separate input convention.

Examples are $D=\curl$, $D=\partial_1\curl$ and
\[
 D\phi=e_3\Delta\phi-\nabla\partial_3\phi .
\]
For curl, $R=0$. For the second choice $R$ consists of all modes with $n_1=0$ and all three orders occur. For the third, a single scalar potential, omit all vertical frequencies and keep the line spanned by $|n|^2 e_3-n n_3$ elsewhere. Both $S$ and $R$ are infinite-dimensional. To check \eqref{p:12} take $e_i$ and $(e_i\pm e_j)/\sqrt2$ for $i<j$. Their squares sum to $3I$ and span by subtraction. Rotate so none is horizontal, vertical or parallel to $e_1$ (choose a generic orthonormal frame, avoiding finitely many forbidden circles and points). Each vector $b$ then belongs to $\xi^\perp$ for a suitable $\xi$ with $\xi_1\ne0$. For the last symbol take $\xi=e_3-b_3 b$, giving $|\xi|^2 e_3-\xi_3\xi=b_3|\xi|^2 b$. These are real directions for local phases. No lattice condition on them is required.

\subsection*{Step~1. Energy and strong estimates}
Write $S_\alpha(t)=\exp(\alpha t\Delta)$. On any fixed bounded time range let
\[
 \|z\|_{\E}=\|z\|_{C V}+\|z\|_{L^2 H^2}+\|\partial_t z\|_{L^2 H},
 \qquad
 \|z\|_{\mathcal W}=\|z\|_{L^\infty H}+\|z\|_{L^2 V}.
\]
For pairs sum the norms. We have $\|S_\alpha(t)\|_{H\to V}\le C t^{-1/2}$ and $\|S_\alpha(t)P\Div\|_{L^2\to H}\le Ct^{-1/2}$, likewise for curl. A gap $t\ge\tau>0$ gives bounds from $L^1$ to $H^j$ for any fixed spatial and temporal derivatives by the bounded Fourier coefficients and the summable Gaussian. The constants grow at most polynomially in $1/\tau$ by summing lattice shells. Expanding $\int |z_n'+\alpha |n|^2 z_n|^2$ and integrating the cross term up to each time bounds the $\E$ norm of the heat solution by $C(\|z(0)\|_V+\|f\|_{L^2 H})$. Passing finite sums to the limit follows by the same estimate on tails. For $z,w$ in $\E$, each transport term is bounded in $L^2 H$ after projection by $C\|z\|_\E\|w\|_\E$, using $H^2\subset L^\infty$ by Fourier Cauchy--Schwarz. The induction identity is $\curl(u\times B)=(B\cdot\nabla)u-(u\cdot\nabla)B$. The regularity argument of Section~7 gives a strong solution in a ball of radius $C(\|z(0)\|_V+\|h\|)$ when this size is small. Integration by parts gives energy equality, as the two magnetic stretching terms cancel.

Every admissible path satisfies
\begin{equation}\label{p:14}
 \|z\|_{\mathcal W}\le C_T(\|z(0)\|_2+\|h\|),\qquad z=(u,B),
\end{equation}
by absorption against the resistive dissipation and the mean-free inequality. For existence, Galerkin projection at $|n|\le N$ gives both the energy identity and the same bound. Each fixed Fourier coefficient has a uniform modulus of continuity from the flux bound $\|z\otimes z\|_{L^\infty L^1}$ and Cauchy--Schwarz on the input. Extract convergent subsequences on a countable dense time set and use the modulus to obtain uniform convergence of each coefficient. Fatou on finite sums gives weak continuity and the bounds. Integrated squared tails are $O(N^{-2})$ beyond frequency $N$ by the gradient estimate. Hence convergence is strong in space-time $L^2$ and after extraction strong at a.e.\ initial slice (choose summable squared errors). Products converge in $L^1$, yielding the equations by finite tests and smooth Fourier approximation. Pass the inequality from zero and each such slice to every later time by lower bounds on finite sums and convergence of work. At joins one adds the inequalities. For summable control norms, initial norms and lengths, \eqref{p:14} bounds the path on each piece by a summable sequence. The concatenation ends strongly at zero, satisfies the inequality by taking limits, and satisfies the equations by telescoping the coefficient identities. This verifies the joining property in Proposition~7.2.

For later lower bounds, one also has
\begin{equation}\label{p:15}
 \|u\|_{L^1(0,T;L^2)}\le C_T\big(\|u_0\|_2+\|z\|_{\mathcal W}^2\big).
\end{equation}
Indeed $H^1(\T^3)\subset L^4$. To see it, the block $2^j\le |n|<2^{j+1}$ has supremum bounded by $C2^{3j/2}$ times its $L^2$ norm by counting. Its $L^4$ norm is bounded by $C2^{3j/4}$ times that norm by interpolation, summable by Cauchy--Schwarz with the gradient weight. The velocity flux is thus in $L^1 L^2$. Solve each coefficient by variation of constants, sum using the integrable divergence kernel and integrate in time to get \eqref{p:15}. These arguments require no uniqueness for rough paths.

\subsection*{Step~2. Right inverses on finite Fourier spaces}
Fix nested balls compactly inside one coordinate chart in $\omega$ and a smooth cutoff $0\le\chi\le1$ supported in the second and one in the first. Write $\Pi_N$ for the projection to solenoidal modes $0<|n|\le N$. For a trigonometric polynomial of degrees at most $N$ in each variable,
\[
 \|p\|_2\le \ee^{CN}\|p\|_{L^2(\{\chi=1\})}.
\]
Indeed in a fixed subinterval of length less than $\pi$ divide into $2N+1$ equal cells. In each middle third choose a point with value at most $C\sqrt N$ times the local $L^2$ norm on the interval. After multiplying by $\ee^{iNx}$ interpolate the polynomial of degree $2N$ at the corresponding unit complex numbers. Denominators at node $j$, numbered from zero, are at least $(c/N)^{2N} j!(2N-j)!\ge\exp(-CN)$ by chord separation and $\sum_{m=1}^N\log m\ge\int_1^N\log s\,ds$. Numerators are at most $2^{2N}$. Iterate in a box in the ball and sum components.

Use $L=\curl$, $L M=P\Div M$ on symmetric matrices, or $L=D$. Output projection is $\Pi_N$ for the first two, $\Pi_N P_S$ for $D$. In each projected space the map $y\mapsto\Pi_N L(\chi L^* y)$ has quadratic form $\int\chi|L^* y|^2$ and maps into the intended space. The adjoints on solenoidal tests are curl, $-\operatorname{sym}\nabla$ (with the factor $1/2$), and the formal differential adjoint. At frequency $n\ne0$ the first two have lengths $|n||y_n|$ and $|n||y_n|/\sqrt2$. For $D(n)$ the smallest nonzero singular value is at least $cN^{-C}$ on this cutoff. Indeed a nonzero maximal rank minor has integer modulus at least one, bounded above by the product of the nonzero singular values by orthogonal factorization, and every singular value is $O(N^d)$. At rank zero there is no coordinate to control. Thus the restriction estimate applied to $L^*y$ gives inverse norm $\le\exp(CN)$. Applying $\chi L^*$ to the inverse defines a compactly supported smooth right inverse $\mathcal R_L$ of the projected action, with each fixed $C^j$ norm bounded by $\exp(C_j N)$ by Fourier counting.

On an interval of length $l\le1$ with $N\ge1/l$, any unit-bounded initial field $x$ in the respective sector has its low free endpoint exactly canceled by the source $L A(s)$, where
\begin{equation}\label{p:16}
 A(s)=\mathcal R_L\left[-l^{-1}\beta(s/l) S_\alpha(s)\Pi_N x\right],
 \qquad \int_0^1\beta=1.
\end{equation}
Choose $\beta$ smooth compactly supported in any desired fixed subinterval of $(0,1)$. This follows by commutation of the projection and heat flow. The same exponential bounds apply to any fixed finite number of time derivatives by the cutoff and $1/l\le N$. For $L=D$ the linear heat equation on $S$ therefore has an exact null control $D\phi$ of potential norm at most $\exp(C/t)\|x\|_2$ in any $0<t\le1$. Indeed apply \eqref{p:16} on the first half, use tail decay on the second and Proposition~7.2 with weight one, then scale by linearity. Here and below use $N\ge2/t$ if $l=t/2$. The full state at the midpoint is bounded by $\exp(CN)$ for unit data by heat contraction and the forcing bound from \eqref{p:16}. For $x\in V$ the same control yields a strong linear path by Step~1.

\subsection*{Step~3. Prescribing two interactions on the same interval}
Take $0<t\le1$, $l=t/2$, $N\ge2/t$, and $\|u_*\|_V,\|B_*\|_V\le1$. In this construction $C$ in $\exp(CN)$ may increase from line to line. All chosen oscillations have smooth compact amplitudes inside the coordinate chart. We seek a magnetic first variation $b$ compactly supported in $(0,l)\times\omega$ in the form $D\varphi$. Its heat source is $D(\partial_s-\eta\Delta)\varphi$. Define
\begin{equation}\label{p:17}
 \begin{aligned}
 U(s)&=S_\nu(s)u_*+\int_0^s S_\nu(s-\sigma)P\Div(b\otimes b)(\sigma)\,d\sigma,\\
 Z(s)&=S_\eta(s)B_*+\int_0^s S_\eta(s-\sigma)\curl(U\times b)(\sigma)\,d\sigma .
 \end{aligned}
\end{equation}
We will obtain
\begin{equation}\label{p:18}
 \|\Pi_N U(l)\|_V+\|\Pi_N Z(l)\|_V\le \ee^{-N},
 \qquad
 \|b\|_\E+\|U\|_\E+\|Z\|_\E+
 \|(\partial_s-\eta\Delta)\varphi\|_{L^2 H^d}\le\ee^{CN}.
\end{equation}
In \eqref{p:17} the velocity is of degree two and the magnetic response of degree three. The crucial requirement is precision of $U$ while $b$ acts.

Use \eqref{p:16} first with $L=\curl,\alpha=\eta,x=B_*$ and support in $l(1/8,1/3)$ to obtain a vector $A$. Use it also with the symmetric divergence, $\alpha=\nu,x=u_*$ and support in $l(1/2,3/4)$ to obtain $M_c$. Denote the zero-initial velocity it generates by $U_c$. Thus $U_c$ is zero on the earlier support. All operations until the last half-interval are auxiliary.

\lead{Slow phases} Choose three independent real $\zeta_j$ with $D(\zeta_j)\ne0$, possible since the complement of the zero set of a nonzero polynomial contains a ball. Pick $e_j'=D(\zeta_j)c_j\ne0$ and $d_j'=e_j'\times\zeta_j/|e_j'|^2$, so $d_j'\times e_j'=\zeta_j$. Choose $w_j$ such that $|\zeta_j|^2\zeta_j\times w_j=d_j'$. Write $A=\sum A_j\zeta_j$. Let $\alpha_0$ be a smooth cutoff equal to one on the support of $A$, supported in the earlier cylinder, using a slightly larger ball. All time cutoffs on length $l$ have derivatives bounded by fixed powers of $1/l$. Put $\theta_j=(\zeta_j\cdot x+js)/\delta$ and
\[
 W=\sqrt2\,\delta^3\sum_j w_j A_j\cos(\theta_j-3\pi/2),
 \qquad
 \varphi_s=\sqrt2\,\delta^d\sum_j c_j\alpha_0\cos(\theta_j-d\pi/2).
\]
The subscript $s$ on $\varphi_s,b_s$ denotes the slow field, not differentiation. Write $V_s=\Delta\curl W$ and $b_s=D\varphi_s$. Differentiating gives leading terms $\sqrt2\sum d_j'A_j\cos\theta_j$ and $\sqrt2\sum e_j'\alpha_0\cos\theta_j$, with pointwise errors at most $\delta\ee^{CN}$. Thus $V_s\times b_s$ equals $A$ plus that size of error and finitely many oscillations with nonzero integer time multipliers $2j,j\pm j'$ for $j\ne j'$. The same oscillation description with zero mean applies to $(S_\nu(s)u_*)\times b_s$ by the early positive gap. The amplitudes and their first time derivatives in $L^2$ are bounded by $\ee^{CN}$ independently of $\delta$. The later $U_c$ does not meet $b_s$.

Set $U_* = S_\nu(\cdot)u_*+V_s+U_c$. The preceding observations and integration by parts in time give
\[
 \left\|\int_0^l S_\eta(l-s)\curl(U_*\times b_s-A)\,ds\right\|_V
 \le \delta\ee^{CN}.
\]
Indeed the endpoint kernel and its derivative are bounded from $L^2$ into $V$ on the support by powers of $1/l$. Use the sine primitive of each cosine, differentiating the kernel and its amplitude only, with boundary terms zero. Fix $\delta=\exp(-C_1N)$ so this error is at most $\ee^{-2N}/10$. All fixed derivatives of these smooth amplitudes and fields on interior time supports now cost at most $\ee^{C N}$ with constants allowed to depend on $C_1$.

\lead{Fast phases} Define the symmetric stress
\[
 M=(\partial_s-\nu\Delta)
     \big[\nabla\curl W+(\nabla\curl W)^\top\big]+M_c-b_s\otimes b_s .
\]
Indeed $\Div$ of the bracket is $\Delta\curl W$. With $b_s\otimes b_s+M$ as stress one gets precisely $U_*$. Use \eqref{p:12} to express $M=\sum m_j b_j\otimes b_j$ by a fixed linear map, and fix $c_j'$ with $D(\xi_j)c_j'=b_j$. Choose $L_0=\exp(C_2N)$ dominating twice the supremum of all $|m_j|$ and a cutoff $\beta_0$ equal to one on their support, compact in $(l/16,7l/8)\times\omega$ in the same chart. Put $a_j=\beta_0\sqrt{L_0+m_j}$. Their fixed derivatives cost at most $\ee^{CN}$ by positivity. Then
\[
 \sum a_j^2 b_j\otimes b_j=M+cL_0\beta_0^2 I.
\]
For $0<\epsilon\le1$ set
\[
 \varphi_f=\sqrt2\,\epsilon^d\sum_j c_j' a_j
 \cos(\xi_j\cdot x/\epsilon+js/\epsilon^5-d\pi/2),
 \qquad b_f=D\varphi_f,\qquad b=b_s+b_f .
\]
The leading terms of $b_f$ are $\sqrt2\, b_j a_j\cos(\xi_j\cdot x/\epsilon+js/\epsilon^5)$ with total pointwise error at most $\epsilon\ee^{CN}$. The isotropic stress disappears under $P\Div$. The other differences of $b\otimes b$ from the designed stress are an $L^\infty L^2$ error of size $\epsilon\ee^{CN}$ and finitely many tensors
$F(s,x)\cos(\xi\cdot x/\epsilon+n s/\epsilon^5)$ with nonzero integer $n$, including the cross products with $b_s$. Their amplitudes have $C^1$ time and $C^3$ space bounds at most $\ee^{CN}$ independent of $\epsilon$.

For each such cosine write its tensor as
$\epsilon^5 n^{-1}[\partial_s(F\sin)-F_s\sin]$. In \eqref{p:17} integrate the derivative up to an arbitrary current time, including its boundary term. Move the differentiated heat generator onto $P\Div(F\sin)$. Its $L^2$ norm after this operation is at most $C\epsilon^{-3}\ee^{CN}$ by three spatial derivatives. The current boundary term before the factor is bounded by $C\epsilon^{-1}\ee^{CN}$. The nonoscillatory error uses the integrable heat divergence bound of Step~1. Thus
\[
 \sup_{0\le s\le l}\|U(s)-U_*(s)\|_2\le\epsilon\ee^{CN}.
\]
In $Z(l)$ replacing $U$ by $U_*$ costs at most $\epsilon\ee^{CN}$ in $V$ by the last gap and the $L^\infty$ bound on $b$. The integral of $U_*\times b_f$ costs at most that much by time integration as for the slow terms, since $U_*$ and its first time derivative on this support have $L^2$ bounds $\ee^{CN}$. For the velocity projection at $l$ use the factor $C N$ to pass from $L^2$ to $V$. Choose $\epsilon=\exp(-C_3N)$ after fixing all preceding constants to make the total projected errors at most $\exp(-N)$, using both cancellations in \eqref{p:16} and $V_s(l)=0$. Every fixed derivative cost is still at most $\exp(CN)$. Step~1 applied to \eqref{p:17} gives \eqref{p:18} with $\varphi=\varphi_s+\varphi_f$. All phases were used only inside their compact spatial chart.

\subsection*{Step~4. From strong data to energy data}
First let $\|u_0\|_V\le r^2$, $\|B_0\|_V\le r^3$. Take $u_*=u_0/r^2$, $B_*=B_0/r^3$ in Step~3 for $r>0$. Apply $h=rD(\partial_s-\eta\Delta)\varphi$ followed by zero until $t$. Continue $b$ by zero and $U,Z$ freely. Consider
\[
 \widetilde u=r^2 U,\qquad \widetilde B=r b+r^3 Z.
\]
The linear magnetic response from zero is $r b$ since $b$ is a compact loop. In \eqref{p:11} all terms of degree two in momentum and three in induction cancel by \eqref{p:17}. The remaining momentum residual contains $r^4 U\otimes U$, the $r^4$ cross terms of $b,Z$ and $r^6 Z\otimes Z$ under projected divergence. The induction residual is up to sign $r^5\curl(U\times Z)$. They are bounded in $L^2 H$ by $r^4\exp(CN)$ by Step~1 and \eqref{p:18}. For $r\le\exp(-C'N)$ with $C'$ large, approximate and true solutions are small in $\E$. Subtract their heat formulas and absorb the bilinear differences to bound the $\E$ error by $r^4\exp(CN)$. Thus Proposition~7.2 applies with weights $2,3$ on the two entire fields. The initial $V$ norms and control norms in the iteration are summable, so the strong estimates give summable $\E$ norms. For each fixed positive final time this gives
\begin{equation}\label{p:19}
 \cost_T(u_0,B_0)\le C_T\max(\|u_0\|_V^{1/2},\|B_0\|_V^{1/3})
\end{equation}
near zero in $V^2$. Longer times can be filled by rest.

Let $r$ now be the maximum in \eqref{p:13}, $0<r\le1$, and $\tau=T/4$. Run an unforced Galerkin-limit path until a good time $s\in[\tau/8,\tau/4]$. By \eqref{p:14} and \eqref{p:15} choose it with
$\|z(s)\|_V\le C_T r$ and $\|u(s)\|_2\le C_T r^2$.
Both estimates exclude arbitrarily small fractions of the interval on increasing their constants, using the integrated square for the first and the integrated norm for the second. Restart strongly without forcing up to $\tau$. The $\E$ norm is at most $C_T r$. On $[\tau/2,\tau]$ the velocity has $\E$ norm at most $C_T r^2$, by the gap for the free part from $s$ and Step~1 for the quadratic contribution. Also
\[
 \|B(\tau)-S_\eta(\tau)B_0\|_V\le C_T r^3 .
\]
The induction integral before $\tau/2$ uses the gap from $L^1$ to $V$ and
$\int\|u\times B\|_1\le\|u\|_{L^1 L^2}\|B\|_{L^\infty L^2}\le C_T r^3$ by \eqref{p:14}--\eqref{p:15} on the joined solution. The later portion uses the $\E$ product estimates. The formula at $\tau$ holds coefficientwise and these bounds give the stated norm.

On $[\tau,2\tau]$ apply the linear null control of Step~2 to $P_S B(\tau)$ at cost $C_T r$. Since $P_R$ commutes with heat and $\|P_R B_0\|_2\le r^3$, the linear endpoint has magnetic $V$ norm at most $C_T r^3$. The true solution is $O_T(r)$ in $\E$, so its velocity is $O_T(r^2)$ there by the first equation and its magnetic discrepancy from the linear solution is $O_T(r^3)$ there by the second. Apply \eqref{p:19} in the remaining time. This proves \eqref{p:13}, also with the potential cost since every input was generated at the stated bound.

\subsection*{Step~5. Sharpness over all admissible paths}
Fix a nonzero pair scaled by $a$ and a successful input of norm $b$. If $P_R B_0\ne0$, choose a frequency and a unit polarization perpendicular to the symbol range there which detects $B_0$. In that coefficient of \eqref{p:11} no input contributes directly. The free term at $T$ is a fixed nonzero number times $a$. The nonlinear integral is bounded by a fixed multiple of $\int\|u\|_2\|B\|_2$. Thus
$a\le C_T(a+b)(a+(a+b)^2)$ by \eqref{p:14}--\eqref{p:15}, implying $b\ge c_T a^{1/3}$ by absorption for small $a,b$. If $u_0\ne0$, any nonzero velocity coefficient gives $a\le C_T(a+b)^2$ by \eqref{p:14}, hence the square-root lower bound. Finally a nonzero accessible magnetic coefficient gives $a\le C_T(b+(a+b)^2)$ and the linear lower bound. Complex tests stand for their real and imaginary parts. The potential norm controls the force norm by the fixed operator bound. \hfill$\square$

\Needspace{9\baselineskip}
\section{Finite projections can predict the wrong exponent}
Fix \(1\le k<j\) integers and \(D_0>0\). On three copies of \(\ell^2(\mathbb N;\R)\), with two \(\ell^2\)-valued controls, consider
\begin{equation}\label{eq:diag}
\begin{aligned}
 (y_n^\pm)' + n y_n^\pm &= h_n^\pm,\\
 x_n'+n x_n &= n^{-(j-k)/2}\ee^{-D_0 n}\big[(y_n^+)^k-(y_n^-)^k\big]
                         +(y_n^+)^j-(y_n^-)^j .
\end{aligned}
\end{equation}
Take the Hilbert product state norm and the space-time \(L^2\) control norm. The diagonal semigroup is analytic and compact at positive times, by truncation uniformly on compact subsets of the right half-plane. Products are continuous multilinear maps into \(\ell^2\) since \(\|z\|_\infty\le\|z\|_2\). The triangular integral equations give unique global continuous mild paths with polynomial dependence on the data and control. Concatenation follows from their integral formulas. Weak input convergence gives uniform convergence of any fixed number of controlled coordinates by bounded one-dimensional time derivatives and equicontinuity. Boundedness in \(\ell^2\) then gives weak convergence of every endpoint polynomial.

\statement{Theorem 15.1} At every \(T>0\) and for every nonempty finite set of \(x\)-coordinates the first nonzero pure input variation is of degree \(k\). It reaches every vector in those coordinates with both directly actuated components returning to zero. The full system is globally null controllable at every positive time. Nevertheless, in the single fixed direction \(z_*=(0,0,(n^{-1-j/2})_{n\ge1})\),
\begin{equation}\label{eq:phase}
 \boxed{\quad
 \cost_T(a z_*)\asymp
 \begin{cases}
 a^{\gamma(T)},\qquad \gamma(T)=\dfrac{D_0}{j(D_0-T)+kT},& 0<T<D_0,\\[4pt]
 a^{1/k}\sqrt{\log(1/a)},& T=D_0,\\[2pt]
 a^{1/k},& T>D_0 .
 \end{cases}\quad}
\end{equation}
Deleting the \(j\)-th powers leaves all variations through order \(k\) unchanged, but makes null control of every \(az_*\), \(a>0\), impossible at \(T\le D_0\).

\lead{Proof} First take \(y^\pm(0)=0\), \(x(0)=x^0\), and set
\[
 r_n^2=\int_0^T(|h_n^+|^2+|h_n^-|^2)\,ds,\quad
 d_n=n^{1+j/2}|x^0_n|,\quad
 m_n=\min\{d_n^{1/k}\ee^{(D_0-T)n/k},\ d_n^{1/j}\ee^{-Tn/j}\}.
\]
Cauchy--Schwarz gives \(|y_n^\pm(s)|\le r_n/\sqrt{2n}\). The integral of the terminal kernel is at most \(1/n\). Multiplying the terminal condition by \(n^{1+j/2}\ee^{Tn}\) gives
\begin{equation}\label{eq:diaglow}
 d_n\le C(\ee^{(T-D_0)n}r_n^k+\ee^{Tn}r_n^j),
\end{equation}
so \(r_n\ge c m_n\), because one of the two nonnegative summands must carry at least half the required amount.

Conversely fix a nonzero nonnegative \(\phi\in C_c^\infty((0,T/2))\). At coordinate \(n\) use the minus component if \(x_n^0>0\) and the plus component otherwise, leaving the other zero. Prescribe in that component
\[
 y_n(s)=R_n n^{-1/2}\phi(n(T-s)),\qquad h_n=y_n'+ny_n.
\]
All these paths start and end at zero and are supported in the last half. The control norm there is \(R_n\|\phi-\phi'\|_2\). With \(c_i=\int_0^{T/2}\ee^{-s}\phi(s)^i\,ds>0\) the exact requirement is
\[
 d_n=c_k\ee^{(T-D_0)n}R_n^k+c_j\ee^{Tn}R_n^j.
\]
There is a unique nonnegative root, comparable to \(m_n\) by monotonicity and the two separate single-term roots. Thus
\begin{equation}\label{eq:mode}
 \cost_T((0,0,x^0))\asymp\|(m_n)\|_{\ell^2}.
\end{equation}
The \(j\)-term makes the right side finite for all \(x^0\), by exponential decay. This supplies genuine joint inputs by summing squared norms. Using only the \(k\)-term in finitely many coordinates gives the asserted signed surjectivity of the degree-\(k\) variation with both directly controlled components $y^\pm$ returning to zero.

For general initial \(y^\pm\) first take \(y_n^\pm(s)=\chi(s)\ee^{-ns}y_n^\pm(0)\), with \(\chi(0)=1\) and \(\chi=0\) by \(T/4\). The control costs at most \(C_T\|y(0)\|\). The resulting change to the initial \(x^0\) for purposes of the terminal equation is the integrated forcing multiplied inside the integral by \(\ee^{ns}\). This change has norm at most \(C_T(\|y(0)\|^k+\|y(0)\|^j)\), since the remaining exponentials decay. Apply the previous loops on their disjoint time support. This proves global null controllability and a local \(O_T(\|z_0\|^{1/j})\) estimate.

For \(a z_*\) one has \(d_n=a\). Put \(L=\log(1/a)\). If \(T<D_0\), the two entries in the minimum cross at
\[
 n_c=\frac{(j-k)L}{j(D_0-T)+kT}.
\]
The smaller entry grows geometrically up to this index and decays geometrically thereafter. Its value at the real crossing is \(a^{\gamma(T)}\). The closest integer changes it by a bounded factor and the two geometric sums give the matching upper bound in \eqref{eq:mode}. For \(T=D_0\) the first entry is flat up to \(n_c\asymp L\), followed by a geometric tail. For \(T>D_0\) the first entry alone gives a summable majorant of order \(a^{1/k}\), attained up to constants at \(n=1\) for small \(a\). This proves \eqref{eq:phase}. Without the \(j\)-term, \eqref{eq:diaglow} forces \(r_n\ge c a^{1/k}\ee^{(D_0-T)n/k}\), incompatible with square summability at \(T\le D_0\). \hfill\(\square\)

For example \(k=2,\ j=3,\ D_0=1,\ T=1/2\) gives \(a^{2/5}\), while time one gives \(\sqrt{a\log(1/a)}\). This does not contradict Theorem~2.1. Its uniform-in-short-time test for exponent \(1/k\) fails. Agreement on the \(k\)-jet at a single fixed horizon with no short-time estimate cannot substitute for that test.

Taking \(k=1,\ j=2\) gives an example for Theorem~2.3. The first variation has dense range in the third component even on linear loops of the actuated pair. The remaining first-order endpoints can be assigned on any finite collection by superposition. Nevertheless at \(T=D_0/2\) this ray has exact power \(2/3\), and at \(T=D_0\) it has cost comparable to \(a\sqrt{\log(1/a)}\). Here the mixed error is quadratic and the square-root bound was proved above.

\lead{The full small ball in this example} The distinction between a ray and an entire ball can also be quantified. Let \(b_0=1+j/2\) and \(L=\log(1/a)\). For \eqref{eq:diag} the worst cost over the closed state ball of radius \(a\) satisfies
\begin{equation}\label{eq:ball}
 C_T^*(a)\asymp
 \begin{cases}
 (a L^{b_0})^{\gamma(T)},&T<D_0,\\
 a^{1/k}L^{b_0/k+1/2-1/(2k)},&T=D_0,\\
 a^{1/k},&T>D_0.
 \end{cases}
\end{equation}
The preliminary cutoff costs \(O_T(a)\) and leaves effective data \(\|x^0\|\le C_Ta\) in \eqref{eq:mode}. Constants multiplying \(a\) do not affect the claimed orders. Hence it suffices to take \(\|x^0\|\le a\), and data on this smaller ball with \(y^\pm=0\) also suffice for the lower bounds.

If \(T<D_0\), let \(n_*\) be the positive real solution of
\[
 [j(D_0-T)+kT]n_*=(j-k)(L-b_0\log n_*).
\]
Existence and uniqueness follow from strict monotonicity of the difference, with opposite limits at zero and infinity. Comparing \(n_*\) with sufficiently small and large constant multiples of \(L\) gives \(n_*\asymp L\). This is precisely the crossing for the majorant in \eqref{eq:mode} obtained by replacing \(d_n\) with \(a n^{b_0}\). The first entry grows at least geometrically. The second decays at least geometrically after the crossing for all sufficiently small \(a\), since its successive ratio tends to \(\ee^{-T/j}<1\). The crossing value is \((a n_*^{b_0})^{\gamma(T)}\). The upper bound follows by summation and the lower by placing all mass at a nearest integer.

At \(T=D_0\), choose \(N=\lceil C L\rceil\) for a large fixed \(C\). For \(n>N\), the second entry gives an \(\ell^2\) norm bounded by \(C_T a^{1/j}N^{b_0/j}\ee^{-TN/j}=O_T(a^{1/k})\) if \(C\) is large. For \(n\le N\), the first entry and Hölder (direct summation for \(k=1\)) give
\[
 \sum_{n\le N}m_n^2\le N^{2b_0/k}\sum_{n\le N}|x_n^0|^{2/k}
 \le N^{2b_0/k+1-1/k} a^{2/k}.
\]
For the reverse inequality distribute the mass equally in squared norm on the integers in \([cL,2cL]\) with \(0<2c<(j-k)/(kT)\). There \(d_n\asymp a L^{b_0-1/2}\), and the first entry is the smaller one because \((j-k)\log(1/d_n)>kT n\) for all large \(L\). Summing proves the middle line of \eqref{eq:ball}. When \(T>D_0\) the polynomial factor is absorbed by exponential decay in the first entry, and coordinate one again suffices. \hfill\(\square\)

\lead{A spectral rule in the diagonal class} More generally replace the last right side of \eqref{eq:diag} by \(\sum_{d\in F}c_{d,n}[(y_n^+)^d-(y_n^-)^d]\) with a fixed finite nonempty set of positive integral orders and uniformly bounded nonnegative coefficients. Exactly the same kernel bound and positive loop equation give, for zero initial \(y^\pm\),
\[
 \cost_T((0,0,x^0))\asymp
 \left\|\left(\min_{d\in F:c_{d,n}>0}
    \left(\frac{n^{1+d/2}\ee^{-Tn}|x_n^0|}{c_{d,n}}\right)^{1/d}
 \right)_{n\ge1}\right\|_{\ell^2}.
\]
Use value zero when \(x_n^0=0\), and infinity for a missing nonzero coordinate. In particular finiteness is necessary and sufficient for null control. The minimum is taken frequency by frequency before summation.

\Needspace{9\baselineskip}
\section{Why the time in the minimum matters}
Even for an analytic semigroup compact at positive times, with a uniform square-root upper bound, the minimum in \eqref{eq:moment} can have a left jump. We give the details to delimit the continuity argument in Theorem~2.2.

Let \(0<\rho<1\) be irrational, \(f=\ind_{[0,1]}\), \(g=\ind_{[0,\rho]}\), and \(F(n),G(n)\) their Laplace integrals against \(\ee^{-ns}\). Add two scalar controls \(b_1,b_2\) to the quadratic version of the diagonal equations, with state \((y^+,y^-,x)\in(\ell^2)^3\),
\[
 (y_n^\pm)'+ny_n^\pm=h_n^\pm,\qquad
 x_n'+nx_n=G(n)b_1-F(n)b_2+(y_n^+)^2-(y_n^-)^2 .
\]
Add three real states and two scalar controls
\[
 (w^\pm)'+w^\pm=u^\pm,\qquad
 r'+r=x_1^2+\lambda\big((w^+)^2-(w^-)^2\big),\qquad\lambda>0.
\]
Use the Hilbert product norms. The map from \(b\) to the sequence of forces is bounded since \(F(n),G(n)\le1/n\). These triangular polynomial dynamics satisfy \eqref{eq:two} with \(k=2\), since every pure term above degree two is \(O_T(\|h_{\rm all}\|^3)\) at small inputs. Weak continuity of the quadratic terms follows from coordinatewise uniform convergence as in Section~15.

With \(b=0\) null \(y^\pm,x\) on the first half at cost \(O_T(\sqrt a)\) for initial norm at most \(a\le1\), by the single-order version of Section~15 and its preliminary cutoff. Simultaneously cut \(w^\pm\) to zero linearly. All these states are bounded by \(C_T\sqrt a\) along the path by their integral formulas. Thus \(r(T/2)=O_T(a)\). A single compact pulse in the appropriate \(w^\pm\) on the last half nulls \(r\) at cost \(O_{T,\lambda}(\sqrt a)\), by scaling its positive squared integral. Theorem~2.2 applies.

\lead{The linear kernel} Write \(v_i(s)=b_i(T-s)\), extended by zero. A zero linear \(x\)-endpoint from rest means the positive integer Laplace moments of \(g*v_1-f*v_2\) are all zero. The difference is compactly supported and continuous. Substituting \(z=\ee^{-s}\) gives all ordinary moments on \([\ee^{-(T+1)},1]\), starting with the constant. Hence it vanishes. Indeed polynomials approximate every continuous function on this compact interval by the elementary Bernstein approximation, or by the argument below.

For \(T\le1\) differentiate the convolution identity to get
\(v_1(s)-v_1(s-\rho)=v_2(s)-v_2(s-1)\).
Sum over all integer translates. The periodization of \(v_1\) is invariant under irrational translation, hence constant a.e. Integer multiples of \(\rho\) are dense modulo one by pigeonholing arbitrarily small positive differences and using their multiples. Translations are continuous in periodic \(L^2\) by smooth approximation. Thus the periodization is invariant under all translations and equals its average. If \(T<1\), it vanishes on \((T,1)\), so \(v_1=0\). The equation then forces compactly supported \(v_2\) to be periodic, hence zero. At \(T=1\), \(v_1=f,\ v_2=g\) give a nonzero linear loop by commutativity of convolution.

For completeness, on \([0,1]\) the Bernstein polynomial of a continuous \(p\) at \(x\) is its average \(p(J/n)\) for binomial weights of parameters \(n,x\). Those weights have squared deviation from \(x\) of mean \(x(1-x)/n\) for \(J/n\), by differentiating the binomial identity. The uniform error is at most the modulus of continuity at \(\delta\) plus \(2\|p\|_\infty/(4n\delta^2)\). Rescale the interval and approximate the moment density itself. Its squared integral is zero.

\lead{The jump} Take the unit direction \(e\) in the negative \(r\)-coordinate. The linear range has zero \(r\)-component. For \(T<1\) the kernel calculation forces \(b=0\) in every feasible leading input. The degree-one \(x_1\) is therefore zero. To contribute \(\ee^{-T}\) to the last coordinate requires
\[
 \ee^{-1}\le\ee^{-T}\le\lambda \int_0^T |w^+(s)|^2\,ds
 \le\lambda\|u^+\|_{L^2(0,T)}^2
\]
by Cauchy--Schwarz for the unit time scalar kernel. Thus \(m_T(e)\ge(\ee\lambda)^{-1/2}\). At \(T=1\) the displayed linear loop gives a nonzero \(x_1\) path, since at early times \(b_1=1,b_2=0\). With the other inputs zero, scale the loop by a fixed factor so that \(\int_0^1\ee^{-(1-s)}x_1(s)^2\,ds=\ee^{-1}\). This gives \(m_1(e)\le C_\rho\) independently of \(\lambda\). Choose \(\lambda\) small. Then \(m_{1-}(e)>m_1(e)\). This exhibits a real jump of the variational bound. It does not demonstrate failure of convergence of the normalized nonlinear cost at that time.

\Needspace{8\baselineskip}
\phantomsection\pdfbookmark[1]{Appendix. Spaces, pressure and spectral observation}{appx}
\section*{Appendix. Spaces, pressure and spectral observation}
\lead{Boundary spaces} A vector in \(L^2(\Omega)^3\) lies in \(H\) if and only if its zero extension is divergence free on \(\R^3\). Necessity follows by approximation. For sufficiency take the time-\(s\) flow \(Y_s\) of a smooth compactly supported field equal to the inward normal in a collar. For small \(s>0\) it maps \(\overline\Omega\) strictly inside. At \(Y_s(x)\) define the transformed field by \(DY_s(x)b(x)/\det DY_s(x)\) for the zero extension \(b\). Pairing against a gradient and changing variables gives the original field paired against the gradient of the composed function. The transformed fields are thus solenoidal. They converge in \(L^2\) by smooth approximation and uniform bounds, and in \(H^1\) if \(b\) is a zero extension of a zero-trace \(H^1\) field, by the chain rule. Mollify inside the domain to finish. This also proves density in \(V\) and identifies the zero-normal-trace space of \cite{CL} with ours.

\lead{Pressure} For a space-time vector distribution \(F\) annihilating solenoidal tests, fix a unit-integral spatial test \(\chi\) in a box inside \(\Omega\). Solve \(\Div b=g-\chi\int_\Omega g(t,x)\,dx\) for each compact smooth scalar test \(g\) by a compact smooth vector test. On fixed support choose finitely many interior boxes connected by overlaps and a partition of unity. Transfer each piece's integral toward a root along a tree by unit bumps in the overlaps. All pieces then have zero integral. In each box subtract a unit bump in the first variable times the integral in that variable, integrate the difference in the first variable, and repeat on the remainder in the other variables. The final remainder vanishes. These continuous operations give a pressure \(\langle p,g\rangle=-\langle F,b\rangle\), independent of choices, with \(\nabla p=F\).

\lead{Scalar weight in the heat estimate} To obtain the spatial function required in \cite[(16)]{G}, start from inward distance in a collar, extended smoothly by a positive constant farther inside. Add a sufficiently small linear perturbation cut off near the wall, with the transition where the gradient is bounded below. The critical points can be made nondegenerate. Indeed on a compact set of cubes of side \(d\) meeting the rank-deficient set of the gradient map, Taylor expansion puts the images in \(O(d^2)\) neighborhoods of disks of radius \(O(d)\) in proper affine subspaces. Their total volume is \(O(d)\), so a regular value arbitrarily near zero can be chosen. There are finitely many critical points by compactness and isolation. Move them into \(O_1\) by diffeomorphisms supported on tubes along polygonal paths avoiding the others, and compose with the inverse. Each segment uses the flow of a cutoff translation. With the resulting function \(\eta_0\), \(m>4\), \(M=\max\eta_0\) and large \(\lambda\), the numerator \(b(x)=\ee^{5\lambda m M/4}-\ee^{\lambda(mM+\eta_0(x))}\) is strictly positive on the closure.

\lead{Recovering the curl estimate} To check \eqref{eq:curl} directly from \cite[Theorem 2.2]{CL}, take \(w=\sum_{\mu_j\le N^2}a_j e_j\), \(Z=(0,1)\times\Omega\), \(Z_0=(1/4,3/4)\times\Omega\), and
\[
 y(s)=\sum_{\mu_j\le N^2} a_j\frac{\sinh(s\sqrt{\mu_j})}{\sqrt{\mu_j}}e_j,\qquad
 V_c=\curl y,\qquad \partial_s V_c(0)=\curl w.
\]
The zero-wall solenoidal identity \(\|\curl y\|_2=\|\nabla y\|_2\) follows by parts. Hence
\(\|V_c\|_{H^1(Z_0)}\ge c\|w\|_2\) by \(\sinh x\ge x\) for \(x\ge0\). Also
\(\|V_c\|_{H^1(Z)}\le C(1+N)\ee^N\|w\|_2\) by bounding \(\|Ay(s)\|_2\) and \(\|A^{1/2}\partial_s y(s)\|_2\) in the eigenbasis and applying the stationary estimate. With \(h_0=\sigma/N\) and small fixed \(\sigma>0\), their (2.9) gives, for all large \(N\),
\[
 \|V_c\|_{H^1(Z_0)}\le C_\sigma\left(\ee^{-\mu/h_0}\|V_c\|_{H^1(Z)}
 +\ee^{c_0/h_0}\|V_c\|_{H^1(Z)}^{1-\alpha}\|\curl w\|_{L^2(O_1)}^\alpha\right)
\]
for \(\mu,c_0>0\) and \(0<\alpha<1\). Choose \(\mu/\sigma>2\). The first term is absorbed for large \(N\), and division for \(w\ne0\) gives \eqref{eq:curl} after changing constants.

\lead{Fourier and trace conventions} Periodic Fourier completeness here follows by convolution with products of the one-dimensional kernels
$M^{-1}|\sum_{j=0}^{M-1}\exp(ijx)|^2$. They are nonnegative with normalized integral one and uniformly $O_\delta(M^{-1})$ at distance at least $\delta$ from zero. Translations act continuously in $L^2$ by approximation with simple box functions, and on continuous functions in the supremum norm. The convolutions therefore converge in the respective norms and are trigonometric polynomials. Orthogonality gives Parseval by completion. Integration by parts on polynomials and testing weak derivatives against single exponentials identify the integer weighted norms with the corresponding derivative spaces. All time-dependent Fourier estimates use summable majorants or the specified finite projections. On an interval, a function with $L^2$ weak derivative is a.e.\ its integrated derivative plus a constant, since a distribution annihilating every derivative of a compact test is constant. This gives the continuous trace, and the zero-trace space is obtained by cutting off the ends and mollifying, since $|f(x)|^2\le x\int_0^x|f'|^2$ near a zero left trace and likewise on the right.

\small

\Needspace{5\baselineskip}
\section*{Use of artificial intelligence}
Under the author's direction, OpenAI Codex helped formulate the problem, developed the arguments, drafted and revised the text, and checked the proofs and references.
\phantomsection\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{20}

\setlength{\itemsep}{1pt}
\bibitem{Mar} F. Marbach, \href{https://arxiv.org/abs/2602.19272v1}{Time-iteration methods for controllability}, arXiv:2602.19272v1, Sections 2--4.

\bibitem{BM} K. Beauchard and F. Marbach,
\href{https://arxiv.org/abs/1712.09790v3}{Unexpected quadratic behaviors for the small-time local null controllability of scalar-input parabolic equations},
J. Math. Pures Appl. 136 (2020), 22--91. Numbering and pages refer to arXiv v3 (2019), pp.~2--4, 8--9 and 61.
\bibitem{CorLis} J.-M. Coron and P. Lissy,
\href{https://arxiv.org/abs/1211.2102}{Local null controllability of the three-dimensional Navier--Stokes system with a distributed control having two vanishing components},
Invent. Math. 198 (2014), 833--880. Theorem 1.
\bibitem{CFS} F. W. Chaves-Silva, M. G. Ferreira-Silva and D. A. Souza,
\href{https://arxiv.org/abs/2512.04721}{Optimal cost for the null controllability of the Stokes system with controls having $n-1$ components and applications}, arXiv:2512.04721, Section 6, p.~20.

\bibitem{Jin} K. Jin, \href{https://hexagonmath.org/2612.09225v1}{Global exact controllability to trajectories for the three-dimensional Boussinesq system by a localized heat source}, Hexagon 2612.09225v1 (2026), Proposition~7.
\bibitem{HS} V. Hern\'andez-Santamar\'ia, \href{https://arxiv.org/abs/2608.12815v1}{A Lebeau--Robbiano approach to the controllability of the Boussinesq system with a reduced number of controls}, arXiv:2608.12815v1, Theorem~1.1.
\bibitem{LT} K. Le Balc'h and T. Takahashi, \href{https://arxiv.org/abs/2212.07647v1}{Null-controllability of cascade reaction-diffusion systems with odd coupling terms}, arXiv:2212.07647v1.
\bibitem{Bou} M. Bournissou, \href{https://arxiv.org/abs/2203.03955v2}{Small-time local controllability of the bilinear Schr\"odinger equation, despite a quadratic obstruction, thanks to a cubic term}, arXiv:2203.03955v2.
\bibitem{TWX} E. Tr\'elat, G. Wang and Y. Xu, \href{https://arxiv.org/abs/1811.01543v1}{Characterization by observability inequalities of controllability and stabilization properties}, arXiv:1811.01543v1.
\bibitem{LZ} J.-L. Lions and E. Zuazua, \href{https://dcn.nat.fau.eu/wp-content/uploads/genUniq-stokeSys-JLionsZuazua.pdf}{A generic uniqueness result for the Stokes system and its control theoretical consequences}, Section 2.
\bibitem{CL} F. W. Chaves-Silva and G. Lebeau, \href{https://www.numdam.org/item/10.1051/cocv/2016034.pdf}{Spectral inequality and optimal cost of controllability for the Stokes system}, ESAIM COCV 22 (2016), 1137--1162. See (2.1), (2.9) and (3.5).
\bibitem{N} A. Novotn\'y, \href{https://dml.cz/handle/10338.dmlcz/118834}{Some remarks to the compactness of steady compressible isentropic Navier--Stokes equations via the decomposition method}, Comment. Math. Univ. Carolin. 37 (1996), 305--342.
\bibitem{L} J. Liao, Q. L\"u, Y. Wang and P. Zhang, \href{https://arxiv.org/abs/2612.24492v1}{Small time global controllability of Navier--Stokes equations}, arXiv:2612.24492v1.
\bibitem{G} S. Guerrero, \href{https://doi.org/10.1016/j.anihpc.2005.01.002}{Local exact controllability to the trajectories of the Boussinesq system}, Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire 23 (2006), 29--61.
\bibitem{H} J. K. Hunter, \href{https://math.ucdavis.edu/~hunter/pdes/pde_notes.pdf}{Notes on Partial Differential Equations}, UC Davis, 18 June 2014.

\bibitem{Bar} I. B\'ar\'any, \href{https://www.renyi.hu/~barany/cikkek/9.pdf}{A generalization of Carath\'eodory's theorem}, Discrete Math. 40 (1982), 141--152.
\bibitem{Zhang} C. Zhang, \href{https://arxiv.org/abs/1705.01383}{Internal control of systems of semilinear coupled 1-D wave equations}, arXiv:1705.01383.
\bibitem{BZ} N. Burq and M. Zworski, \href{https://arxiv.org/abs/1712.08635}{Rough controls for Schr\"odinger operators on 2-tori}, arXiv:1712.08635.
\bibitem{BIT} A. V. Babin, A. A. Ilyin and E. S. Titi, \href{https://arxiv.org/abs/0910.1389v2}{On the regularization mechanism for the periodic Korteweg--de Vries equation}, arXiv:0910.1389v2.
\bibitem{DRX} N. De Nitti, M. Rissel and Z. Xu, \href{https://arxiv.org/abs/2612.26130}{Controllability of incompressible MHD via degenerate magnetic forcing}, arXiv:2612.26130.
\end{thebibliography}
\end{document}